\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amsthm,amssymb,mathtools,microtype,xcolor}
\ifPDFTeX\microtypesetup{expansion=false}\fi
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,
  urlcolor=blue!50!black,bookmarksdepth=2,bookmarksnumbered=true,
  bookmarksopen=true,bookmarksopenlevel=1,unicode]{hyperref}
\hypersetup{pdftitle={Large-rank entropy of sheaves on the projective plane and its blowups},
  pdfauthor={Yexu Xing},pdflang={en}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\PP}{\mathbb P}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\RR}{\mathbb R}
\newcommand{\OO}{\mathcal O}
\newcommand{\EE}{\mathcal E}
\newcommand{\FF}{\mathcal F}

\newcommand{\WW}{\mathcal W}
\newcommand{\ext}{\operatorname{Ext}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\Li}{\operatorname{Li}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\eul}{\chi_{\mathrm{top}}}

\newcommand{\E}{\mathbb E}

\newcommand{\Shext}{\mathcal{E}\!xt}
\newcommand{\RHom}{R\mathcal{H}\!om}
\newcommand{\IC}{\mathrm{IC}}

\newcommand{\qbin}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}_{q}}
\title{Large-rank entropy of sheaves\\on the projective plane and its blowups}
\author{Yexu Xing}
\date{}

\begin{document}
\maketitle

\begin{abstract}
\hyphenpenalty=400
We determine the exponential growth of BPS indices for local~$\PP^2$
in the large-volume chamber. In the stable-support convention for
Donaldson--Thomas invariants, the absolute BPS index $|\Omega|$ is the
total intersection Betti number of the closure of the stable locus in
the corresponding moduli space of Gieseker semistable sheaves on $\PP^2$.
Suppose the rank~$r$ tends to infinity, the slope tends to zero and
the discriminant tends to a finite limit~$\lambda\ge1$. We prove that
$\log|\Omega|=r s(\lambda)+o(r)$ whenever the stable locus is nonempty,
with no primitivity assumption. In degree one, geometric gluing and
positivity in the scattering diagram of $\PP^2$ give independent proofs.
The scattering argument extends to sublinear degrees and yields
a variational formula in terms of degree-zero invariants. The entropy
$s$ is continuous, strictly increasing and concave. Near the threshold
it is strictly concave, and $s(1+u)-u\log(1/u)$ extends analytically
across zero with Taylor expansion
\mbox{$\log(256/27)+(1+\log(39/8))u+(145/676)u^2+O(u^3)$}.
We characterize global strict concavity by the local density of zeros
of rank polynomials. On blowups we derive a variational formula for
polarizations approaching the pullback of the line class sufficiently
rapidly, assuming coprimality of rank and degree on the plane. For fixed
first Chern class, a single blowup doubles the coefficient of $u\log(1/u)$.
On del Pezzo blowups, wall-crossing to the anticanonical polarization
can increase the count by a factor exponential in the rank.
\end{abstract}

\section{Introduction}\label{sec:main}

The dimension of a moduli space of stable sheaves on the projective
plane is governed by the rank and the discriminant. If the rank $r$
tends to infinity and the discriminant tends to a finite value
$\lambda\ge1$, Riemann--Roch gives $(2\lambda-1)r^2+o(r^2)$ for the
dimension whenever the stable locus is nonempty. We prove that, for
slopes tending to zero, the logarithm of the total intersection Betti
number of its closure has leading term $r s(\lambda)$. The function
$s$ is the same for every sequence of degrees in this range. On a blowup the polarization also enters
the problem. We compute the growth rate near the pullback polarization
and show that a change of chamber can affect the leading exponential
order even at fixed Chern classes and rank.

\paragraph{Sheaves and counts.}
Work on $S=\PP^2_{\CC}$ with hyperplane class $H$ and $\int_S H^2=1$.
For a torsion-free sheaf $E$ of positive rank write
\[
 r=\rk E,\qquad c_1(E)=dH,\qquad c_2(E)=nH^2,\qquad
 (r,d,n)\in\ZZ_{>0}\times\ZZ^2 .
\]
We identify top-degree classes with their integrals. Put
$\OO(t)=\OO_S(tH)$, $E(t)=E\otimes\OO(t)$ and
$\chi(E)=\sum_{i=0}^2(-1)^i\dim_{\CC}H^i(S,E)$.
We abbreviate sheaf cohomology to $H^i(E)$. The slope and reduced
Hilbert polynomial in our normalization are
\[
 \mu(E)=d/r,\qquad p_E(t)=\chi(E(t))/r
 =\binom{t+2}{2}+\frac{dt+d(d+3)/2-n}{r}.
\]
For every subsheaf $0\ne B\subset E$ of rank less than $r$,
Gieseker stability requires $p_B(t)<p_E(t)$ for all sufficiently
large integers $t$. Slope stability requires $\mu(B)<\mu(E)$.
The weak inequalities define the two notions of semistability.

Write $M^{\rm ss}(r,dH,n)$ for the projective moduli space of
S-equivalence classes of Gieseker semistable sheaves with these
invariants. S-equivalence means isomorphism of the associated graded
objects for Jordan--H\"older filtrations with reduced polynomial $p_E$.
Write $M^{\rm st}$ for the stable open set. We use the discriminant
\[
 \Delta_{r,d,n}=\frac nr-\frac{r-1}{2r^2}d^2 .
\]
At a stable sheaf the obstruction group $\ext^2(E,E)$ vanishes by
Serre duality and the slope inequality. Since $E$ is simple, the
dimension is $1-\chi(E,E)=1+r^2(2\Delta_{r,d,n}-1)$, where
$\chi(E,E)$ denotes the alternating sum of the dimensions of its
self-extension groups.

For a complex variety $Z$,
$H^j(Z)$ and $H_c^j(Z)$ denote rational singular cohomology and its
compactly supported version. Set
\[
 b_j(Z)=\dim_{\QQ}H^j(Z),\qquad
 \eul(Z)=\sum_{j\ge0}(-1)^j b_j(Z).
\]
Use middle-perversity rational intersection cohomology $IH^j$, numbered
so that $IH^j(Z)=H^j(Z)$ on smooth $Z$. In the stable-support convention
of \cite[\S2.4]{Bo} define
\[
 Z_{r,d,n}=\overline{M^{\rm st}(r,dH,n)}\subset M^{\rm ss}(r,dH,n),
 \qquad I_d(r,n)=\sum_{j\ge0}\dim_{\QQ} IH^j(Z_{r,d,n}).
\]
In particular $I_d(r,n)=0$ if the stable locus is empty. Dimensions of
varieties are complex dimensions. All logarithms are natural and
$\log 0=-\infty$ in exponential estimates.

In degree one, $M(r,n)=M^{\rm ss}(r,H,n)$ is smooth and consists of
slope-stable sheaves. As proved in \S\ref{sec:geometric}, its
cohomology is even. We study the unsigned counts
\[
 a_r(n)=\eul(M(r,n))=I_1(r,n),\qquad n\ge r-1 .
\]
These sheaves can also be viewed on the zero section of the total space
of the canonical bundle $K_S=\OO(-3)$. Call $n=r-1$ the degree-one
edge. A simultaneous limit below means the
same limit along every integer sequence satisfying the indicated
conditions.

\begin{theorem}\label{thm:entropy}
For every finite $\lambda\ge1$ the simultaneous limit
\begin{equation}\label{eq:entropy}
 s(\lambda)=
 \lim_{\substack{r\to\infty,\ n/r\to\lambda\\ n\ge r-1}}\frac{\log a_r(n)}r
\end{equation}
exists. It is continuous, strictly increasing and concave, and locally Lipschitz on
$(1,\infty)$. The error $\log a_r(n)/r-s(n/r)$ tends to zero uniformly for $n/r$ in compact
subintervals of $[1,\infty)$. Moreover,
\[
 s(1)=\log(256/27),\qquad 3.9269<s(2)<5.174713 .
\]
\end{theorem}

\paragraph{Varying the degree.}
Put $D=|d|$, $n_d(r)=r+D(D-3)/2$ and $C=n-n_d(r)$. Then
\begin{equation}\label{eq:disc}
 \Delta_{r,d,n}=1+\frac Cr-\frac{3D}{2r}+\frac{D^2}{2r^2}.
\end{equation}
For fixed $d$ the difference between the discriminant and $n/r$ tends to zero.
For varying $D=o(r)$ it can be unbounded.

\begin{theorem}[Sublinear degree]\label{thm:sublinear}
Let $r\to\infty$ and $|d|/r\to0$. For every finite $\lambda\ge1$,
\begin{equation}\label{eq:universal}
 \lim_{\substack{r\to\infty,\ |d|/r\to0\\
             \Delta_{r,d,n}\to\lambda,\ n\ge n_d(r)}}
 \frac{\log I_d(r,n)}r=s(\lambda).
\end{equation}
Below $n_d(r)$ the stable locus is eventually empty. For any fixed
$B>0$ and any sequence $\varepsilon_r\downarrow0$, the stable locus
is nonempty for all sufficiently large $r$ throughout
$|d|\le\varepsilon_r r$, $0\le C\le Br$, and in this range
\[
 \frac{\log I_d(r,n)}r=s(1+C/r)+o(1)
\]
uniformly.
\end{theorem}

For $\lambda>1$ the threshold condition in~\eqref{eq:universal}
is automatic by~\eqref{eq:disc}. For any fixed degree we recover the
limit under $n/r\to\lambda$ with $n\ge n_d(r)$. In particular no
coprimality hypothesis is needed.

\begin{theorem}[Regularity at the edge]\label{thm:analytic}
There are $\delta>0$ and a function $J$ real analytic on
$(-\delta,\delta)$ such that for $0<u<\delta$,
\begin{equation}\label{eq:edgeanalytic}
 s(1+u)=s(1)+u\log(1/u)
   +\big(1+\log(39/8)\big)u+\frac{145}{676}u^2+u^3J(u).
\end{equation}
On $(1,1+\delta)$ the entropy is real analytic and strictly concave.
In particular $s''(1+u)=-1/u+145/338+O(u)$ as $u\downarrow0$.
\end{theorem}

\begin{theorem}[Geometric gluing]\label{thm:glue}
If $r_i\ge2$ and $n_i\ge r_i-1$ for $i=1,2$, then
\begin{equation}\label{eq:glue}
 a_{r_1+r_2+3}(n_1+n_2+4)\ \ge\ a_{r_1}(n_1)a_{r_2}(n_2).
\end{equation}
For all $\lambda\ge1$,
\begin{equation}\label{eq:blocks}
 s(\lambda)=
 \sup_{\substack{r\ge2,\ n\ge r-1\\(n+4)/(r+3)\le\lambda}}
 \frac{\log a_r(n)}{r+3}.
\end{equation}
\end{theorem}

\paragraph{The horizontal formula.}
For integers $\rho,h\ge1$ define $A(\rho,h)$ by rank recursion
\[
 A(\rho,h)=3\rho I_0(\rho,\rho+h)+
 \begin{cases}
 A(\rho/2,h/2),&4\mid \rho,\ 2\mid h,\\
 0,&\text{otherwise}.
 \end{cases}
\]
Here $h=-\chi(E)$ for the degree-zero class. Proposition~\ref{prop:cover}
identifies this integer with a terminal exponent in the plane scattering
diagram. Lemma~\ref{lem:region} gives a finite stopping bound for
computing it. In particular even an integral half-charge need not
contribute. For example $A(2,2)=6I_0(2,4)$ whereas
$A(4,4)=12I_0(4,8)+A(2,2)$.

For $A(\rho,h)>0$ put $L=(\rho+h)^2$ and
\[
 W(\rho,h)=\frac{\max\{0,2L\log(A(\rho,h)/(3L))-2\log3\}}{2L+10}.
\]
The set of cost and log weight pairs per unit rank is
\[
 \mathcal D=\{(0,s(1))\}\cup
 \left\{\left(\frac{h}{\rho},\frac{W(\rho,h)}\rho\right):
 \rho,h\in\ZZ_{>0},\ A(\rho,h)>0\right\}.
\]
In each mixture the index $i$ ranges from $1$ to an arbitrary integer
$k\ge1$, and the weights $\theta_i$ are real.

\begin{theorem}[Variational formulas]\label{thm:var}
For every $x\ge0$ we have $s(1+x)=F(x)$, where
\begin{equation}\label{eq:var}
 F(x)=\sup\left\{\sum_i\theta_i y_i:
 (z_i,y_i)\in\mathcal D,\quad \theta_i\ge0,\quad
 \sum_i\theta_i=1,\quad \sum_i\theta_i z_i\le x\right\}.
\end{equation}
At most two entries suffice. For $x>0$ one has the stronger identities
\begin{equation}\label{eq:single}
 F(x)=\sup_{\substack{\rho,h\ge1,\ h/\rho\le x\\ A(\rho,h)>0}}\frac{W(\rho,h)}\rho
 =\lim_{\substack{R\to\infty\\ h/R\to x}}\frac{\log A(R,h)}{R}.
\end{equation}
In particular $F(h/\rho)=\lim_{k\to\infty}\log A(k\rho,kh)/(k\rho)$ for all positive integers $\rho,h$.
\end{theorem}

The reduction to two entries follows by maximizing on each finite feasible polytope. A vertex
with three positive coordinates would allow a nonzero two-sided perturbation preserving both
sums. The supremum need not be computed at any specified finite cutoff. In particular this
formula does not identify a unique dominant charge or a particular interior singularity.

\paragraph{Zeros of the rank polynomials.}
For $n\ge2$ define
\[
 Q_n(z)=3z^{n+1}+\sum_{r=1}^{n+1} a_r(n)z^{n+1-r},\qquad
 \Psi(p)=\lim_{n\to\infty}\frac1n\log Q_n(e^p)\quad(p\in\RR).
\]
For $0<t<\pi$ let $N_n(p,t)$ count the zeros of $Q_n(e^z)$ in
$|z-p|<t$ with multiplicity. The disk is in the logarithmic coordinate.
Write $\Psi'_-$ and $\Psi'_+$ for the left and right derivatives.

\begin{theorem}[Local zero density]\label{thm:zeros}
The limit defining $\Psi$ exists and is convex. For every real $p$,
\begin{equation}\label{eq:density}
 \lim_{t\downarrow0}\limsup_{n\to\infty}\frac{N_n(p,t)}{nt}
 =\lim_{t\downarrow0}\liminf_{n\to\infty}\frac{N_n(p,t)}{nt}
 =\frac{\Psi'_+(p)-\Psi'_-(p)}{\pi}.
\end{equation}
Strict concavity of $s$ on $[1,\infty)$ is equivalent to vanishing of
this density at every $p$. If for every $p$ there exists $t_p\in(0,\pi)$
with $\liminf_{n\to\infty}N_n(p,t_p)/n=0$, then $s$ is real analytic
and $s''<0$ on $(1,\infty)$.
\end{theorem}

The last hypothesis concerns only disks centered on the real axis in
the logarithmic coordinate. We do not know whether it holds. Theorem~\ref{thm:analytic}
gives unconditional regularity near the edge.

\paragraph{Blowups.}
Let $Y$ be the blowup of the plane at $k\ge1$ distinct points, with
$k$ fixed. Write $H_0$ for the pullback of $H$ and $E_1,\ldots,E_k$
for the exceptional curves. For a rational ample polarization $J$ put
\[
 I_J(r,\xi,n)=\sum_{i\ge0}\dim_{\QQ}
 IH^i\big(\overline{M_J^{\rm st}(r,\xi,n)}\big),
 \qquad
 \Delta_Y=\frac nr-\frac{r-1}{2r^2}\xi^2 .
\]
As on the plane we count torsion-free sheaves, with $c_1=\xi$ and
$c_2=n$. Use the reduced Hilbert polynomial for an integral multiple
of $J$, and slope $J\cdot c_1/r$. Our blowup theorems concern
polarizations at which semistability of the specified class implies
slope stability. The spaces are then smooth since $K_Y\cdot J<0$.

For the first limit write
\begin{equation}\label{eq:blsetup}
 \xi=dH_0+\sum_{j=1}^k a_j E_j,\qquad
 J_r=H_0-\sum_{j=1}^k\epsilon_j E_j,\qquad
 N=n-n_d(r)+\sum_{j=1}^k\binom{a_j}{2}.
\end{equation}
Here $n_d(r)=r+|d|(|d|-3)/2$ as in~\eqref{eq:disc}, and
$\binom a2=a(a-1)/2$ for every integer $a$. We first take
$0\le a_j<r$ and call the limiting ratios $a_j/r\to\alpha_j$ the
exceptional fluxes. Write $\boldsymbol\alpha=(\alpha_1,\ldots,\alpha_k)$.
For $\beta>0$, $0\le\alpha\le1$, $z>0$ and $0<q<1$ set
\begin{align*}
 \mathcal P(\beta)&=\sup_{u\ge0}\{s(1+u)-\beta u\},&
 B(z,q)&=\frac{\sum_{m\in\ZZ}z^m q^{\binom m2}}
                    {\prod_{\ell\ge1}(1-q^\ell)},\\
 L_\alpha(\beta)&=\inf_{\lambda\in\RR}
 \{\log B(e^\lambda,e^{-\beta})-\alpha\lambda\}. &&
\end{align*}

\begin{theorem}[Entropy near the pullback]\label{thm:blowup}
Suppose $r\to\infty$, $\gcd(r,d)=1$, $|d|=o(r)$ and
$a_j/r\to\alpha_j$ for $1\le j\le k$, with $0\le a_j<r$.
Take $\epsilon_j>0$ rational with $\|\boldsymbol\epsilon\|_2=o(r^{-2})$.
For bounded $\Delta_Y$ the stable locus is eventually nonempty exactly
when $N\ge0$. If $N\ge0$ and $N/r\to x\ge0$ is finite, then
\begin{equation}\label{eq:blentropy}
 \lim\frac{\log I_{J_r}(r,\xi,n)}r
 =\Sigma_{\boldsymbol\alpha}(x)
 =\inf_{\beta>0}\left\{\beta x+\mathcal P(\beta)
                 +\sum_{j=1}^k L_{\alpha_j}(\beta)\right\}.
\end{equation}
The function of $x$ is continuous, strictly increasing and concave,
with locally Lipschitz derivative on $(0,\infty)$. It is strictly
concave on $[0,\infty)$ if and only if $s$ is strictly concave on
$[1,\infty)$. As $x\to\infty$ it is asymptotic to
$\pi\sqrt{2(3+k)x/3}$. It is strictly concave near zero. After removal of a multiple of
$x\log(1/x)$ it extends real analytically across zero.
For $\alpha_j\in\{0,1\}$ at every $j$ it equals
\begin{equation}\label{eq:blintroexp}
 \Sigma_{\mathbf0}(x)=s(1)+2x\log(1/x)+2(1+\log k)x
               +\frac{39/8-k}{k^2}x^2+O(x^3).
\end{equation}
\end{theorem}

Every fixed $\xi$ satisfying the coprimality requirement along the
sequence gives the endpoint case~\eqref{eq:blintroexp} after twisting
to reduce the $a_j$ modulo $r$. In particular one blowup gives the
quadratic coefficient $31/8$. The expansion for arbitrary fluxes
is~\eqref{eq:blgeneral}. The bound on the polarization is sufficient
for a simultaneous limit. No fixed distance from the pullback class
is implicit in~\eqref{eq:blentropy}.

\begin{theorem}[Change of polarization]\label{thm:jump}
Suppose $Y$ is del Pezzo with $1\le k\le8$. Set $P=-K_Y$,
$\xi=H_0-2E_1$ and $A_P(r,n)=I_P(r,\xi,n)$.
For $r\ge2$ the stable locus is nonempty exactly when $n\ge r-2$.
At the threshold,
\begin{equation}\label{eq:blgap}
 \liminf_{r\to\infty}\frac{\log A_P(r,r-2)}r>s(1)+0.046 .
\end{equation}
For $J_r$ as in Theorem~\ref{thm:blowup}, every sequence with
$r\to\infty$, $h=n-r+2\ge0$ and $h/r\to x\in[0,10^{-3}]$ satisfies
\begin{equation}\label{eq:bljump}
 \liminf\frac1r\log\frac{I_P(r,\xi,n)}{I_{J_r}(r,\xi,n)}>0.025 .
\end{equation}
For $n/r\to\infty$, uniformly in $r\ge2$,
\begin{equation}\label{eq:blgrowth}
 \frac{\log A_P(r,n)}r\sim \pi\sqrt{\frac{2(3+k)n}{3r}} .
\end{equation}
\end{theorem}

The two counts in~\eqref{eq:bljump} have identical Chern data at
each rank. The conclusion compares a fixed polarization with a
sequence of polarizations. We leave open the existence of the
anticanonical entropy at a fixed finite ratio.

\paragraph{Context and method.}
The companion paper~\cite[Theorem 1.1]{Comp} treats the edge, bounds the lower and upper limits
in~\eqref{eq:entropy}, and determines their common leading behavior at large ratio. Its interior
upper bound at two is $5.2982$. The edge reduces to an adjacent-dimension Kronecker moduli
space. Okada's limit theorem for coprime Kronecker dimension vectors \cite[Theorem 1.1]{Ok}
gives context for the question. In the interior the extra Chern number $n-r+1$ can grow linearly
with the rank. The two-vertex calculation alone then misses an exponential contribution.

Section~\ref{sec:construction} proves Theorem~\ref{thm:glue} by gluing graded Kronecker
representations and extending their sections. This gives the limit and concavity in
Theorem~\ref{thm:entropy}. For a related use of graded representations
see~\cite[\S\S3--4]{Weist}.

Sections~\ref{sec:scattering}--\ref{sec:variational} give a second proof of existence. We use
Bousseau's scattering diagram and the positivity theorem of Gross, Hacking, Keel and Kontsevich
to express the entropy in terms of horizontal factors (Theorem~\ref{thm:var}).
Section~\ref{sec:independence} extends the comparison to sublinear degree
(Theorem~\ref{thm:sublinear}).

Section~\ref{sec:quantitative} proves strict increase and the bounds for $s(2)$ in
Theorem~\ref{thm:entropy}. Its dual formula leads to the boundary expansion in
Section~\ref{sec:edgeexp} (Theorem~\ref{thm:analytic}). Section~\ref{sec:concavity} gives the
zero-density criterion for strict concavity (Theorem~\ref{thm:zeros}).

Section~\ref{sec:blowups} combines the plane limit with Mozgovoy's blowup formula~\cite{Moz} to
prove Theorem~\ref{thm:blowup}. Section~\ref{sec:polarization} uses wall-crossing and a rank
comparison to prove Theorem~\ref{thm:jump}.

\section{Geometric construction of the entropy}\label{sec:construction}

The shifts in~\eqref{eq:glue} make $\log a_r(n)$ superadditive in the variables $r+3$ and $n+4$.
The main difficulty is to glue two families of Kronecker representations while retaining their
spaces of sections. We first compare the counts at different ranks to control the limit at the
edge.

\subsection{Rank comparison and the edge}\label{sec:geometric}

We recall the edge calculation and the dimension estimate of the companion
paper~\cite[\S2]{Comp}, with the proofs to fix normalizations. We then use a partial extension
and a two-term complex to obtain a graded comparison.

\paragraph{Cohomology and normalization.}
In this subsection $r\ge1$ and $n\ge r-1$ unless specified otherwise.
For coherent sheaves $E,F$ on $S$ write
\[
 \ext^i(E,F)=H^i(R\Gamma(S,\RHom(E,F))),\qquad
 \chi(E,F)=\sum_{i=0}^2(-1)^i\dim_{\CC}\ext^i(E,F).
\]
Write $\Hom(E,F)=\ext^0(E,F)$, $E^*=\mathcal{H}\!om(E,\OO)$ and $E^{**}=(E^*)^*$.
We use $E^\vee=\RHom(E,\OO)$ for the derived dual, which agrees
with $E^*$ for a bundle. Shifts are cohomological,
$\mathcal H^i(K[j])=\mathcal H^{i+j}(K)$. For a family on $B\times S$
use $p:B\times S\to B$, $p_S:B\times S\to S$ and
$J\boxtimes F=p^*J\otimes p_S^*F$. We omit pullbacks when the
base is clear. A universal family has fiber $E$ at $[E]$. Its universal
classes are the components $u_i$ in
$\ch(\EE)=\sum_{i=0}^2 u_i H^i$ and their homogeneous parts,
with $\ch$ the Chern character.

The degree-one spaces $M(r,n)$ are smooth projective and have universal sheaves. Indeed slope
and Gieseker stability agree and semistability implies stability by coprimality. For two sheaves
of this type the group~$\ext^2(E,F)$ vanishes by Serre duality and the slope drop under twisting
by~$\OO(-3)$. The coefficients of~$\chi(E(t))$ in the binomial basis are coprime since the
leading two determine rank and degree integrally. Beauville's proposition and Remark
(a)~\cite[pp.~1--3]{Beau} therefore apply. The K\"unneth components of the universal Chern
character generate rational cohomology, which is even. Riemann--Roch gives
\begin{equation*}
 \chi(E(t))=r\binom{t+2}{2}+t+2-n\,,\quad
 \dim M(r,n)=1-\chi(E,E)=2rn-r^2-r+2=:D_{r,n}\,.
\end{equation*}
The double dual of a slope-stable torsion-free sheaf is slope-stable, by intersecting any
destabilizing subsheaf with the original sheaf. The dual~$B$ of this hull is stable of
degree~$-1$ with~$H^0(B)=H^2(B)=0$. Hence~$\chi(B)=r-1-c_2(B)\le0$. It follows that~$n\ge r-1$
and equality forces local freeness.

On a base~$Y$ with projection~$p:Y\times S\to Y$, normalize a family~$\EE$ by trivializing the
determinant of~$Rp_*(\EE\otimes^{\mathbf L}\OO_\ell(-1))$ for a fixed line~$\ell\subset S$. This
removes the ambiguity of a line bundle from~$Y$ because~$\chi(E(-1))-\chi(E(-2))=1$. We impose
this normalization on universal degree-one families on $M(r,n)\times S$. In particular a
normalized family is isomorphic to the pullback of the normalized universal family along its
classifying map.

\begin{lemma}\label{lem:edge}
For~$R\ge2$ set~$m=R-2$. Then
\begin{equation}\label{eq:kr}
 E_R:=a_R(R-1)=\frac{3}{(m+1)(2m+3)}\binom{4m+6}{m}\,,\qquad E_1=1\,.
\end{equation}
\end{lemma}
\begin{proof}
Duality identifies the edge with the degree~$-1$ space of rank~$R$ and Euler characteristic
zero. Its sheaves are also locally free by the same hull inequality applied directly in
degree~$-1$. In Maiorana's region~\cite[(5.2)--(5.3), Corollary 5.6(d)]{Mai} the required
inequalities reduce to~$-tR<-t<R$ for large~$t>0$ and~$-1\ne-R$. The dimension vector
is~$(R-2,R-1,0)$, leaving three arrows between two vertices and the ordinary Kronecker
stability. More generally, a representation of the three-arrow Kronecker quiver consists of
three maps $A_i:X\to Y$, taken up to simultaneous changes of basis at both vertices. For
dimensions $(a,b')=(\dim X,\dim Y)$ we require
\[
 a\dim V>b'\dim U
 \quad\text{for all nonzero proper pairs }(U,V)\subset (X,Y)
 \text{ with } A_iU\subset V\ \text{for every }i .
\]
This is stability. Semistability replaces $>$ by $\ge$. Here $R-2$ and $R-1$ are coprime.
Weist's formula~\cite[Theorem 6.6]{Weist} with three arrows gives~\eqref{eq:kr} for~$m\ge1$.
At~$m=0$ the representation is simple, and at~$R=1$ the bundle is~$\OO(1)$.
\end{proof}

\paragraph{A dimension bound.}
There are at most three generators of positive complex degree~$j$ (cohomological degree $2j$)
for every~$j\ge1$, by expanding the universal Chern character along~$1,H,H^2$. For $\nu\ge1$
let~$p_\nu(j)$ count ordered~$\nu$-tuples of partitions of total size~$j$, with value zero
for~$j<0$. Counting monomials gives~$b_{2j}(M(r,n))\le p_3(j)$, including~$j=0$ by generation in
degree zero. By duality, for any~$t>0$,
\begin{equation*}
 a_r(n)\le 2e^{tD_{r,n}/2}\prod_{j\ge1}(1-e^{-jt})^{-3}
 \le 2\exp\left(\frac{tD_{r,n}}2+\frac{\pi^2}{2t}\right)\,.
\end{equation*}
For the last inequality expand the logarithm and use~$(e^{jt}-1)^{-1}\le1/(jt)$. Optimization,
with a limit if~$D_{r,n}=0$, gives
\begin{equation}\label{eq:dim}
 a_r(n)\le2e^{\pi\sqrt{D_{r,n}}}.
\end{equation}

Write $T_{r,n}(q)=\sum_{j\ge0}b_{2j}(M(r,n))q^j$. For polynomials in $q$, $P\preceq Q$ means
$[q^i]P\le[q^i]Q$ for every $i\ge0$, where brackets extract coefficients. For integers $0\le
j\le N$ we use $\qbin{N}{j}=\prod_{i=1}^j(1-q^{N-j+i})/(1-q^i)$ for the Gaussian binomial,
evaluating the polynomial at $q=1$ when needed.

\begin{prop}\label{prop:rank}
Let $r\ge1$, $n\ge r-1$ and $k=n+1-r$. For $0\le j\le k$ and $R=r+j$,
\begin{equation}\label{eq:rank}
 T_{r,n}(q)\qbin{k}{j}\preceq T_{R,n}(q)\qbin{n+R}{j}.
\end{equation}
In particular, for $k>0$,
\begin{equation}\label{eq:step}
 a_r(n)\le \frac{n+r+1}{n+1-r}\,a_{r+1}(n).
\end{equation}
\end{prop}
\begin{proof}
Take $j>0$. Slopes and Serre duality give $\Hom(E,\OO)=\ext^2(E,\OO)=0$. Thus on $B=M(r,n)$ the bundle
$A=\mathcal H^1(Rp_*\RHom(\EE,\OO))$ has fiber $\ext^1(E,\OO)$
and rank $k$ by Riemann--Roch and base change.
We write $\Gr_B(j,A)$ for the bundle of $j$-dimensional subspaces
of the fibers of $A$, with the base omitted when clear. For
$\pi:Y=\Gr_B(j,A)\to B$ the tautological subbundle $J\subset\pi^*A$
defines a partial universal extension
\begin{equation}\label{eq:partial}
 0\longrightarrow J^\vee\boxtimes\OO\longrightarrow\FF\longrightarrow\EE\longrightarrow0 .
\end{equation}
The relative derived Hom pushed to the base is concentrated in degree one, so the inclusion
lifts globally. The middle term is flat and normalized since $\chi(\OO_\ell(-1))=0$.

On a fiber a destabilizing subsheaf of smaller rank would have degree at least one. Its
intersection with the trivial subbundle has nonpositive degree. Hence its image $I\subset E$ has
full rank, degree one and finite colength by stability. The intersection has degree zero and
rank less than $j$. Its generic span is constant by the Pl\"ucker coordinates of its
determinant. Push out by a nonzero functional on $J^\vee$ annihilating this span. The resulting
extension splits over $I$, since the lift descends to $I$. Its class is nonzero by the inclusion
$J\subset\pi^*A$, and restriction to $I$ is injective because $\ext^1(E/I,\OO)=0$ for finite
length. This proves stability and gives $f:Y\to M(R,n)$.

Let $\WW$ be universal on the latter space times $S$. For independent linear forms $x,y$ take
the complex in degrees $-1,0$
\[
 \mathcal C=[\WW(-1)^{\oplus 2}\xrightarrow{(x,y)}\WW].
\]
On the fiber $W=\WW|_{\{[W]\}\times S}$ let $K,Q$ be the kernel and cokernel. The Koszul map
$W(-2)\to K$ is injective by torsion-freeness. Its cokernel and $Q$ are supported at the
intersection point. Thus $H^2(K)=0$ since $H^2(W(-2))=0$, and $H^0(K)=0$ since $H^0(W(-1))=0$
for $R\ge2$. The triangle $K[1]\to\mathcal C_W\to Q$ gives hypercohomology only in degree zero.
By perfect base change $L=Rp_*\mathcal C$ is a bundle of rank $\chi(W)-2\chi(W(-1))=n+R$. The
two-term description injects $H^0(W)$ into $L_W$. Consequently~\eqref{eq:partial} induces a
subbundle $J^\vee\subset f^*L$, even when $\dim H^0(W)$ jumps.

The map $Y\to\Gr(j,L)$ pulls back the tautological subbundle to $J^\vee$. Its cohomological
image contains all universal components of $\EE$ by~\eqref{eq:partial}. These and the Chern
classes of $J$ generate by Beauville and the Grassmann bundle formula. The graded surjection
gives~\eqref{eq:rank}. Set $j=1$ and $q=1$ for~\eqref{eq:step}.
\end{proof}

At $j=k$ the comparison and Stirling's formula give
\begin{equation}\label{eq:edgeupper}
 a_r(n)\le E_{n+1}\binom{2n+1}{k},\qquad
 \log E_r=r\log(256/27)-\tfrac52\log r+O(1).
\end{equation}
For a matching elementary lower bound we recall the distinct-point argument of~\cite[\S2]{Comp}.

\begin{prop}\label{prop:lower}
For~$r\ge1$ and~$n=r-1+k$ with~$k\ge0$, one has~$a_r(n)\ge E_r\binom{n}{k}$.
\end{prop}
\begin{proof}
Let~$\FF$ be universal on~$M(r,r-1)\times S$. Choose~$k$ distinct points~$p_i$ off~$\ell$. Over
the edge form the fiber product~$Y$ of the projective bundles of line quotients of~$\FF|_{p_i}$,
with quotient lines~$L_i$ and~$z_i=c_1(L_i)$. On~$Y\times S$ take the kernel
\begin{equation*}
 0\longrightarrow\EE\longrightarrow\FF\longrightarrow
 \bigoplus_{i=1}^k L_i\boxtimes\OO_{p_i}\longrightarrow0\,,
\end{equation*}
where pullbacks are understood. This flat family is stable by inclusion and normalized because
the points avoid~$\ell$. It defines~$f:Y\to M(r,n)$.

The classes of the quotient lines can be detected symmetrically. In the Grothendieck group use
the derived dual~$\EE^\vee=\RHom(\EE,\OO)$. Every fiber of~$\FF^\vee$ is acyclic by the edge
calculation. Since $(\OO_{p_i})^\vee\simeq\OO_{p_i}[-2]$ up to a constant line, we obtain
\begin{equation*}
 [Rp_*\EE^\vee]=-\sum_{i=1}^k [L_i^{-1}]\,.
\end{equation*}
The left side comes from~$M(r,n)$ by base change. Its Chern character recovers all positive
power sums in the~$z_i$, hence all symmetric polynomials over~$\QQ$. The original exact sequence
now recovers every K\"unneth component of~$\ch(\FF)$ in the image of~$f^*$ as well. By Beauville
this includes the entire base cohomology. By the projective bundle formula the monomials
with~$0\le\deg_{z_i}<r$ form a free basis over that base. Sums over their distinct permutation
orbits remain independent and their number is the number of multisets of size~$k$ from~$r$
symbols, namely~$\binom{r+k-1}{k}$. This proves the bound, including the empty product.
\end{proof}

For $\lambda\ge1$ and integers $N\ge1$ set
\[
 \mathcal R_N(\lambda)=\{(r,n)\in\ZZ^2:r\ge N,\ n\ge r-1,\
                       |n/r-\lambda|\le 1/N\}.
\]
Define $s_+(\lambda)$ and $s_-(\lambda)$ as the limits as $N\to\infty$
of the supremum and infimum, respectively, of $r^{-1}\log a_r(n)$
on $\mathcal R_N(\lambda)$. The preceding bounds give $s_-(1)=s_+(1)=\log(256/27)$.
Thus $s(1)$ exists, and
\[
 s_\pm(1+x)=s(1)+x\log(1/x)+O(x)\qquad (x\downarrow0).
\]
Indeed both binomials have this same logarithmic correction after division by $r$, by Stirling's
formula with error $O(\log(n+2)/r)$ uniform to the edge.

\subsection{Gluing Kronecker representations and their sections}\label{sec:glue}

We first prove~\eqref{eq:glue} by a geometric construction. Keeping the degree equal to one
amounts to preserving the difference of the two Kronecker dimensions. The additional condition
away from the edge is that a specified space of sections must survive the gluing. We arrange for
\emph{all} sections to extend by solving five linear equations at the new source vertices.

\paragraph{A relative incidence variety.}
Fix $r\ge2$, $n\ge r-1$ and write $h=n+1-r$,
$L=H^0(\OO(1))$, $V=L^\vee$. We use $\Omega^1=\Omega^1_S$ for
the cotangent bundle and $T_S=(\Omega^1)^\vee$. By the equivalence used in Lemma~\ref{lem:edge},
an edge bundle $F$ of rank $n+1$ is given by
\begin{equation}\label{eq:twoTerm}
 0\to X\otimes\OO(-1)\xrightarrow{A}Y\otimes\Omega^1(1)\to F^\vee\to0,
 \qquad (\dim X,\dim Y)=(n-1,n).
\end{equation}
Indeed these are the two nonzero terms for the second collection of \cite[\S5.2, Theorem 5.4,
Corollary 5.6(d)]{Mai}. Here $X,Y$ also denote tautological bundles on the stable Kronecker
quotient. The only ambiguity is simultaneous tensoring by a line. Normalize by
\[
 D(X,Y)=\det Y\otimes(\det X)^{-1}\simeq\OO .
\]
This is possible because $D$ has weight one under the common scalar. More explicitly, tensor
each standard vertex representation by the inverse character of $D$ before descending from the
stable locus. The scalar acts trivially on these twists and the effective base change group acts
freely. This also constructs the bundles for $n=1$, with $X=0$. The determinant used in
\S\ref{sec:geometric} for $F$ is $D^{-1}$ up to a constant line, by
$T_S(-1)|_\ell\simeq\OO_\ell(1)\oplus\OO_\ell$.

The arrow space $H^0(\Omega^1(2))$ identifies with $\bigwedge^2 L$ by the Euler sequence. Choose
a basis $(K_i)_{i=-1,0,1}$ of this space, viewed as alternating maps $V\to L$. The differential
is $A=\sum_{i=-1}^1 A_i\otimes K_i$ for maps $A_i:X\to Y$. Dualizing~\eqref{eq:twoTerm} gives a
map
\[
 K_A:Y^\vee\otimes V\longrightarrow X^\vee\otimes L,\qquad
 H^0(F)=\ker K_A.
\]
Explicitly, for $y:Y\to V$ and $\xi\in X$ we have
$K_A(y)(\xi)=\sum_{i=-1}^1 K_i(y(A_i\xi))$. A section of $F$ thus
amounts to such a $y$ satisfying $K_A(y)=0$.

\begin{lemma}\label{lem:inc}
The space $M(r,n)$ is the zero scheme of the map from the tautological $h$-plane $U$ to
$X^\vee\otimes L$ induced by $K_A$ on the relative Grassmannian $\Gr(h,Y^\vee\otimes V)$ over
the edge. Its rational cohomology is generated by the Chern classes of $X,Y,U$.
\end{lemma}
\begin{proof}
The extension~\eqref{eq:partial} at $j=h$ produces an edge bundle and the indicated plane of
sections $U=J^\vee$ in the notation of that extension. Conversely, take such a plane in
$H^0(F)$. For $h>0$ the saturation $B$ of the image of evaluation has rank $t\le h<n+1$ and
nonnegative degree by generic generation. Stability forces degree zero. Choose $t$ generically
independent sections. Their determinant in $\det B^{**}$ is a nonzero constant, so they identify
$\OO^t$ with $B^{**}$. This forces $B=B^{**}$ and $h=t$ by independence. Thus evaluation gives a
saturated trivial subsheaf. Its quotient $E$ is torsion-free, possibly singular. A subsheaf of
$E$ of smaller positive rank and positive degree would lift by inverse image to a destabilizing
subsheaf of $F$. Hence $E$ is stable. Since $H^0(F^\vee)=H^1(F^\vee)=0$, the connecting map
$U^\vee\to\ext^1(E,\OO)$ is an isomorphism. For $h=0$ the assertion is immediate.

These constructions hold in families. The dual of~\eqref{eq:twoTerm} identifies the relative
sections after each base change with the kernel of the pulled-back bundle map, by the cohomology
of $T_S(-1)$ and $\OO(1)$. Fiberwise injectivity as a map of sheaves on $S$ gives flatness of
the quotient by the local criterion of flatness. In the reverse direction the relative Ext
bundle commutes with base change, and the connecting isomorphism recovers the original
extension. Changing the trivialization of a family tensors $X,Y$ by a common line and $U$ by its
inverse, which does not change the incidence point. This verifies the inverse maps without
assuming that $\ker K_A$ has constant rank. Finally the family given by the quotient has class
\[
 [Y^\vee\boxtimes T_S(-1)]-[X^\vee\boxtimes\OO(1)]-[U\boxtimes\OO].
\]
Its universal components generate by Beauville, which proves the last assertion.
\end{proof}

\paragraph{Weights and generators on the fixed set.}
For the torus $T=\CC^*$ and an equivariant bundle $B$ over a fixed base write
$B_j=\{\xi\in B:t\cdot\xi=t^j\xi\text{ for all }t\in T\}$ for the weight-$j$ summand, $j\in\ZZ$.
Write $\CC_j$ for the corresponding one-dimensional representation and $Z^T$ for the fixed locus
of a $T$-variety $Z$. Take a weight basis of $V$ with weights $-1,0,1$. In coordinates choose
\begin{equation}\label{eq:skew}
 K_-(a,b,c)=(b,-a,0),\quad
 K_0(a,b,c)=(c,0,-a),\quad
 K_+(a,b,c)=(0,c,-b).
\end{equation}
Use the subscripts $-,0,+$ for $-1,0,1$. The weight of $K_i$ in $\bigwedge^2 L$ is $-i$ for
$i=-1,0,1$. Act on the matrices by $A_i\mapsto t^{-i}A_i$ and on sections by the action on $V$.
The incidence equations are equivariant. The descended bundles are linearized and on the fixed
set have the grading
\begin{equation}\label{eq:grad}
 A_i(X_j)\subset Y_{j+i},\qquad
 \operatorname{wt}(Y_j^\vee\otimes V_l)=l-j .
\end{equation}
In fact the inverse base change returning the translated representation to the original one
gives the weight action on the normalized vertex bundles. Before normalizing again by $D$, one
may shift both vertex gradings by the same integer if the section grading is shifted oppositely.

Use Borel equivariant cohomology $H_T^*(Z)=H^*(ET\times_T Z)$, where $ET$ is a contractible free
$T$-space, $BT=ET/T$ and $\tau=c_1^T(\CC_1)$, so $c_1^T(\CC_j)=j\tau$.

On the whole fixed set the Chern character components of all weight summands of $X,Y,U$,
including their locally constant ranks, generate cohomology. To see this, take ordinary basis
monomials in the generators of Lemma~\ref{lem:inc}. Their equivariant lifts form a free basis
over $\QQ[\tau]=H^*(BT)$ by Leray--Hirsch. Borel localization \cite[Theorem 9]{Web} gives an
isomorphism on restriction to the fixed set after inverting $\tau$. Specializing $\tau=1$ now
gives generation by the restrictions, which are polynomials in the weight-summand classes and
ranks. For example the restricted total equivariant Chern polynomial of a summand of weight $w$
and rank $e$ becomes $\sum_{j=0}^e c_j z^j(1+wz)^{e-j}$ at $\tau=1$. This argument includes the
degree-zero idempotents separating the connected components. It also gives
\begin{equation}\label{eq:fixed}
 \dim H^*(M(r,n)^T)=\dim H^*(M(r,n))=a_r(n).
\end{equation}

\paragraph{Five new sources.}
For two inputs write $M_i=M(r_i,n_i)$ and $h_i=n_i+1-r_i$. Work componentwise over
$B=M_1^T\times M_2^T$. Shift the gradings so the first target ends at weight zero and the second
starts at weight six. The old source weights are then at most zero on the left and at least six
on the right. Indeed for a stable representation of dimensions $(n-1,n)$ every nonzero source
subspace $W$ satisfies
\begin{equation}\label{eq:expand}
 \dim\sum_i A_i(W)\ge\dim W+1.
\end{equation}
This is the Kronecker slope condition, using integrality and including the full source. A vector
beyond the indicated range would have at most one nonzero arrow.

Take the product of the projective bundles of lines $\ell_1\subset Y^{(1)}_0$ and $\ell_2\subset
Y^{(2)}_6$, with projection $p:I\to B$. Tensor the old vertex bundles on side $i$ by
$\ell_i^\vee$, and its sections by $\ell_i$, assigning weight zero to the twisting lines. Both
endpoint lines now have canonical generators in $\ell_i\otimes\ell_i^\vee$, with endpoint
weights still zero and six. Insert a trivial one-dimensional target at each of $1,2,4,5$ and a
trivial one-dimensional source at each of $1,2,3,4,5$. The table gives all nonzero new arrows,
each taking the generator to the designated target generator. A dash denotes zero.
\[
\begin{array}{c|ccc}
 \text{source weight}&A_-&A_0&A_+\\ \hline
 1&\ell_1&1&2\\
 2&1&2&-\\
 3&2&-&4\\
 4&-&4&5\\
 5&4&5&\ell_2
\end{array}
\]
For stability it suffices to test graded $W$ because the failure locus of~\eqref{eq:expand} in a
Grassmannian is closed by a rank condition and is invariant, so a one-parameter limit gives a
graded witness. The new sources lie at distinct weights disjoint from the old sources. They
connect successive targets in the path with target weights $0,1,2,4,5,6$. Any $j>0$ of them
therefore span at least $j+1$ target lines. Each nonzero old source part gives one extra target
dimension, paying for its possible overlap with the single endpoint line on its side. If no new
source occurs, stability follows directly from the old parts. This proves~\eqref{eq:expand}.

\paragraph{Extending the sections.}
Let $y_0=(a,b,c)$ and $y_6=(A,B,C)$ be the endpoint values of two old sections. Extend by the formula
\begin{equation}\label{eq:bridge}
 y_1=(0,-a,-b),\quad y_2=(0,0,a),\quad
 y_4=(C,0,0),\quad y_5=(-B,-C,0).
\end{equation}
By~\eqref{eq:skew} the first new equation reads $(b,-a,0)+(-b,0,0)+(0,a,0)=0$, the second reads
$(-a,0,0)+(a,0,0)=0$, and both terms in the third vanish. The fourth and fifth give
$(0,0,-C)+(0,0,C)=0$ and $(0,-C,0)+(0,0,B)+(0,C,-B)=0$. The map is graded by~\eqref{eq:grad}.
Its graph retains the two old section spaces in disjoint weight ranges, respectively $\ge-1$ and
$\le-5$. Projection to the old targets is its inverse on the image. Thus $h'=h_1+h_2$. There are
four additional targets, so $n'=n_1+n_2+4$ and $r'=n'+1-h'=r_1+r_2+3$. We have a morphism
\[
 q:I\longrightarrow M(r',n')^T.
\]

\begin{proof}[Proof of the gluing inequality~\eqref{eq:glue}]
Let $X',Y',U'$ be the normalized vertex and section bundles for the output, using
$D(X',Y')\simeq\OO$. We show $p^*H^*(B)\subseteq q^*H^*(M(r',n')^T)$. On each connected
component of the target fixed set meeting the image, list the target weights with multiplicity
in increasing order. The $(n_1+1)$-st weight is the first inserted target. Subtract one from
this weight to obtain the shift $\gamma$ of the entire construction. This prescription is
constant on that component. Take the two blocks of $X',Y'$ at weights $\le\gamma$ and
$\ge\gamma+6$, and split $U'$ at weights $\ge-1-\gamma$ and $\le-5-\gamma$. Call the resulting
bundles $X'_i,Y'_i,U'_i$, with $i=1,2$ now indexing blocks rather than weights. Put
$D_i=D(X'_i,Y'_i)$. The bundles
\[
 X'_i\otimes D_i^{-1},\qquad Y'_i\otimes D_i^{-1},\qquad U'_i\otimes D_i
\]
pull back to the original normalized triples, including their weights. Indeed the common line of
each vertex block occurs exactly once in $D_i$, and the graph~\eqref{eq:bridge} identifies the
section block with the inversely twisted old sections. The determinant correction cancels the
weight shift for the same reason.

The Chern character components of these weight summands, ranks included, extend componentwise,
taking zero on components missing the image. The fixed-set generation argument proves the
inclusion even if different source components have the same dimension data. The map $p^*$ is
injective by the projective bundle formula. Taking dimensions in~\eqref{eq:fixed} and using
K\"unneth proves~\eqref{eq:glue}.
\end{proof}

\paragraph{From exact superadditivity to a limit.}
For integers $N\ge R\ge5$ define $f(R,N)=\log a_{R-3}(N-4)$. It is nonnegative by
Proposition~\ref{prop:lower} and superadditive by~\eqref{eq:glue}. Fix a block $(R,N)$, $N>R$,
and a sequence $R_j\to\infty$, $N_j/R_j\to\lambda>1$. With
\[
 k_j=\left\lfloor\min\left\{\frac{R_j-5}{R},\frac{N_j-R_j}{N-R}\right\}\right\rfloor
\]
the remainder lies in the domain. Hence $f(R_j,N_j)\ge k_j f(R,N)$ eventually, giving
\[
 s_-(\lambda)\ge\frac{f(R,N)}R
   \min\left\{1,\frac{\lambda-1}{N/R-1}\right\}.
\]
The shifts by three and four do not change the limiting ratios or normalized logarithms
by~\eqref{eq:dim}. Take blocks along a sequence realizing $s_+(\lambda)$ to prove equality. The
edge was settled in \S\ref{sec:geometric}. The same argument for $N=R$ uses only the rank
constraint in $k_j$. Thus every block with $N/R\le\lambda$ gives a lower bound, and taking
$N=\lfloor\lambda R\rfloor$ proves~\eqref{eq:blocks}. Adding two sequences with rank fractions
tending to $\theta$ and $1-\theta$ proves concavity. Formula~\eqref{eq:blocks} gives
monotonicity. Finiteness gives interior continuity and local Lipschitz continuity by concavity,
and~\eqref{eq:edgeupper} gives continuity at one. This proves existence independently of
scattering.

\section{The scattering diagram of the projective plane}\label{sec:scattering}

To compare different degrees, we use the factorization of wall functions in the plane scattering
diagram. The elementary factors have nonnegative exponents, even when the coefficients of their
logarithms have different signs. This positivity lets us follow individual contributions through
a sequence of collisions.

\subsection{Positive factors and the collision rule}\label{sec:diagram}

In Sections~\ref{sec:scattering}--\ref{sec:independence} the real coordinates $T,Y$ replace the
torus and target bundle of \S\ref{sec:glue}. Set $(T,Y)=(-x,-y)$ in Bousseau's plane. A charge
$a=(r,d,c)\in\ZZ^3$ with $(r,d)\ne(0,0)$ records the rank, degree and \emph{negative} Euler
characteristic of a numerical class. Thus $c=-\chi(E)$ when the class is represented by $E$. We
also write $a=(r_a,d_a,c_a)$. Write $\ell=-\ch_2=r+3d/2+c$. In particular degree one and second
Chern number $n$ give $c=n-r-2$. Write $\dot T,\dot Y$ for derivatives in a forward parameter.
The supporting line, allowed direction and forward velocity are
\begin{equation}\label{eq:line}
 rY+dT=\ell,\qquad d+rT>0,\qquad (\dot T,\dot Y)=(r,-d)
 \qquad(Y<T^2/2).
\end{equation}
At a point $P=(T,Y)$ the first equation fixes $c=r(Y-1)+d(T-3/2)$. We use formal monomials $z^a$
with $z^az^{a'}=z^{a+a'}$. At $P$ use charges through $P$ of positive order $2(d+rT)$ and formal
series having only finitely many terms below any order bound. The order is additive. Products,
brackets and exponentials are computed at each finite order.

A wall is a directed segment or ray on such a line equipped with a formal automorphism. A joint
is an endpoint in the open domain or a meeting of nonparallel walls. An ordinary point of a line
is a point away from joints. Incoming and outgoing refer to the parts before and after a joint
in the forward direction. A wall function encodes the action by a power determined by the
integral normal, as specified below. The two initial rays at each integral $T=m$ are tangent to
the parabola, with rank-degree pairs $(1,-m),(-1,m)$. Both carry the elementary function
$(1+z^a)^3$ for the corresponding charge.

\paragraph{Convention and input theorems.}
We use Bousseau's classical positive specialization \cite[Definitions 1.39, 2.23, Theorem
5.11]{Bo} in the convention of Gross--Rezaee \cite[Remark 1.5, Definition 1.12 and footnote 1,
Theorems 1.13 and 1.15]{GR}. Their footnote corrects the crossing sign in Bousseau's Definition
1.6. The original plane uses the label $m_a=(r,-d)$ and velocity $-m_a$. Negating the
coordinates gives~\eqref{eq:line}. For $a'=(r',d',c')$ put $\Delta(a,a')=rd'-dr'$. We use the
bracket
\[
 [z^a,z^{a'}]=3(rd'-dr')z^{a+a'} .
\]
We multiply operators by composition, the rightmost acting first. In the incoming word $a$
precedes $a'$ if $rd'-dr'>0$, and the outgoing word has the reverse angular order. Indeed the
incoming semicircle is crossed in reverse word order with positive sign in the cited convention.
Consistency equates the two words. Directions lie in a common open half-plane
by~\eqref{eq:line}.

Write $g_a=\gcd(|r|,|d|)$, with $\gcd(r,0)=|r|$ for $r\ne0$. The primitive normal acts by
$n_a(a')=\Delta(a,a')/g_a$. A wall function $f=1+\sum_{k\ge1}f_k z^{ka_0}$ on the direction of
$a$, with $a_0=a/\gcd(|r|,|d|,|c|)$, acts by $z^{a'}\mapsto z^{a'} f^{n_a(a')}$. For a
Hamiltonian $\mathcal H$ the associated automorphism is $\exp(\operatorname{ad}_{\mathcal H})$
with $\operatorname{ad}_{\mathcal H}(B)=[\mathcal H,B]$. A factor $(1+z^a)^A$ has Hamiltonian
\begin{equation}\label{eq:dilog}
 \frac{A}{3g_a}\sum_{j\ge1}\frac{(-1)^{j-1}}{j^2}z^{ja}.
\end{equation}
Indeed its exponentiated adjoint action on $z^{a'}$ multiplies by $(1+z^a)^{A(rd'-dr')/g_a}$.
This explains the initial exponent three.

At an ordinary point let $L_a$ be the coefficient of $z^a$ in the Hamiltonian for the product on
its line. Write $A_a$ for the exponent of $(1+z^a)$ in the elementary factorization of this
product. An absent exponent or coefficient is set to zero in its own expansion. We call $a$
active when $A_a>0$. One-sided values at joints are taken along the line, and the superscript
$\infty$ means an eventual value in the forward direction. The notation $j\mid a$ means $j\ge1$
divides $r,d,c$.

\begin{lemma}\label{lem:positive}
Each wall function has a unique product expansion in elementary factors with nonnegative
integral exponents $A_a$. Each exponent is nondecreasing along its line in the forward
direction. At an ordinary point the Hamiltonian coefficient $L_a$ satisfies
\begin{equation}\label{eq:log}
 L_a=\sum_{j\mid a}\frac{(-1)^{j-1}A_{a/j}}{3g_{a/j}j^2},
\end{equation}
where divisibility concerns all three entries. For $r>0$ an active factor implies that some
positive rational multiple of its class admits a Gieseker semistable sheaf. The eventual
degree-one exponent is $3a_r(n)$.
\end{lemma}
\begin{proof}
Use the local completion at each joint. Extend incoming factors through the joint as lines with
separate variables in a free monoid, and map their generators to the opposite lattice vectors.
Gross--Hacking--Keel--Kontsevich \cite[Proposition C.13]{GHKK} give additional outgoing rays
with positive integer powers of elementary binomials. The result allows nonprimitive images.
Specializing the variables just adds exponents. Uniqueness follows by extracting the lowest
remaining power in each direction. The construction applies at every finite order for the
positive local filtration $2(d+rT)$ of \cite[Propositions 1.9 and 1.29, \S1.3]{Bo}. The order
adds at joints and is nondecreasing along rays. Thus at a fixed order the completion uses finite
local data and agrees with the consistent diagram by uniqueness. Passing through the orders
proves persistence and~\eqref{eq:log}. Factor values at joints mean one-sided values throughout.

For positive rank twist by $\OO(j)$ for a fixed integer $j$ with $d+jr>0$. Then $y'=y-jx-j^2/2$
tends to $+\infty$ along the forward line. By \cite[Lemmas 2.24 and 6.1, Proposition 2.25]{Bo}
the terminal coefficients are Gieseker coefficients after twisting, and the twist preserves
Gieseker stability. Equation~\eqref{eq:log} is triangular. A persistent factor forces some
nonzero Hamiltonian coefficient at its class or a divisor, hence a nonempty moduli space by
\cite[Theorem 1.15]{GR}. For degree one there is no divisor correction. The signed intersection
Euler characteristic in that formula has positive sign here, since the smooth moduli space has
even dimension and the self-pairing $\chi(a,a)=-r^2-3rd-d^2-2rc$ is odd. This gives the asserted
factor three. In degree minus one the same argument gives $3 I_{-1}(r,n)$.
\end{proof}

\paragraph{An elementary collision rule.}
In a local angular word we can sort an adjacent inverted pair by its two-line completion,
retaining both old factors and placing all the new ones between them. This terminates at each
finite order. Label occurrences separately. Each pair crosses at most once and new occurrences
have strictly higher order than either parent, giving finiteness by induction. Moreover one can
perform any specified sequence of inverted swaps on a selected subsequence. For two selected
neighbors, sort just the intervening closed interval until the endpoints cross. No other
selected letter is moved. Unselected letters can therefore be ignored for a lower bound.
Positive powers may first be split into smaller powers.

For two nonparallel inputs $a,b$ with powers $A,B\in\ZZ_{>0}$, the contribution at $a+jb$ of
degree one in the first variable, for $j\ge1$, is
\begin{equation}\label{eq:swap}
 A\frac{g_{a+jb}}{g_a}
 \binom{B|r_a d_b-d_a r_b|/g_b}{j}.
\end{equation}
Keep the variables separate and reduce modulo the square of the first. Conjugating across the
second multiplies the first monomial by the binomial power with positive exponent,
by~\eqref{eq:dilog} and the incoming order. Recovering the primitive-normal exponent
gives~\eqref{eq:swap}, since this first-degree term has no covers. Positivity before
specialization makes it a lower bound afterwards. For $j=1$ it is at least $AB$, since the
determinant is divisible by $g_ag_b$. For several parallel second inputs take the product of the
binomial expansions. In particular the ray
\[
  w_p=(0,1,p),\qquad T=3/2+p,\quad p\in\ZZ,
\]
has exponent at least three below $Y=T^2/2-1/8$. The two initial tangents at $T-1/2,T+1/2$ give
this ray by~\eqref{eq:swap}.

\subsection{A projective change of coordinates}\label{sec:region}

Every active class satisfies $d^2+2r\ell\ge0$. The initial discriminants vanish, and at any
joint the inequality is equivalent to
$d+rT\ge |r|\sqrt{T^2-2Y}$, which is preserved under addition. The discriminant is constant
along a line. For $Y>1,\ T>3/2$ use coordinates $(v,u)$, with $v$ on the horizontal axis and $u$
on the vertical axis, given by
\begin{equation}\label{eq:uv}
 u=\frac1{Y-1},\qquad v=\frac{T-3/2}{Y-1},\qquad
 cu=r+dv,\qquad (\dot v,\dot u)=u^2(c,d).
\end{equation}
We will use $v>3$. This entire quadrant in $(v,u)$ is in the domain, since
$Y=1+(T-3/2)/v<T^2/2$. No initial tangency occurs there.

\begin{lemma}\label{lem:region}
For every active charge in $u>0,\ v>3$, we have $c\ge0$, $r+d$ is a positive integer, and $c=0$
requires $d<0$, $r=v|d|$. Along $v=S$ for any integer $S>3$ (in the scattering arguments $S$ now
denotes an integer), the input
\[
  e_S=(S,-1,0)
\]
has constant exponent $3E_S$. For $\rho,h\ge1$ the horizontal exponent at $(\rho,0,h)$ has
attained its terminal value $A_{(\rho,0,h)}^\infty$ strictly before $v=4\rho$.
\end{lemma}
\begin{proof}
If $r<0$, then $d>T|r|$. If $d<0$, then $r>0$ and $\delta=|d|/r<T$. The discriminant inequality
gives $Y\ge \delta T-\delta^2/2>\delta T/2$, so $\delta<2Y/T<3$. By Lemma~\ref{lem:positive} a
positive multiple has a semistable sheaf of slope in $(-3,0)$. Its $H^0$ and $H^2$ vanish, hence
$c\ge0$. For $d\ge0$, $r+dv>0$ directly. Now~\eqref{eq:uv} gives all the stated sign
restrictions. Inputs with $c=0$ cannot be produced by nonparallel inputs in this region. They
move toward smaller $u$ at constant $v$. Their terminal value for $e_S$ follows by duality on
the edge in \S\ref{sec:geometric}.

To create a horizontal factor requires negative degree, whose $r+d$ is at least $v-1$. Thus
$v\le \rho+1<4\rho$ at any such creation in this quadrant. This proves stabilization even when
there are other charges on the same line.
\end{proof}

The stopping bound also gives a finite input range. Evaluate at
$v=4\rho$, so $T_0=3/2+4h$ and $Y_0=1+h/\rho$.
Along any incoming path put $\xi=T^2/2-Y$. On every segment,
\[
 \dot\xi=d+rT>0,\qquad
 \left|\frac{dT}{d\xi}\right|=\frac{|r|}{d+rT}
 \le (2\xi)^{-1/2}.
\]
Integrating along the path shows that every initial tangency $m$
contributing here satisfies $|m-T_0|\le\sqrt{T_0^2-2Y_0}$.
The order of a contributing ancestor is at most $2\rho T_0$ by
monotonicity and additivity. There are thus finitely many initial
rays to retain at the finite order of Lemma~\ref{lem:positive}.

For example, $e_4$ and $w_1$ meet at $(v,u)=(4,4)$. The edge formula gives $E_4=13$. The
determinant has absolute value four, and the sum has normalizing factor $g=4$.
Thus~\eqref{eq:swap} gives
$A_{(4,0,1)}^\infty\ge 39\cdot 3\cdot 4\cdot 4=1872$. This is a contribution to an elementary
exponent, with both the pairing and the change to the primitive normal included.

At $Y\le1,\ T>3/2$, a negative degree would again force $0<|d|/r<3$, contradicting
$c=r(Y-1)+d(T-3/2)<0$. Horizontal factors have positive rank and $Y\ge0$. None occur at $0<Y<1$,
since a semistable sheaf of that slope zero and normalized Euler characteristic $1-Y>0$ has a
section by duality. The resulting $\OO$ would destabilize it. At $Y=0$ the only factor is the
initial $(1+z^{\OO})^3$, where the charge is $(1,0,-1)$. Indeed negative degree is impossible
there for every $T>0$ by the discriminant bound. At $Y=1$ the exponent $A_m^0$ at $(m,0,0)$ is
constant for $T>3/2$. Crossing $w_1$ gives $A_m^0\le3a_m(m+3)$, so
\begin{equation}\label{eq:terminal}
 \log(1+A_m^0)\le m s(1)+o(m).
\end{equation}

\subsection{Stable support, multiple covers and reflection}\label{sec:ic}

For positive rank let $A_a^\infty$ denote the terminal exponent in Lemma~\ref{lem:positive}.
Recall $a=(r,d,c)$ with $c=-\chi=n-r-d(d+3)/2$. Put $n=r+c+d(d+3)/2$, $M^{\rm st}_a=M^{\rm
st}(r,dH,n)$ and $I_a=I_d(r,n)$ for the total intersection Betti number on the stable support of
Section~\ref{sec:main}. We will identify $A_{(R,0,h)}^\infty$ with the recursively defined
$A(R,h)$ for $h>0$. We first relate the terminal exponents to the total intersection Betti
numbers of individual charges, and then explain why changing the sign of the degree is allowed
in the presence of strictly semistable sheaves.

\begin{prop}\label{prop:cover}
For $a=(r,d,c)\in\ZZ^3$ with $r>0$ let $g_a=\gcd(r,|d|)$. Write $\mathbf 1_E$ for the indicator
of a condition $E$. Then
\begin{equation}\label{eq:binary}
 3g_a I_a=A_a^\infty-
 \mathbf 1_{\{4\mid r,\ 4\mid d,\ 2\mid c\}} A_{a/2}^\infty .
\end{equation}
A term with zero indicator is omitted. For $R,h\ge1$ this identifies $A_{(R,0,h)}^\infty=A(R,h)$, with
\[
 3R I_0(R,R+h)=A(R,h)-
 \mathbf 1_{\{4\mid R,\ 2\mid h\}} A(R/2,h/2)\qquad(h>0).
\]
\end{prop}
\begin{proof}
Use Bousseau's stable-support convention \cite[\S2.4 and \S6.1]{Bo}. For the covering terms
start from the full rational Hamiltonian \cite[Definitions 2.16--2.20, Theorems 5.9 and
5.11]{Bo}, taking its classical positive specialization as in Definition 2.23. The
specialization is made on all coefficients, including powers of a smaller charge even when the
multiple itself has empty stable locus. By \cite[Theorem 6.2]{Bo} the relevant intersection
cohomology is Hodge--Tate, so its alternating Euler characteristic is $I_a$.
Write $Q_a=\chi(a,a)$ for the Euler form. Riemann--Roch gives
\[
 Q_a=-3dr-r^2-d^2-2rc\equiv rd+r+d\pmod2.
\]
When the stable locus is nonempty it has dimension $1-Q_a$. The contribution from $I_a$ to the
coefficient of $z^{ka}$ in the terminal Hamiltonian, $k\ge1$, is therefore
\[
 (-1)^{Q_{ka}-1}(-1)^{1-Q_a}\frac{I_a}{k^2}
 =(-1)^{(k^2-1)Q_a}\frac{I_a}{k^2}.
\]
The first sign combines the initial minus in \cite[Definition 2.16]{Bo} with the quadratic
refinement $(-1)^{Q_{ka}}$ in the proof of \cite[Theorem 5.11]{Bo}. The second is the signed
cohomological normalization. In particular for odd $Q_a$ the series contributed is $I_a D(z^a)$
where $D(z)=-\Li_2(-z)$ and $\Li_2(z)=\sum_{k\ge1}z^k/k^2$. For even $Q_a$ it is
$I_a\Li_2(z^a)$. In formal series,
\[
 \Li_2(z)=D(z)+\tfrac12\Li_2(z^2)
          =\sum_{j\ge0}2^{-j}D(z^{2^j}).
\]
By~\eqref{eq:dilog}, the elementary exponent contributed at $2^j a$ in the even case is
$3g_{2^ja}2^{-j}I_a=3g_a I_a$. Evenness means both $r$ and $d$ are even. Hence at a given $a$
the entire contribution from proper divisors is $A^\infty_{a/2}$ precisely when $a/2$ is
integral and $Q_{a/2}$ is even, and is zero otherwise. This proves~\eqref{eq:binary}. For degree
zero it gives precisely the recursion in Section~\ref{sec:main}, which has a unique solution by
induction on rank. For instance an odd-rank horizontal charge gives no such correction at twice
the charge, whereas a correction can occur at four times the charge.
\end{proof}

\begin{prop}\label{prop:reflection}
For $r\in\ZZ_{>0}$ and $d,n\in\ZZ$,
\begin{equation}\label{eq:reflection}
 I_d(r,n)=I_{-d}(r,n).
\end{equation}
\end{prop}
\begin{proof}
We use stack invariants to account for nonlocally free sheaves. The involution on Chern characters
$\iota(r,d,\ch_2)=(r,-d,\ch_2)$ fixes $n$ and $Q_a$. In our charge coordinates it sends
$(r,d,c)$ to $(r,-d,c+3d)$.

For the increasing weight filtration $W_\bullet$ of a mixed Hodge structure put
$\Gr_j^W=W_j/W_{j-1}$. Use a formal variable $y$ and write
\[
 P(Z;y)=\sum_{i\ge0,\,j\in\ZZ}(-1)^i y^j\dim\Gr_j^W H_c^i(Z),
 \qquad
 P([Z/\mathrm{GL}_m];y)=\frac{P(Z;y)}{P(\mathrm{GL}_m;y)} .
\]
Write $\mathfrak M_a^\mu$ for the stack of slope-semistable torsion-free sheaves of charge $a$
and slope $\mu=d/r$, retaining automorphisms. Each such sheaf is the kernel of a
zero-dimensional quotient of its slope-semistable double dual. Conversely every such kernel is
slope-semistable. An isomorphism between kernels extends uniquely to their hulls by double
duality, and identifies the quotients. This accounts for automorphisms. At fixed rank and first
Chern class the generating series of the stack weight polynomials, ordered by the second Chern
class, is that of the slope-semistable vector bundles times the series
\[
 \sum_{\ell\ge0}P\big(\operatorname{Quot}_S^\ell(\OO_S^r);y\big)\,t^\ell .
\]
Here $t$ marks the increase in $c_2$ and the Quot scheme parametrizes surjections
$\OO_S^r\twoheadrightarrow Q$ with $Q$ zero-dimensional of length $\ell$, modulo isomorphisms of
$Q$. Its support can vary over $S$. This is the surface calculation of \cite[Remark 2.4, \S2.5,
(18)--(21) and Lemma 2.7]{Moz}. In particular the factor is unchanged by $\iota$. To spell out
the use for stacks, on a general linear group presentation of the family of bundles, stratify
the support of a quotient of fixed length by its distinct points and their lengths. A bundle is
free over the semilocal ring at a finite set of points, so a frame extends over a common open
neighborhood of the support. Over cycles supported there the relative Quot data are those of the
free bundle. A common stratification for the bundle and its dual gives the same weight
polynomial over the base, and dividing by the class of the presenting group gives the stack
assertion. This uses the strata of fixed defect length, so it needs no base change for the hull
on the entire torsion-free stack. Dualizing the bundles themselves is an isomorphism of the
slope-semistable bundle stacks at opposite degrees, with the same $n$. Thus the slope-semistable
stack coefficients agree under $\iota$.

We specify the logarithm used in this comparison. In the formal charge series at fixed slope
$\mu$, put $\psi_k(f(y)z^a)=f(y^k)z^{ka}$ for $k\ge1$. With $\mu_{\rm ar}$ the arithmetic
M\"obius function, use \cite[(2.23), (4.2)--(4.3), (4.9)]{MM} to write
\begin{align*}
 U_\mu&=1+\sum_{\substack{a=(r,d,c),\,r>0\\d/r=\mu}}
   (-y)^{Q_a}P(\mathfrak M_a^\mu;y)\,z^a,\\
 \operatorname{Log}U_\mu&=\sum_{k\ge1}\frac{\mu_{\rm ar}(k)}{k}\,\psi_k(\log U_\mu),
 &\Omega_a^\mu&=(y^{-1}-y)[z^a]\operatorname{Log} U_\mu .
\end{align*}
Here $\log$ is the ordinary formal logarithm, $\operatorname{Log}$ is the plethystic logarithm
and $\Omega_a^\mu$ is the slope Donaldson--Thomas invariant for $d/r=\mu$. At fixed total charge
the products are finite by positive rank and the Bogomolov bound $2rn\ge(r-1)d^2$ for
slope-semistable factors. Since $\iota$ is additive, preserves $Q_a$ and commutes with all
$\psi_k$, it identifies $\Omega_a^\mu$ and $\Omega_{\iota a}^{-\mu}$. Theorem 4.1 of~\cite{MM}
identifies these with the Gieseker invariants. Here $H\cdot K_S=-3$ and $H$ is generic in the
sense of their Remark 2.1 since the Picard group is generated by $H$.

Finally the cohomological interpretation is the intersection complex of the closure of the
stable locus, with value zero if the locus is empty \cite[Theorem 1.1, Example 3.34, Lemma 5.1
and Theorem 5.6]{Mei}. Its hypotheses in the surface case hold because $\ext^2$ vanishes at a
fixed slope and equal reduced Hilbert polynomials imply proportional Chern characters on $S$. In
the normalization of \cite[(4.8)]{MM}, the resulting polynomial for nonempty stable locus is
\[
 (-y)^{Q_a-1}\sum_{j\ge0}\dim IH^j(\overline{M^{\rm st}_a},\QQ)(-y)^j .
\]
Evaluating at $y=-1$ proves~\eqref{eq:reflection}, without a coprimality assumption.
\end{proof}

\section{A variational formula for the entropy}\label{sec:variational}

We prove Theorem~\ref{thm:var} by comparing degree-one counts with horizontal factors in both
directions. Replication realizes finite mixtures of factors as lower bounds. For the upper bound
we trace a degree-one coefficient backwards and choose a cut where the cost of replacing the
remaining terms is small.

\subsection{Replication of horizontal factors}\label{sec:rep}

For integers $\rho,h\ge1$ with $A=A(\rho,h)>0$ recall the weight of Section~\ref{sec:main}. In
this subsection $[z]_+=\max\{z,0\}$ for $z\in\RR$. Thus
\begin{equation}\label{eq:W}
 L=(\rho+h)^2,\qquad
 W(\rho,h)=\frac{\big[2L\log(A/(3L))-2\log 3\big]_+}{2L+10}.
\end{equation}
Two estimates explain this choice. First, at $v=4\rho$ the input $w_{4h}$ produces a degree-one
factor when it crosses $(\rho,0,h)$. Hence
\[
 A\le 3a_\rho(\rho+5h+2),\qquad
 0\le\log A-W(\rho,h)\le C_1\log(2+\rho+h)
\]
for an absolute constant $C_1$. Indeed~\eqref{eq:dim} gives $\log A=O(\rho+h)$ and the second
bound follows by substitution. Second, the following construction realizes the discounted weight
on arbitrarily large scales.

\begin{lemma}\label{lem:rep}
Suppose $W(\rho,h)>0$, and write $a=(\rho,0,h)$. Put
\[
 m_0=2L+4,\qquad m_{i+1}=2m_i+5+i\qquad (i\ge0).
\]
Immediately after $v=(4+i)\rho$ the factor at $m_i a$ has exponent $B_i\ge 9$ with $\log B_i\ge m_i W(\rho,h)$.
\end{lemma}
\begin{proof}
At $v=k\rho$, $u=\rho/h$ for an integer $k\ge4$, the two inputs $e_{k\rho}$ and $w_{kh}$ sum to
$ka$. The latter has already been created, since $T=3/2+kh$ and $Y=1+h/\rho<T^2/2-1/8$. They
flank the horizontal factors in the incoming word. At $k=4$ split the $A$ copies into two groups
of size at least $A/3$. In separate swaps let each flanking input absorb $L$ from the nearer
group. Formula~\eqref{eq:swap} gives exponents at least $(A/(3L))^L$ by
$\binom{N}{L}\ge(N/L)^L$. Here both resulting degrees have absolute value one. These new
negative and positive degree factors are still in incoming order, so they can cross and give
\[
 B_0\ge (A/(3L))^{2L}>9.
\]
At $k=5+i$ repeat with the $B_i$ copies, each side absorbing one copy of $m_i a$. Thus
$B_{i+1}\ge (B_i/3)^2$. The subsequence argument preceding~\eqref{eq:swap} justifies each
operation even at a multiple joint. Now
\[
 \log B_i\ge 2^i(\log B_0-2\log3)+2\log3,\qquad
 \frac{m_i}{2^i}\le 2L+4+\sum_{j\ge0}\frac{5+j}{2^{j+1}}=2L+10,
\]
as required.
\end{proof}

Consider the supremum $F(x)$ in~\eqref{eq:var}, independently of its asserted equality with the
entropy. It is nondecreasing and concave by mixing finite lists. It is finite by $\log A\le
C_2(\rho+h)$ and continuous at every $x>0$. We prove
\begin{equation}\label{eq:lower}
 s_-(1+x)\ge F(x)\qquad(x>0).
\end{equation}
The edge item can be approached by positive-weight items because at $v=S$, $u=S$ the collision
of $e_S$ with $w_1$ gives $A(S,1)\ge 3E_S$, hence $\liminf_{S\to\infty}W(S,1)/S\ge s(1)$. Thus
we may restrict the supremum for $x>0$ to finite lists of horizontal items $(\rho_i,h_i)$ with
$W(\rho_i,h_i)>0$, $\theta_i>0$ and $\sum_i\theta_i h_i/\rho_i<x$. Indeed first mix in an
arbitrarily small fraction of edge if needed, replace zero-weight items by edge, and then
approximate the edge as above. Equal ratios can be combined by retaining the better rate.

Fix such a list with distinct ratios and rank fractions $\theta_i$, and let $R\to\infty$,
$n/R\to 1+x$. For item $i$ let $m_{ij}$ be the integers $m_j$ of Lemma~\ref{lem:rep} for
$(\rho_i,h_i)$. Starting with the largest usable integer, subtract as many copies as possible
before moving to the next smaller one. This gives integers $k_{ij}$ and $N_i$ with
\[
 N_i=\sum_{j\ge0} k_{ij}m_{ij},\qquad
 0\le\lfloor\theta_i R/\rho_i\rfloor-N_i<m_{i0},\qquad
 k_{ij}\in\{0,1,2\},
\]
since $2m_{ij}<m_{i,j+1}<3m_{ij}$. There are $O(\log R)$ digits. Their required factors are
simultaneously available after $v=O(\log R)$, with constants depending on the list.

Start from $w_p$ with positive integer $p$, visiting the selected heights $Y=1+h_i/\rho_i$ in
decreasing order. At the first one $v=p \rho_i/h_i$. Take $p$ large enough that all factors are
available there and that the vertical ray is active. A degree-one ray after a meeting travels
toward larger $u$ and $v$ by~\eqref{eq:uv}, meeting all subsequent heights. At each meeting use
the parallel-input version of~\eqref{eq:swap}. Since $\binom{B}{2}\ge B^2/4$ for $B\ge2$, the
loss in logarithmic weight is $O(\log R)$. Distinct digit indices for one item correspond to
distinct monomials.

The resulting rank $R'=\sum_i \rho_iN_i$ satisfies $0\le R-R'=O(1)$ and the resulting cost is
$p+\sum_i h_i N_i$, where $N_i$ is the represented integer for item $i$. We may and do take
$p=n-R'-2-\sum_i h_iN_i$. Strict slack makes this a positive integer of order $R$, which meets
the preceding lower requirements. The terminal degree-one exponent therefore gives
\[
 \log(3a_{R'}(n))\ge R\sum_i\theta_i W(\rho_i,h_i)/\rho_i-O(\log R).
\]
Inequality~\eqref{eq:step} transfers this to rank $R$ with bounded logarithmic loss. Taking the
supremum proves~\eqref{eq:lower}. In particular $F(0)=s(1)$ and the edge bound in
\S\ref{sec:geometric} gives continuity from the right.

\subsection{Backward expansion of the degree-one coefficient}\label{sec:histories}

Fix $x>0$ and a sequence with $R\to\infty$, $n/R\to1+x$. Set $C=n-R-2$. We first remove the last
two possible horizontal crossings, then extract a family of compatible sections of a single
backward expansion. The number of nonhorizontal branches will be bounded independently of $R$. A
chain can still meet arbitrarily many horizontal factors.

\paragraph{Removing the terminal crossings.}
In the original coordinates, after $Y=1$ only the crossing at $Y=0$ can contribute. At both
crossings all degrees are nonnegative. Thus degree one transforms exactly by the rule linear in
the positive-degree inputs. The last crossing adds $0\le j\le3$ copies of $\OO$, and at height
one the horizontal multiplier, with $z$ counting rank, is
$\prod_{m\ge1}(1+z^m)^{A_m^0}$.
By~\eqref{eq:terminal} it converges at $z=e^{-s(1)-\epsilon}$ for every $\epsilon>0$. Its
rank-$k$ coefficient is at most $e^{k s(1)+o(R)}$ uniformly for $0\le k\le R$. A residual
degree-one rank at $T=C+j+3/2$ must be nonnegative by~\eqref{eq:line} for large $R$. Choosing a
largest term among the $O(R)$ possibilities, we obtain a nonzero incoming Hamiltonian
coefficient $L_0$ just above $Y=1$ with
\begin{equation}\label{eq:remove}
 a_R(n)\le e^{(R-R_0)s(1)+o(R)}|L_0|,\qquad
 (r,d,c)=(R_0,1,C_0),\quad 0\le R_0\le R,\quad C_0=C+j .
\end{equation}
The shift in $C_0$ is due to $c(\OO)=-1$. This residual line runs to $v=\infty$, $u=(R_0+v)/C_0$.

\paragraph{Backward expansion.}
Use $(v,u)$ as in~\eqref{eq:uv} from now on. For fixed $\delta>0$ take $R$ large enough that
$\delta R>3$. A cut at $v\ge\delta R$ means the section by the line of this constant $v$.
Horizontal and vertical mean $d=0$ and $c=0$, respectively, in these coordinates. Trace a
nonzero logarithmic coefficient back through the joints. A term at a joint uses actual nonzero
incoming logarithmic coefficients of nonzero degree, with repetitions, and horizontal elementary
factors. Stop every horizontal input immediately and record it. Also stop every $c=0$ input,
recording its position $\nu_i$ and logarithmic coefficient. Continue the other inputs to earlier
$v$. We justify this expansion and estimate its cost below. At a cut call the continuing entries
live. For entry $i$ write $a_i=(r_i,d_i,c_i)$ and, if $c_i>0$, $u_i(v)=(r_i+vd_i)/c_i$. At a
fixed cut we abbreviate $u_i(v)$ to $u_i$. For bookkeeping extend a stopped horizontal toward
smaller $v$ at constant $u$, without asserting that it was present there. There is no other
source in the quadrant. Indeed for $c>0$ a backward line could reach $u=0$ only with $d>0$,
$r=-dv$, impossible at $v>3$ by the rank restriction. All joint computations may first be made
at finite order.

At any intermediate section the entries, including both kinds of stopped entries, sum to
$(R_0,1,C_0)$. Write $D_+$ for the sum of positive degrees. Negative degrees, including stopped
vertical entries at $\nu_i\ge v$, have total absolute value $D_+-1$ and ranks at least $v|d|$.
Negative ranks have absolute values at most $2d/3$. Hence
\begin{equation}\label{eq:budget}
  v(D_+-1)\le R_0+\tfrac23D_+,\qquad
  \sum |d|\le M_\delta,\qquad \sum(|r|+c)=O_x(R)+O(M_\delta)
\end{equation}
for some fixed $M_\delta=O(1+\delta^{-1})$. This applies after any collection of backward
replacements at one joint, using the actual incoming charges. It bounds the number of vertices
with at least two nonhorizontal children since each increases the \emph{number} of nonhorizontal
entries, including stopped ones, by at least one. A nonhorizontal output must always have such
an input or a single nonhorizontal input.

\begin{lemma}\label{lem:extract}
For fixed $\delta>0$, prescribe cuts at $v\ge\delta R$ away from joints, with their number fixed
independently of $R$. There is a single backward expansion from~\eqref{eq:remove} such that at
every prescribed cut
\begin{equation}\label{eq:cut}
 \log |L_0|\le
 \sum_{\mathrm{horizontal}}\log A(\rho,h)
 +\sum_{\mathrm{vertical\ or\ live}}\log |L_a|+o(R).
\end{equation}
All entries are counted with multiplicity. The first sum uses terminal values, and the second
uses actual nonzero logarithmic coefficients. The error may depend on the fixed cuts' number,
$x$ and $\delta$.
\end{lemma}
\begin{proof}
We give the local algebra, the count along a chain, and the selection of compatible terms separately.

\emph{Local algebra.}
At a joint let $N,B,P$ be the ordered products of negative, zero and positive degree,
respectively. The determinant in the incoming order has the sign of $cd'-dc'$ by~\eqref{eq:uv}.
With primes for outgoing products, consistency and right multiplication by $B^{-1}$ give
\begin{equation}\label{eq:sort}
 NBP=P'B'N',\qquad
 N(\operatorname{Ad}_B P)=P'(B'B^{-1})(\operatorname{Ad}_B N').
\end{equation}
Mark each aggregated nonhorizontal input logarithm monomial by an independent variable of degree
one. Leave the incoming horizontal product unmarked. On a monomial of positive degree $d$,
$\operatorname{Ad}_B$ multiplies by
\begin{equation}\label{eq:mult}
 \prod_{a\ \mathrm{horizontal\ here}}(1+z^a)^{|d|A_a}.
\end{equation}
On a negative-degree monomial $\operatorname{Ad}_{B^{-1}}$ gives the same formula. Both signs
follow from the bracket. In particular the factors in~\eqref{eq:mult} are polynomials at every
finite truncation.

Take logarithms of the second identity in~\eqref{eq:sort} and determine the three logarithms on
the right in successive marked degrees. All three have zero constant term. At each degree their
new parts enter as a sum, separated by projection to positive, zero and negative $d$. All
remaining terms are Baker--Campbell--Hausdorff brackets of lower degrees. Apply
$\operatorname{Ad}_{B^{-1}}$ to the last logarithm to recover $\log N'$. Split $\log N'$ and
$\log P'$ into the individual ordered outgoing logarithms by the same recursion, this time
projecting to the directions within each sign. The projections only delete monomials. Thus a
term linear in nonhorizontal input is exactly a single multiplication by~\eqref{eq:mult}, with
coefficient one for unchanged passage. Any new horizontal contribution from this joint has at
least two marks.

For an output in this backward expansion, every nonzero term of marked degree $k$ uses $k$
incoming logarithm monomials and some horizontal factors, with total charge the output. This
assertion follows by homogeneity before specialization of the marks. Formula~\eqref{eq:log}
ensures that a nonzero input monomial lies on an active line even if its own elementary exponent
vanishes. Thus~\eqref{eq:budget} bounds $k$ by $M_\delta$. No geometric property is imposed on
an intermediate bracket. For bounded $k$ the expansion uses a bounded number of brackets,
projections and applications of~\eqref{eq:mult} per term. To see uniformity in the number of
directions, expand the logarithm of an ordered product through word length $k$. Each word uses
at most $k$ nonidentity letters. For fixed letters only their orders and the subdivisions of a
word of length at most $k$ occur. The Lie expansion can, for instance, be made by applying the
Dynkin map to each homogeneous Lie polynomial, dividing by word length. This replaces a word by
a nested bracket. Equivalently one can restrict to the marked letters of a specified monomial,
since all other marks may be set to zero. In the ordered splitting the direction of each block
is determined by its charge. The recursion in marked degree therefore has bounded complexity per
choice of charges and binomial lists. Each bracket costs at most a polynomial in $R$
by~\eqref{eq:budget}. Here and below the polynomial degree can depend on $\delta$.

\emph{Chains and counting.}
Between branching vertices the nonzero degree $d$ is fixed. The coordinate $u$ is strictly
monotone along such a chain, since $du/dv=d/c$ until it stops. A horizontal species $(\rho,0,h)$
has height $u=\rho/h$ and is encountered at most once. Equal heights belong to a single joint.
Given the chain's output and its list of multiplicities, the order of attachments and their
locations are forced. Working backwards gives $v=(cu-r)/d$ at each new meeting for the current
charge. Empty passages contribute exactly one. Thus no permutation of the list or choice of
empty meetings is needed. The calculation is finite at fixed $R$ since there are only finitely
many possible contributing charges by~\eqref{eq:budget}, distinct nonparallel lines meet at most
once, and a nonempty horizontal attachment consumes positive integral $r+c$. The residual line
is unchanged for sufficiently large $v$ by the same bounds.

After collapsing the chains, the number of graph shapes is bounded by the leaf bound
in~\eqref{eq:budget}. The choices of charges at branch points, endpoints, and cuts cost
$R^{O(1)}$. An actual branching joint has at least two nonparallel directions, counting any
attached horizontal, so its point is determined by a pair of charges. Commuting inputs alone
give no branch. Include one extra multiplicity list per occurrence of~\eqref{eq:mult} at a
branching vertex. The number of lists is bounded. Their combined mass $\sum(\rho+h)m_{\rho,h}$
is $O_x(R)+O(M_\delta)$, counting the chosen multiplicities across lists. Their number of
possibilities is $\exp(o(R))$, since for each $\epsilon>0$
\[
 \prod_{\rho,h\ge1}(1-e^{-\epsilon(\rho+h)})^{-1}<\infty.
\]
Indeed each list can be bounded by this product times the exponential of $\epsilon$ times the
allowed mass, and then $\epsilon$ can decrease to zero.

For bounded $\rho+h$ the binomial multiplicities and coefficients in~\eqref{eq:mult} are bounded
independently of $R$ by the terminal exponents and $M_\delta$. For $\rho+h>K$ use
$\binom{|d| A_a}{j}\le (M_\delta A(\rho,h))^j$.
The extra logarithmic cost is $O_x(R\log M_\delta/K)+O_{K,\delta}(1)$, hence $o(R)$ on taking
first the large-rank limit and then $K\to\infty$. These bounds hold also for a product of the
boundedly many coefficients at a cut.

\emph{Selection.}
Expand through the first strip, taking absolute values only after the local algebra above. The
term count and coefficient bounds let us retain a single history achieving~\eqref{eq:cut} at the
first cut. Retain its actual nonzero logarithms there and expand their product through the next
strip, leaving stopped entries in place. Repeat a fixed finite number of times. This gives
compatible choices without any assumption on signs of logarithms or any replacement by larger
weights on a live branch.
\end{proof}

\subsection{Choice of a cut and the upper bound}\label{sec:energy}

We will compare the entries in~\eqref{eq:cut} to the weights in~\eqref{eq:var}. The difficulty
is that converting a nonzero degree into a horizontal factor can cost order $R$ in rank or in
$c$. We choose the cut before doing any conversions.

\begin{lemma}\label{lem:energy}
Fix $K>1$ and an integer $m\ge1$. Choose an irrational $\alpha\in(1,2)$ and prescribe the cuts
$v_j=\alpha R\,2^{-j}$, $0\le j\le m$. In the history of Lemma~\ref{lem:extract} with
$\delta=2^{-m}$ there is a cut $v=v_j$, $0\le j<m$, with
\begin{equation}\label{eq:good}
 v\sum_{u_i\le K}|d_i|=O_{x,K}(R/\sqrt m),\qquad
 \sum_{d_i<0}\frac{v|d_i|}{u_i}\le \frac{v}{v-2/3} C_0 .
\end{equation}
Here the sums concern live entries only. The first implied constant is independent of $m$ for
all sufficiently large $R$ depending on $m$.
\end{lemma}
\begin{proof}
Include the bookkeeping horizontals in the moving section, and omit stopped verticals. For every
$U>0$ the total signed degree in $u\le U$ is nonincreasing in forward time. Positive degree can
leave this region and negative degree can enter. At a vertex the degree is conserved except for
the insertion of negative degree from a vertical input. The terminal section has one branch with
$u\to\infty$. Thus
\[
 \sum_{u_i\le U} d_i\ge0.
\]
Use one-sided values at events, or first choose $U$ away from all vertex heights and then take a
limit from above. This inequality pairs each negative unit of degree with a distinct positive
unit at a weakly smaller $u$. As $c_i u_i\ge(v-2/3)d_i$ for positive degree, this proves the
second estimate. The sum $P_K(v)$ of positive degrees in $u\le K$ is itself nonincreasing.
Indeed at a vertex the positive part of the sum cannot exceed the sum of positive parts, and an
inserted vertical only decreases it.

Put $f(u)=(1+u)^{-1}$ and $\mathcal E(v)=\sum c_i f(u_i)$. This continuous function lies between
$0$ and $C_0$. Between vertices,
\[
 \mathcal E'=\sum d_i f'(u_i),\qquad
 \mathcal E''=\sum \frac{d_i^2}{c_i}f''(u_i).
\]
At a vertex the jump of $\mathcal E'$ is nonnegative, since the inserted degree is nonpositive
and $f'<0$. Hence $\mathcal E$ is convex. Integrating by parts and using~\eqref{eq:budget} at
both ends gives
\[
 \int_{v_m}^{v_0} v\,d\mathcal E'(v)
 =[v\mathcal E'(v)-\mathcal E(v)]_{v_m}^{v_0}=O_x(R).
\]
Indeed $v\sum |d_i|\le v+2v(R_0+2/3)/(v-2/3)$ there. The cuts avoid all joints by rationality of
intersections. Some interval $[v_j/2,v_j]$ has integral $O_x(R/m)$. At regular points of that
interval Cauchy--Schwarz gives
\[
 \mathcal E''(v)\ge \frac{2P_K(v_j)^2}{(1+K)^3 C_0}.
\]
Integrating yields $v_jP_K(v_j)=O_{x,K}(R/\sqrt m)$. The prefix inequality bounds the absolute
degree at these heights by twice the positive part.
\end{proof}

\paragraph{Conversions.}
Fix $0<\eta<1/4$, take $K=1/\eta$ and use the chosen cut. Constants in errors $o(R)$ below may
depend on $x,\eta,m$, fixed in that order. We take $R\to\infty$ first. There are boundedly many
live and stopped vertical entries at these parameters. By~\eqref{eq:log}, for each such entry we
may replace $L_a$ by an elementary exponent at a divisor $a/j$ and count that entry $j$ times,
at bounded additional logarithmic cost. Indeed choose the largest positive exponent in the sum,
use $j\le |d|$ and $A\le A^j$. This preserves charges, locations and the
estimates~\eqref{eq:good}. In the comparisons below, $a=(r,d,c)$ and $A$ refer to one charge and
its positive exponent after replacement, with $g_a$ computed for that charge.

For a stopped vertical $d=-p<0$, $r=\nu_i p$, cross with $p+1$ copies of $w_1$ at $T=5/2$. Its
exponent is constant throughout the quadrant by Lemma~\ref{lem:region}. Formula~\eqref{eq:swap}
gives $A\le 3a_r(r+p+3)$, hence $\log A\le r s(1)+o(R)$ by the edge bound. Here $p$ is bounded
and $r\to\infty$.

For a live positive degree $d$ take $S=\lceil v\rceil$. Continue to $v'=S$ and use $d$ copies of
$e_S$ at the meeting. This gives a horizontal factor with
\begin{equation}\label{eq:up}
 r'=r+Sd,\quad c'=c,\qquad
 A(r',c)\ge A\,\frac{r'}{g_a}\binom{3E_S r'}{d}\ge A E_S^d .
\end{equation}
Indeed $r'\ge(S-2/3)d$ and $g_a\le d$. The factor already exists just after $T'=3/2+Sc/r'$. At a
half-integer $T''\in[T'+1,T'+2]$ cross it with $w_{T''-3/2}$. This gives
\begin{equation}\label{eq:up2}
  A E_S^d\le 3a_{r'}(n'),\qquad
  n'=r'+c+T''+1/2\le r'+3c+4 .
\end{equation}
Here $Sc/r'\le2c$ and $T''\le T'+2$. The auxiliary vertical in the original $(T,Y)$ plane is
active because $T''\ge5/2$ and $Y\le1+(T''-3/2)/v$.

For a live $d=-p<0$ we have $r>vp$. Choose a half-integer $T'\in[T+1,T+2]$, where $T=3/2+v/u$,
and put $l=T'-3/2$. The ray $w_l$ is active at this meeting by the same height estimate, since
$v$ increases on the continued line. With $p$ or $p+1$ copies respectively, we get
\begin{equation}\label{eq:down}
 A(r,c+pl)\ge A,\qquad
 3a_r\big(r+c+(p+1)l+2\big)\ge A .
\end{equation}
Indeed $g_a\le p$ and the binomial with top entry at least $3r$ in~\eqref{eq:swap} absorbs the
possible loss of $g_a$. All comparisons concern nonparallel inputs.
Equations~\eqref{eq:up}--\eqref{eq:down} use persistence only in the forward direction.

\paragraph{Three ranges of the coordinate $u$.}
For $\eta\le u\le1/\eta$ use the horizontal comparisons. The increase of rank and cost together
is $O_{x,\eta}(R/\sqrt m)+o(R)$ by~\eqref{eq:good}, since $S\le v+1$ and $l\le v/u+2$. Replacing
the logarithms of these finitely many horizontal exponents by $W$ costs $o(R)$.

For $u<\eta$ use the degree-one comparisons. The sum of original ranks over this group is at
most $\eta C_0$ by $r=cu-vd$ and the prefix inequality. The positive degrees satisfy
$(v-2/3)\sum_{d_i>0,\,u_i<\eta}d_i\le\eta C_0$. Thus the sum of comparison ranks is $O_x(\eta
R)+o(R)$. The sum of their second Chern numbers is $O_x(R)+o(R)$ by~\eqref{eq:up2},
\eqref{eq:down} and the second estimate in~\eqref{eq:good}, using $p+1\le2p$. By~\eqref{eq:dim}
and Cauchy--Schwarz the logarithmic contribution of this group is $O_x(\sqrt\eta\,R)+o(R)$. We
may keep the original positive ranks as edge items at zero cost in $c$. The omitted negative
ranks have bounded total absolute value at fixed $m$.

For $u>1/\eta$ we have $c<\eta r'$ in~\eqref{eq:up2}. In~\eqref{eq:down} we have $c<\eta r$ and
$(p+1)v/u\le 2\eta r$. Thus both degree-one comparisons have ratio at most $1+3\eta+o(1)$. Their
ranks tend to infinity. The estimate~\eqref{eq:edgeupper} bounds their log counts by $s(1)$
times the comparison rank plus $O(\eta\log(1/\eta))$ times that rank and $o(R)$. For positive
$d$ subtract
\[
 d\log E_S=dS s(1)+O(d\log S)
\]
in~\eqref{eq:up2}. This cancels the added rank in the leading term, even when $dS$ is of order
$R$. The sum of comparison ranks is $O_x(R)+o(R)$ with constant independent of $m$,
by~\eqref{eq:budget}. Hence replacing this group by its original positive ranks at the edge
costs $O_x(\eta\log(1/\eta)R)+o(R)$ in log weight.

\begin{proof}[Scattering proof of the simultaneous limit and~\eqref{eq:var}]
The stopped horizontal entries in~\eqref{eq:cut} may also be assigned weights $W$ with total
loss $o(R)$. For bounded $\rho+h$ their number is bounded by the chain argument, and for the
remaining entries $\log A-W=O(\log(2+\rho+h))=o(\rho+h)$ uniformly as $\rho+h\to\infty$. Their
total mass is $O_x(R)+o(R)$.

Use edge items for the $R-R_0$ in~\eqref{eq:remove} and the stopped vertical ranks. Record
$(\rho,h,W(\rho,h))$ for a horizontal item and $(r,0,r s(1))$ for a positive edge rank. Write
$(R_*,C_*,W_*)$ for the componentwise sum of this list, with multiplicities. Then
\begin{align*}
 R-o(R)&\le R_*\le R+O_{x,\eta}(R/\sqrt m)+o(R),\\
 C_*&\le C+O_{x,\eta}(R/\sqrt m)+o(R),\\
 \log a_R(n)&\le W_*+O_x\big((\sqrt\eta+\eta\log(1/\eta))R\big)+o(R).
\end{align*}
Weighting each item by its rank divided by $R_*$ in~\eqref{eq:var} gives $W_*\le R_*F(C_*/R_*)$.
Take the upper limit in $R$, then let $m\to\infty$ at fixed $\eta$ and finally
$\eta\downarrow0$. Monotonicity and continuity of $F$ give $s_+(1+x)\le F(x)$. Together
with~\eqref{eq:lower} and the edge estimate this proves the simultaneous limit. Uniform
convergence on compact ratio intervals follows by extracting a subsequence of ratios converging
to a point of the interval and using continuity. Concavity gives local Lipschitz continuity in
the interior and at most countably many points with unequal one-sided derivatives, by
monotonicity of these derivatives.
\end{proof}

\subsection{Entropy on horizontal rays}\label{sec:direction}

The variational formula allows us to estimate an individual horizontal exponent at an exact
integral charge. In this subsection $R,h$ are positive integers, $R\to\infty$, and $x_R=h/R\to
x>0$. For $v>3$ let $A_v(R,h)$ be the exponent at $(v,R/h)$ on the horizontal ray, using the
outgoing value at a joint. Thus $0\le A_v(R,h)\le A(R,h)$.

\begin{lemma}\label{lem:horizontal}
For every such sequence,
\[
 \lim_{R\to\infty} R^{-1}\log A(R,h)=F(x).
\]
\end{lemma}
\begin{proof}
The upper bound follows from $\log A(R,h)\le W(R,h)+O(\log(2+R+h))$ when $A(R,h)>0$, and $W(R,h)\le R F(x_R)$.

For the lower bound fix a finite mixture as in the proof of~\eqref{eq:lower}, with positive
weights, distinct ratios  $z_i=h_i/\rho_i$ and $\sum_i\theta_i z_i<x$. Fix $0<\delta<1$. Apply
the greedy construction of \S\ref{sec:rep} to each $\lfloor(1-\delta)\theta_i R/\rho_i\rfloor$,
obtaining represented integers $N_i$. In particular
\[
 N_i=(1-\delta)\theta_i R/\rho_i+O(1),\qquad
 S=R-\sum_i \rho_iN_i,\qquad p=h-\sum_i h_iN_i .
\]
Both $S$ and $p$ grow at least linearly in $R$. All required horizontal factors are present by
$v=O(\log R)$. We use two additional incoming rays $e_S$ and $w_p$ from
\S\S\ref{sec:diagram}--\ref{sec:region}.

Let $(L,C_L)$ be the componentwise sums of $(\rho_i N_i,h_i N_i)$ over $z_i\le x_R$ and
$(H,C_H)$ the analogous sums over $z_i>x_R$. Starting with $e_S$, absorb the first group in
increasing order of $z_i$. Starting with $w_p$, absorb the second in decreasing order. The
negative-degree path starts on $v=S$ and moves to decreasing $u$. After the first absorption it
has $c>0$, so $v$ increases and $u$ continues to decrease. The positive-degree path starts on
$v=pu$ and moves to increasing $v,u$. Its first prescribed height has $v$ of order $R$, and the
original vertical ray $w_p$ is present there since $T=3/2+p$ and the prescribed $Y$ is bounded.
Thus every required factor is available at the relevant meeting. Successive pieces
follow~\eqref{eq:uv}.

After the assigned absorptions the two lines have equations $C_Lu=S+L-v$ and $(p+C_H)u=H+v$. They meet at
\begin{equation}\label{eq:meeting}
 u_*=\frac R h,\qquad
 v_*=S+\sum_{z_i\le x_R}\rho_iN_i(1-z_i/x_R)
     =\frac p{x_R}+\sum_{z_i>x_R}\rho_iN_i(z_i/x_R-1).
\end{equation}
The ordering places this point forward of the last strict meeting on each side. An empty first
group means $v=S$ all the way to the joint. An empty second group leaves $w_p$ unchanged. If
$z_i=x_R$, at that same joint select the negative input, the horizontal factors and the positive
input in this order. First perform the horizontal absorption on the negative side, then cross
the resulting negative factor with the positive one. The subsequence rule of \S\ref{sec:diagram}
applies to this order of operations.

Each absorption retains absolute degree one. For a horizontal input with exponent $B_j$ in
Lemma~\ref{lem:rep} and digit $k\in\{0,1,2\}$ the multiplier in~\eqref{eq:swap} is at least
$\binom{B_j}{k}$ by persistence. Thus the two paths together give at least $\sum_i N_i
W(\rho_i,h_i)-O(\log R)$ in log weight. Their final determinant has absolute value $R$ and their
sum is $(R,0,h)$. The last crossing loses nothing by~\eqref{eq:swap}. Consequently
\[
 \log A_{v_*}(R,h)\ge
 (1-\delta)R\sum_i\theta_i W(\rho_i,h_i)/\rho_i-O(\log R).
\]
Let $R\to\infty$ and then $\delta\downarrow0$, and take the supremum over the mixtures. This
proves the lower bound.
\end{proof}

Taking $h=\lfloor xR\rfloor$ in Lemma~\ref{lem:horizontal} and using the logarithmic loss
in~\eqref{eq:W} gives $W(R,h)/R\to F(x)$. Since $h/R\le x$, this proves the single-entry
formula~\eqref{eq:single}. For rational $x=h_0/\rho_0>0$, taking $(R,h)=k(\rho_0,h_0)$ also
gives the limit along the exact ray. Proposition~\ref{prop:cover} now yields
\begin{equation}\label{eq:zeroIH}
 I_0(R,R+h)=\frac{A(R,h)}{3R}
       \left(1+O\big(e^{-R F(x)/3}\big)\right).
\end{equation}
Indeed a possible subtraction has log size $RF(x)/2+o(R)$, whereas the first term has log size
$RF(x)+o(R)$ and $F(x)\ge s(1)>0$.

\begin{lemma}\label{lem:early}
For every fixed $\kappa>0$,
\[
 \lim_{R\to\infty} R^{-1}\log A_{\kappa R}(R,h)=F(x).
\]
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:horizontal} first, with no time restriction. Given small $0<\delta<1/4$,
choose a single fixed pair $(\rho_0,h_0)$ with
\[
 x(1-\delta/4)<z=h_0/\rho_0\le x,\qquad W(\rho_0,h_0)/\rho_0\ge F(x)-\delta .
\]
This is possible by taking the floor sequence just used. Repeat the two-path construction with
this pair and represented integer $N=(1-\delta)R/\rho_0+O(1)$. Now $S=\delta R+O(1)$ and
$p/R=x_R-(1-\delta)z+O(1/R)$. Eventually both $S$ and $p$ are bounded below by positive
multiples of $\delta R$ at fixed $x$. The construction only needs these reserves, so it also
applies when $z=x$. By~\eqref{eq:meeting},
\[
 v_*=\max\{S,p/x_R\}\le 3\delta R
\]
for all sufficiently large $R$. Take $3\delta<\kappa$ and use persistence. The lower limit is at
least $(1-\delta)(F(x)-\delta)$. Sending $\delta$ to zero and bounding above by the terminal
value proves the claim.
\end{proof}

\section{Independence of sublinear degree}\label{sec:independence}

When the degree grows with the rank, the backward expansion can have many branches. We obtain an
upper bound by estimating an entire strip at once. For $|d|\ge2$ we count stable trees to obtain
the lower bound at the boundary. For nonzero degree and positive limiting excess per unit rank,
we combine a boundary contribution with Lemma~\ref{lem:early}.

\subsection{A uniform estimate across a strip}\label{sec:degrees}

By~\eqref{eq:reflection} we may take the degree to be $-D$, where $D=|d|$. For $D\ge1$ write
\[
 a=(R,-D,C),\qquad C=n-R-D(D-3)/2,\qquad V=R/D .
\]
Here $C=-\chi$. For $D=o(R)$,~\eqref{eq:disc} gives $\Delta_{R,d,n}=1+C/R+o(1)$. At slope in
$(-3,0)$ a semistable sheaf has $H^0=H^2=0$, so $C\ge0$ is necessary. The degree-zero interior
was treated in~\eqref{eq:zeroIH}. For $D\ge1$ and $C>0$ the line $Cu=R-Dv$ ends at $v=V$,
$u\downarrow0$. We first bound its terminal Hamiltonian coefficient, then recover the elementary
exponent by~\eqref{eq:log}. The passage to stable support uses~\eqref{eq:binary}.

On a cut with $v$ proportional to $V$, the number of nonhorizontal entries may grow like $D$.
Paying a power of $R$ per entry as in \S\ref{sec:histories} could cost $O(D\log R)$ in the
logarithm. We instead estimate an entire product between cuts, using separate variables to
retain the contributing charges.

\paragraph{Inputs and histories.}
In the quadrant $u>0$, $v>3$, use the additive integral grade
\[
 M(a)=r+d+c,\qquad |r|+|d|+c\le5M(a).
\]
Indeed $r+d>0$ by Lemma~\ref{lem:region}, $r<0$ implies $|r|<2d/3$, and $d<0$ implies $r\ge
v|d|$. These estimates hold for nonzero logarithmic monomials by~\eqref{eq:log}. There are
polynomially many possible charges at each grade.

Fix irrational cuts $3<v_0<v_1$ and an output $\beta=(r_\beta,d_\beta,c_\beta)$ with
$c_\beta>0$, $d_\beta\ne0$ and $u_*=(r_\beta+v_1d_\beta)/c_\beta>0$. Take as inputs the nonzero
logarithmic monomials at $v_0$ and the vertical ones entering at $v_0<v<v_1$. Each charge labels
at most one input. For label $i$ write $a_i=(r_i,d_i,c_i)$, $M_i=M(a_i)$ and $L_i$ for its
actual coefficient. Assign the weight
\[
 \omega_i=
 \begin{cases}
  \log |L_i|,&d_i\ne0,\\
  r_i F(c_i/r_i),&d_i=0 .
 \end{cases}
\]
For a horizontal input $|L_i|\le (2+M_i)^{O(1)}e^{\omega_i}$. Indeed~\eqref{eq:log} bounds it by
the largest terminal elementary exponent among divisors. Apply the logarithmic loss estimate
following~\eqref{eq:W} and $W(\rho,h)\le \rho F(h/\rho)$ to each nonzero exponent, using $F\ge
s(1)>0$.

A history is a finite tree of straight segments obeying~\eqref{eq:uv}, with charges added at
mergers and repetitions counted separately. Its leaves are inputs and its root is the specified
output. Inside the strip we allow formal segments whose coefficients may vanish upon
specialization. At the two cuts and for the entering verticals we require actual nonzero
coefficients.

\begin{lemma}\label{lem:strip}
For every $\epsilon>0$ there is a constant $B_\epsilon$ independent of the cuts and output. If
the coefficient $L_\beta$ at $v_1$ is nonzero, some history with input multiplicities $n_i$
satisfies
\begin{equation}\label{eq:strip}
 \log|L_\beta|\le \sum_i n_i\omega_i+\epsilon M(\beta)
                   +B_\epsilon\sum_i n_i |d_i| .
\end{equation}
\end{lemma}
\begin{proof}
\emph{The boundary product.}
Truncate at grade $M(\beta)$. Replace the input monomial $z^{a_i}$ by a variable $X_i$ of grade
$M_i$, retaining the scalar $L_i$. For a multi-index $\nu$ put $a_\nu=\sum_i\nu_i a_i$ and write
$\bar a=(r,d)$ for the projection of a charge. The derivations
\[
 D_\nu X_i=3\det(\bar a_\nu,\bar a_i) X^\nu X_i
 \quad\text{satisfy}\quad
 [D_\nu,D_\mu]=3\det(\bar a_\nu,\bar a_\mu)D_{\nu+\mu}.
\]
The same calculation holds on two test symbols with projected charges $(1,0),(0,1)$, acted on by
the same rule. Take these as free module generators of grade zero over the truncated ring, so
their images detect even the highest retained grade.

Recompute the ordered factorization at each joint with these variables. At a given grade the
outgoing logarithms enter the logarithm of their product as a sum, plus brackets of lower
grades. Projection to directions determines each new part. The incidence equation at the joint
is additive, as are the inequalities $r+d>0$, $3r+2d>0$, $c\ge0$. Thus formal segments satisfy
the same grade bound, and a vertical still has $d<0$. We may include all the finitely many
candidate lines of the retained grades and process their intersections. Higher grades cannot
affect lower ones. Specializing $X_i$ to $z^{a_i}$ respects brackets and the projections at each
joint, so uniqueness recovers the actual factors.

Read each cut in decreasing order of $u$. At a joint $\det(\bar a,\bar a')=u(cd'-dc')$, so the
order just before the meeting is the incoming order of \S\ref{sec:diagram}. Consistency replaces
the adjacent factors by the outgoing word. Prepend each entering vertical on the left and
process its meetings from top to bottom at its fixed $v$. Keep exits at $u=0$ on the right, with
earlier exits farther right. No line can enter from $u=0$, since $d>0$ would require $r=-vd$.
There are no initial tangencies here. These operations identify the product of the inputs, with
verticals prepended in succession, with the right cut followed by the exits.

Define the linear form $K(a)=r+v_1d-u_*c$. In the latter product the signs of $K$ occur in order
$+,0,-$. In fact an earlier exit has $K=(v_1-v_{\rm exit})d<0$. Irrationality of $v_1$ forces
every integral charge with $K=0$ to be proportional to $\beta$. A nonzero marked coefficient in
its logarithm has a history. Trace one contributing term of each local factorization backwards,
following an unchanged monomial straight through and taking the inputs of each bracket at their
common point. Parallel inputs alone commute. This construction terminates by the finite grade
and the finite number of meetings.

\emph{Substitution estimates.}
For a pair $f$ of series with zero constant terms let $T_f X_i=X_i\exp(\bar a_i\cdot f)$ and use
the same rule for the test symbols. Thus $T_fT_g=T_{f+T_fg}$. The exponential of $L_iD_{\nu}$
for $X^\nu=X_i$ has shift $f_i=3L_i(-d_i,r_i)X_i$, since $D_\nu X_i=0$.

For $t>0$ and a parameter $B>0$ put
\[
 \rho_i(t)=\exp(-\omega_i-tM_i-B|d_i|),\qquad
 \|g\|_t=\sum_\nu |g_\nu|\rho(t)^\nu .
\]
Use the maximum norm for pairs. If $\|f\|_{t+\delta},\|k\|_{t+\delta}\le\delta/10$ with $\delta>0$, then
\begin{equation}\label{eq:stripnorm}
 \|T_fg\|_{t+\delta}\le\|g\|_t,\qquad
 \|T_fg-T_kg\|_{t+\delta}\le(10/\delta)\|g\|_t\|f-k\|_{t+\delta}.
\end{equation}
Indeed on a monomial of grade $m$ the exponential costs at most $e^{5m\delta/10}$ and the radii
supply $e^{-\delta m}$. Integrating the exponential along the segment between the two shifts
costs a further $5m\|f-k\|_{t+\delta}$, with $5me^{-\delta m/2}\le10/\delta$.

\emph{Horizontal inputs.}
No horizontal input has $K=0$. Move those with $K>0$ to the left and those with $K<0$ to the
right. Multiplication on these sides by the respective sign subgroups leaves the central factor
of the three-sign decomposition unchanged, by uniqueness grade by grade. The remaining product
consists of nonhorizontal inputs conjugated by partial products of horizontal shears and their
inverses. These shears commute, and each occurs at most once in any one conjugator.

Put $\tau=\epsilon/4$. Each conjugator has shift $H=(0,U)$ with $\|U\|_\tau\le C_\epsilon$ by
the horizontal bound and the polynomial count of labels. Since $H$ involves only horizontal
variables,
\[
 T_H T_{f_i}T_{-H}=T_{w_i+H-T_{w_i}H},\qquad w_i=T_Hf_i,\qquad
 \|w_i\|_\tau\le15 M_i e^{-\tau M_i-(B-C_\epsilon)|d_i|}.
\]
Summed over $d_i\ne0$ these bounds tend uniformly to zero as $B\to\infty$.
By~\eqref{eq:stripnorm} the same holds for the sum of the norms of the conjugated shifts at
$2\tau$. Once this sum is below $\tau/10$, the first inequality in~\eqref{eq:stripnorm} bounds
every partial product's shift at $3\tau$ by the same sum, by induction.

\emph{Extraction.}
Write $T_f$ for the remaining product and choose $B=B_\epsilon$ so that
$\|f\|_{3\tau}<\min(\tau/40,1/4)$. Let $P_+,P_0$ project monomials according to positive and
zero $K$, respectively. The equation
\[
 k=-P_+T_k f
\]
is a contraction with constant at most $1/4$ on $\|k\|_{4\tau}\le\tau/10$
by~\eqref{eq:stripnorm}. At the solution $T_k$ has positive support and $T_kT_f$ has nonpositive
support, referring to the shifts. These supports each define a subgroup of all substitutions,
since composition and formal inversion only add charges. Their intersection is trivial, so the
factorization agrees with the ordered one even though the unknown shift was unrestricted. On the
nonpositive subgroup the zero projection is multiplicative. The central factor therefore has
shift $P_0T_k f$ of norm at most one at $4\tau=\epsilon$.

All its logarithmic monomials have parallel projections, so the shift is linear in their
Hamiltonian coefficients. At charge $\beta$ it equals
\[
 3(-d_\beta,r_\beta)\sum_{a_\nu=\beta}l_\nu X^\nu,\qquad
 \sum_{a_\nu=\beta}l_\nu=L_\beta .
\]
At least one prefactor coordinate has modulus at least one. Hence
$\sum_{a_\nu=\beta}|l_\nu|\rho(\epsilon)^\nu\le1$ and
$|L_\beta|\le\max_{a_\nu=\beta,\,l_\nu\ne0}\rho(\epsilon)^{-\nu}$. Choose a history for a
maximizing monomial to obtain~\eqref{eq:strip}.
\end{proof}

\subsection{Upper bounds for varying degree}\label{sec:subupper}

Suppose $C>0$ and $V>3$. When $L_a^\infty\ne0$, start at an irrational cut sufficiently close to
$V$ that the coefficient is terminal, extending its final segment to $V$ for estimates. This is
possible by finiteness at grade $M(a)$. Prescribe $J$ earlier irrational cuts in $(3,V)$. Going
backwards through successive strips, apply Lemma~\ref{lem:strip} to each continuing entry with
parameter $\epsilon/J$. Stop each horizontal and each vertical input when first encountered.
Extend stopped horizontals backwards at constant $u$ for bookkeeping, keeping their assigned
weights. The other entries at a cut are called live. Since the live coefficients at the left
boundary of every strip are actual and nonzero, this gives a single history compatible with all
the cuts.

At a section $v$ the total charge including stopped entries is $a$. Write $D_+$ for the sum of
positive degrees, so the sum of absolute negative degrees is $D_++D$. A negative degree has
$r_i\ge v|d_i|$, also for a stopped vertical inserted at a later time. Thus
\begin{equation}\label{eq:budgetNeg}
 v(D_++D)\le R+\tfrac23 D_+,\qquad
 \sum_i M_i=R-D+C .
\end{equation}
If all cuts have $v\ge\gamma V$ for fixed $\gamma>0$, then $\sum_i |d_i|=O_\gamma(D)$. Adding
the strip estimates gives simultaneously at these cuts
\begin{equation}\label{eq:subcut}
 \log|L_a^\infty|\le \sum_i\omega_i+\epsilon(R-D+C)+O_{\epsilon,J,\gamma}(D).
\end{equation}
Indeed the total grade expanded in each strip is at most $M(a)$, and the degree penalty is
charged at its left boundary including the new vertical inputs.

\paragraph{Inverse heights.}
In a moving section omit stopped verticals. Write $u_i$ for the current heights, and put
$q_i=r_i+Vd_i$. Starting at a cut $v$, follow the sum of $q_i$ over $u_i(t)\le U(V-t)/(V-v)$ for
$v\le t<V$, where $U>0$. On each segment
\[
 \frac{d}{dt}\frac{u_i(t)}{V-t}=\frac{q_i}{c_i(V-t)^2}.
\]
Only nonpositive $q_i$ enter and nonnegative $q_i$ leave. At a merger $q$ is additive and any
inserted vertical contributes $(V-t)d_i\le0$. The sum is therefore nonincreasing and ends at
zero, since the final branch has $q=0$. One may first avoid threshold equalities at vertices and
then decrease the initial threshold to $U$. Thus every sum over $u_i\le U$ at the cut is
nonnegative. Partial summation against $1/u_i$ gives $\sum_i q_i/u_i\ge0$. Using $q_i=c_i
u_i+(V-v)d_i$ and $c_i u_i\ge(v-2/3)d_i$ for $d_i>0$, we obtain
\begin{equation}\label{eq:inverseheight}
 \sum_{d_i<0}\frac{v|d_i|}{u_i}
 \le\sum_{d_i>0}\frac{vd_i}{u_i}+\frac{vC}{V-v}
 \le\left(\frac{v}{v-2/3}+\frac{v}{V-v}\right)C .
\end{equation}

\paragraph{Uniform comparisons.}
For each live or stopped vertical entry,~\eqref{eq:log} gives $|L_i|\le\max_{j\mid a_i}
A_{a_i/j}$ at its position, since $\sum_{j\ge1}1/(3j^2)<1$. Replace the entry by $j$ copies of a
maximizing divisor. By positive integrality the sum of their log exponents dominates
$\log|L_i|$. This preserves the section estimates and leaves at most $2D_++D$ such copies.

Write $(r,d,c)$ and $A$ for a resulting charge and exponent. A stopped vertical with $d=-p$ has
constant exponent throughout the quadrant. At $T=5/2$ it meets $w_1$ below $Y=3$, since
$Y=1+p/r$ and $r\ge vp$. Taking $p+1$ copies gives $A\le3a_r(r+p+3)$ by~\eqref{eq:swap}. For a
live positive degree take $S=\lceil v\rceil$, $r'=r+Sd$. For a live negative degree $-p$ take an
integer $l\in[v/u+1,v/u+2]$. The comparisons~\eqref{eq:up}--\eqref{eq:down} give
\begin{align*}
 d>0:\quad & A E_S^d\le A(r',c),\qquad A E_S^d\le3a_{r'}(n'),\quad n'\le r'+3c+4,\\
 d=-p:\quad & A\le A(r,c+pl),\qquad A\le3a_r(r+c+(p+1)l+2).
\end{align*}
These comparisons hold uniformly for $v>3$. On the positive side $r'\ge(S-2/3)d$, so
$r'/\gcd(|r|,d)\ge1$ and $\binom{3E_S r'}d\ge E_S^d$. On the negative side, including the
stopped vertical, $r\ge vp$ gives $\binom{3r}p,\binom{3r}{p+1}\ge\gcd(r,p)$. The height checks
in \S\ref{sec:energy} use only $v>3$.

\paragraph{Divisors.}
For $a=(R,-D,C)$ put $B_a=A_a^\infty/(3g_a)$. The sum of absolute coefficients of proper
divisors in~\eqref{eq:log} written in terms of $B$ is at most $\zeta(2)-1<1$. Taking maxima
gives
\begin{equation}\label{eq:subcovers}
 \max_{j\mid a}B_{a/j}\le (2-\zeta(2))^{-1}\max_{j\mid a}|L_{a/j}^\infty|.
\end{equation}

\begin{lemma}\label{lem:coarse}
There is an absolute constant $K$ such that for integers $D\ge1$, $R/D>12$ and $C\ge0$,
\[
 \log A^\infty_{(R,-D,C)}\le K(R+C).
\]
\end{lemma}
\begin{proof}
For $C=0$ the line is vertical at $v=V$. Its exponent is constant by the argument of
Lemma~\ref{lem:region}, since no nonparallel inputs can sum to cost zero. At $T=5/2$ the ray
$w_1$ is active at $Y=1+D/R<3$. In~\eqref{eq:swap} take $D+1$ copies of it. The factor
$\binom{3R}{D+1}/g_a$ is at least one, so $A_a^\infty\le3a_R(R+D+3)$, giving the bound
by~\eqref{eq:dim}.

For $C>0$ first bound $|L_a^\infty|$ when nonzero. Use one cut $v=\alpha V$ with fixed
irrational $1/3<\alpha<1/2$ and take $\epsilon=1$ in~\eqref{eq:subcut}. The horizontal weights
sum to $O(R+C)$ by the grade bound and $F(x)=O(1+x)$. Convert every other entry to degree one,
discarding the gain $E_S^d$ on the positive side. The comparison ranks sum to $O(R)$
by~\eqref{eq:budgetNeg}, since the added rank is $S D_+=O(R)$ and negative ranks have total
absolute value at most $2D_+/3$. The second Chern numbers sum to $O(R+C)$
by~\eqref{eq:inverseheight}, since $(p+1)l\le 2pv/u+4p$. Equation~\eqref{eq:dim} now bounds the
sum of log counts by $O(R+C)$. All divisors have the same $V$, so~\eqref{eq:subcovers} and
$g_a\le D$ prove the claim.
\end{proof}

\begin{prop}\label{prop:subupper}
If $R\to\infty$, $1\le D=o(R)$, $C>0$ and $C/R\to x\in[0,\infty)$, then
\[
 \limsup R^{-1}\log A^\infty_{(R,-D,C)}\le F(x).
\]
\end{prop}
\begin{proof}
It suffices first to bound $\log|L_a^\infty|$ along sequences where it is finite. Fix
$0<\eta<1/4$, put $K_0=1/\eta$, and for a large fixed integer $m$ prescribe
\[
 v_j=\alpha 2^{-j}V,\qquad \lceil m/2\rceil\le j\le m,
 \qquad 1/2<\alpha<1\ \text{irrational}.
\]
All cuts are above three for large $R$. Apply~\eqref{eq:subcut} with $\gamma=2^{-m-1}$. At fixed
$m,\epsilon$ the last error there is $o(R)$.

\emph{Selection of the cut.}
Omitting stopped verticals, put $\mathcal E(t)=\sum_i c_i f(u_i(t))$ with $f(u)=(1+u)^{-1}$. As
in Lemma~\ref{lem:energy}, this continuous function lies in $[0,C]$. Its derivative $\sum_i d_i
f'(u_i)$ jumps only upwards, since vertical insertions have negative degree. Between events
$\mathcal E''=\sum_i(d_i^2/c_i)f''(u_i)$. By~\eqref{eq:budgetNeg}, $t|\mathcal E'(t)|=O(R)$
independently of $m$ once the cuts exceed three. Integration by parts gives $\int t\,d\mathcal
E'=O_x(R)$ over the cut interval. Some $[v/2,v]$ between consecutive cuts has integral
$O_x(R/m)$.

The sum $P(t)$ of positive degrees at $u\le K_0$ is nonincreasing, since positive degrees can
only leave and a merger cannot increase the sum of positive parts. Cauchy--Schwarz gives
$\mathcal E''\ge2P(v)^2/((1+K_0)^3 C)$ off the events on this interval. The signed degree in any
fixed prefix of heights decreases weakly forward and ends at $-D$. Integration therefore yields
\begin{equation}\label{eq:subgood}
 v\sum_{u_i\le K_0}|d_i|\le 2vP(v)+vD
       =O_{x,\eta}(R/\sqrt m)+O(2^{-m/2}R).
\end{equation}
This uses only $0<C=O_x(R)$.

\emph{Weights at the selected cut.}
Make the divisor replacements above. There are $O_m(D)$ nonhorizontal entries. Each stopped
vertical of rank $r$ and degree $-p$ contributes at most $r s(1)+o(r)$ uniformly
by~\eqref{eq:edgeupper}, since $r\ge vp$ and $v\to\infty$. Keep it as an edge item of rank $r$
and cost zero. For a horizontal of rank $\rho$ and cost $h$ use weight $\rho F(h/\rho)$.

For $\eta\le u\le K_0$ use the horizontal comparisons. By~\eqref{eq:subgood}, $S\le v+1$ and
$l\le v/u+2$, the total added rank and cost are $O_{x,\eta}(R/\sqrt m)+o(R)$. Passing from $\log
A(\rho,h)$ to the assigned weight costs at most $O(\log(2+\rho+h))$ per conversion by
\S\ref{sec:rep}. The sum is $o(R)$ by concavity of the logarithm, since the combined mass is
$O_{x,\eta,m}(R)$ and $D=o(R)$.

For $u<\eta$ the sum of original live ranks is at most $\eta C+vD$ by $r_i=c_i u_i-vd_i$ and the
signed prefix bound. Moreover $(v-2/3)\sum_{d_i>0,\,u_i<\eta}d_i\le\eta C$. Thus the degree-one
comparison ranks sum to $O_x((\eta+2^{-m/2})R)+o(R)$. Their second Chern numbers sum to
$O_x(R)+o(R)$ by~\eqref{eq:inverseheight}. Equation~\eqref{eq:dim} and Cauchy--Schwarz bound the
total logarithmic contribution by $O_x((\sqrt\eta+2^{-m/4})R)+o(R)$. Keep the original positive
ranks as edge items. Omitted negative ranks have total absolute value $O_m(D)=o(R)$.

For $u>K_0$ one has $c<\eta r'$ on the positive side. On the negative side $c<\eta r$ and
$(p+1)v/u\le2\eta r$. All comparison ranks tend uniformly to infinity, with second Chern number
to rank ratios at most $1+3\eta+o(1)$. Their sum is $O(R)+o(R)$ with constant independent of $m$
by~\eqref{eq:budgetNeg}. Apply~\eqref{eq:edgeupper}, subtracting $d\log E_S=dS s(1)+O(d\log S)$
for positive degrees. The added rank cancels in the leading term, with total subtraction error
$O_m(D\log(2+R/D))=o(R)$. Replacing this group by edge items of the original positive ranks thus
costs $O_x(\eta\log(1/\eta)R)+o(R)$.

\emph{Conclusion.}
The list has total rank $R_*$ and cost $C_*$ satisfying
\[
 R-o(R)\le R_*\le R+O_{x,\eta}(R/\sqrt m)+o(R),\qquad
 C_*\le C+O_{x,\eta}(R/\sqrt m)+o(R).
\]
Its weight is at most $R_* F(C_*/R_*)$ by concavity and $F(0)=s(1)$. In~\eqref{eq:subcut} divide
by $R$ and take the upper limit, then send $\epsilon\downarrow0$, $m\to\infty$ and
$\eta\downarrow0$ in that order. Monotonicity and continuity of $F$, including at zero, give
$\limsup R^{-1}\log|L_a^\infty|\le F(x)$.

Every divisor $a/j$ has rank $R/j\ge R/D\to\infty$, the same absolute slope and the same cost
ratio. Thus the logarithmic estimate applies along any sequence of maximizing divisors
in~\eqref{eq:subcovers}. Since $F(x)>0$ and $\log(3g_a)=o(R)$, the asserted bound follows.
\end{proof}

\subsection{The exact boundary and the lower bound}\label{sec:boundary}

We finish the proof of Theorem~\ref{thm:sublinear} with $D=o(R)$.
As before take $d=-D$ by reflection and write $C=n-n_d(R)$, so
$\chi=-C$. For $D=0$ a stable sheaf of rank $R>1$ has $H^2=0$
by slope and $n\ge0$ by Bogomolov. A nonzero section would embed
$\OO$ with $p_{\OO}-p_E=n/R\ge0$, contradicting stability.
Thus $C\ge0$ is necessary in degree zero as well.
We treat $C=0$ first. The resulting lower bound will supply a
vertical input for every positive $C$.

\paragraph{The balanced case on the exact boundary.}
With $\mu_{\rm ar}$ as in \S\ref{sec:ic}, the central formula is
\begin{equation}\label{eq:central}
 I_0(R,R)=\frac1{R^2}\sum_{m\mid R}\mu_{\rm ar}(R/m)(-1)^{R-m}
 \binom{4m-1}{m}
 \ \sim\ \frac34\sqrt{\frac{2}{3\pi}}\,R^{-5/2}e^{R s(1)}.
\end{equation}
We derive the sign using the classical wall function. Along a ray, $T^2/2-Y$ increases strictly
by~\eqref{eq:line}. Different initial tangents first meet at depth at least $1/8$, because
tangents at integers $i,j$ meet at depth $(i-j)^2/8$. Induction in the scattering order thus
excludes any new ray at smaller depth. At $(T,Y)=(3/2,1)$ the only incoming rays are
\[
 a=(1,-1,0),\quad a'=(-1,2,0),\qquad
 \det((1,-1),(-1,2))=1 .
\]
The outgoing direction $2a+a'=(1,0,0)$ carries the whole terminal function at $Y=1$ by \S\ref{sec:region}.

Here are details of the two-line calculation. In \cite[Theorem 6.1 and (17)--(20)]{Rei} take
three arrows $j\to i$ and the original variables $x_i=z^a,x_j=z^{a'}$, so the bracket is $3x_i
x_j$. The two initial automorphisms multiply $x_j$ by $(1+x_i)^3$ and $x_i$ by $(1+x_j)^{-3}$,
respectively. For the coprime pair (sink, source) $=(2,1)$ put $t=x_i^2 x_j$ and let
$G(t)\in1+t\QQ[[t]]$ be the series in (18) of that reference. The factor acts on $x_i,x_j$ by
multipliers $G(t)^{-3},G(t)^6$, respectively. The substitution $x=-x_i,y=-x_j$ in (20) accounts
for the sign $(-1)^{2+1}$ there. Since $3\cdot2-2^2-1=1$, equation (18) gives
\[
 G(t)=\prod_{k\ge1}\big(1-(tG(t))^k\big)^{-k\chi_k},
\]
where $\chi_k$ is the ordinary Euler characteristic of the \emph{stable open} Kronecker space of
source and target dimensions $(k,2k)$. It is three for $k=1$ by the Grassmannian description and
zero for $k>1$ by \cite[Corollary 6.14 and its proof]{Weist}. Hence $G=H^3$, where $H=H(t)$ is
the series with $H(0)=1$ satisfying $H=1+tH^4$. Since $n_{2a+a'}(a)=-1$, the primitive-normal
wall function is $G^3=H^9$. By~\eqref{eq:dilog}, the coefficient at the $R$-th multiple in its
logarithm is $3R$ times the Hamiltonian coefficient. Lagrange inversion yields
\[
 3R L_{(R,0,0)}^\infty=[t^R]\log H^9
 =\frac9R\binom{4R-1}{R-1}=\frac3R\binom{4R-1}{R}.
\]
The sign for the cover from rank $m$ to $R$ in Proposition~\ref{prop:cover} is $(-1)^{R-m}$.
Thus $\binom{4R-1}{R}=\sum_{m\mid R}(-1)^{R-m}m^2 I_0(m,m)$. Invert after multiplying by
$(-1)^R$ and apply Stirling's formula, since proper divisors are at most $R/2$. This
proves~\eqref{eq:central}. The first four totals are $3,6,18,84$.

\paragraph{A localization bound for the remaining boundary cases.}
Assume $D\ge1$ and $C=0$. For large $R$ the line is $v=R/D>3$, with constant exponent in the
quadrant as in Lemma~\ref{lem:region}. At $u=v$ cross with $D+1$ copies of $w_1$.
Formula~\eqref{eq:swap} gives $A_{(R,-D,0)}^\infty\le3a_R(R+D+3)$, since
$\binom{3R}{D+1}\ge\gcd(R,D)$ for large $R$. This gives the upper rate by~\eqref{eq:binary}. For
$D=1$ equality of rates already follows from reflection and Lemma~\ref{lem:edge}.

For $D\ge2$, apply \cite[(5.2)--(5.3), Theorem 5.4 and Corollary 5.6(d)]{Mai} as on the
degree-one edge. The inequalities are $-tR<-tD<R$ and $-D\ne -R$ for large $t>0$. The dimension
vector is $(R-2D,R-D,0)$, so we obtain the three-arrow Kronecker moduli space of dimensions
\[
 (a,a+D),\qquad a=R-2D.
\]
The identification respects the stable open subset. We need an intersection cohomology lower
bound also when $\gcd(a,D)>1$.

Let $\pi:\widetilde Q\to Q$ be the universal covering tree of a Kronecker quiver, with each edge
oriented and labeled by its arrow downstairs. A dimension vector on the cover is a finitely
supported function $\delta:\widetilde Q_0\to\ZZ_{\ge0}$ on its vertices. Its projection is
\[
 \pi_*\delta=(a_0,b_0)=
 \left(\sum_{i\ \mathrm{source}}\delta_i,\sum_{j\ \mathrm{target}}\delta_j\right).
\]
A representation assigns a space of the specified dimension to each vertex and a linear map to
each arrow. Stability requires $a_0 l>b_0 k$ for each nonzero proper subrepresentation of
projected dimensions $(k,l)$. Deck transformations are automorphisms $\gamma$ with
$\pi\gamma=\pi$.

\begin{lemma}\label{lem:tree}
For a Kronecker dimension vector, the total intersection Betti number on the stable support is
at least the number of dimension vectors on its universal covering tree, up to deck
transformations, admitting a stable representation and projecting to the given vector. Stability
on the cover uses the sums of dimensions over sources and targets.
\end{lemma}
\begin{proof}
We give the details which allow one to iterate localization in the singular case. Work with any
of the finite acyclic quivers arising at a step, restricting to the full subquiver on the finite
support. The affine representation space is irreducible, and the semistable quotient $X$ is
projective since the quiver is acyclic. It is normal since the affine quotient charts are
invariant rings of normal affine opens. If the stable locus is empty there is no stable lift,
since a destabilizing subrepresentation can be replaced by a graded one as explained below and
stability descends through the successive covers. We therefore take the stable locus to be
nonempty, in which case it is smooth and dense. Scale all arrows independently and take a
generic one-parameter subgroup with the same fixed set, using an equivariant projective
embedding.

For this action let $Z=\coprod_i Z_i$ be the fixed locus with its connected components and set
\[
 X^+=\coprod_i\{x\in X:\lim_{t\to0}t\cdot x\in Z_i\},
 \qquad Z\xrightarrow{f^+} X^+\xrightarrow{g^+}X
\]
with the natural inclusions on each piece. Normalize the rational intersection complex $\IC_X$
to be the constant sheaf in degree zero on the smooth locus. The hyperbolic localization in
\cite[pp.~1--2]{Bra} is $(f^+)^!(g^+)^*\IC_X$, using exceptional inverse image for $!$. Kirwan's
isomorphism cited there identifies $IH^*(X)$ with its hypercohomology on $Z$. By \cite[Theorem 2
and Lemma 4]{Bra} this complex splits into shifted intersection complexes and restricts on the
stable open set to its smooth counterpart. On each connected stable fixed component $U$ this
restriction is a shifted constant sheaf because the normal attracting directions have locally
constant complex rank and canonical real orientation. Hence $\IC_{\overline U}$ occurs as a
summand up to shift. Distinct such components have distinct closures, even if these intersect on
the strictly semistable locus. Taking total dimensions gives
\[
 \dim IH^*(X)\ge\sum_U\dim IH^*(\overline U).
\]

For a quiver with vertices $Q_0$ and arrows $Q_1$, the universal abelian cover has vertices
$(i,w)\in Q_0\times\ZZ^{Q_1}$ and arrows $(i,w)\to(j,w+e_\alpha)$ for $\alpha:i\to j$, where
$e_\alpha$ is the corresponding basis vector. By \cite[\S3.2, Theorems 3.6 and 3.8]{Weist}, each
$U$ comes from the stable moduli space of a dimension vector on the universal abelian cover, up
to translation. Its projective semistable moduli space $\widehat X$ maps to $\overline U$ by
forgetting the grading. Indeed forgetting preserves both stability and semistability because any
offending subrepresentation would yield a graded one by taking a torus fixed point in the
nonempty projective variety of subrepresentations of its dimension. The converse follows by
forgetting any graded witness. This also gives descent of the direct-sum construction on vertex
spaces to the quotients.

The map is finite and birational. It is an isomorphism over $U$. A polystable representative
maps to the direct sum of its stable factors with grading forgotten. Each of those factors has a
unique grading up to translation by the stable fixed-point description, and a prescribed finite
support allows only finitely many translations. This proves finiteness of the fibers, hence
finiteness by projectivity. A finite birational map preserves intersection cohomology. Indeed
the pushforward of the intersection complex agrees on a dense smooth open, and satisfies the
strict support and cosupport bounds by finite fibers, proper base change and duality. Thus $\dim
IH^*(\overline U)=\dim IH^*(\widehat X)$.

Iterate the inequality. By \cite[Theorem 3.13]{Weist}, after finitely many steps for the fixed
dimension vector, the stable components correspond to the universal cover up to deck
equivalence. Every nonempty final stable support contributes at least one.
\end{proof}

\paragraph{Stable trees.}
The universal cover is a trivalent bipartite tree with three edge colors, one of each color at
every vertex. Choose $D-1$ successive sources along a simple path and call them distinguished.
Include every edge incident to them. Their $q=2D-1$ neighboring targets are the roots of
disjoint branches. Each root has one or two occupied edges. All targets and distinguished
sources have dimension one. Give the three maps at each distinguished source nonzero values.

Grow each branch away from its root. At a free target edge either stop or put an ordinary source
of valency $l=2$ or $3$, choosing $l-1$ of its two forward edges to new targets. Its space is
the hyperplane $\sum_{i=1}^l x_i=0$ with the $l$ coordinate maps to the targets. Counting edges
shows that the number of targets of a branch exceeds its ordinary source dimension by one. For a
root $z$ denote the total dimension at the ordinary sources in its branch by $n_z$.
We need $\sum_z n_z=a-D+1$. Then the total source and target
dimensions are $a$ and $a+D$.

\paragraph{Allocation of the masses.}
Put $L=a/D\to\infty$ and $p=\lfloor L/2\rfloor$. Label the
distinguished sources $1,\ldots,D-1$ in order, with source $i$ adjacent
to $x_{i-1},x_i,y_i$. Set
\begin{align*}
 n_{x_i}&=p &&(1\le i\le D-2),\\
 n_{y_i}&=\lfloor iL\rfloor-\lfloor(i-1)L\rfloor-1-p
      &&(1\le i\le D-1).
\end{align*}
Split $\lceil L\rceil+p$ as evenly as possible between $n_{x_0}$
and $n_{x_{D-1}}$. The sum is correct since
$\lfloor(D-1)L\rfloor=a-\lceil L\rceil$. Every mass is between
$L/2-O(1)$ and $3L/4+O(1)$, uniformly in $D$. In particular all
masses are positive and strictly less than $L$ for large $R$.

\paragraph{Stability.}
Consider a subrepresentation of source dimension $k$.
Call a source active when its subspace is nonzero.
For a run of consecutive active distinguished sources $l,\ldots,m$,
write $j=m-l+1$. Its $2j+1$ adjacent roots, with all their branches
and the $j$ distinguished sources, have total source dimension
\begin{align*}
 j+\sum_{i=l}^m n_{y_i}+\sum_{i=l-1}^m n_{x_i}
 &=
 \lfloor mL\rfloor-\lfloor(l-1)L\rfloor+p
 +\sum_{\substack{i\in\{0,D-1\}\\ l-1\le i\le m}}(n_{x_i}-p).
\end{align*}
A proper run reaches at most one end, so this is at most
$jL+1+\max(p,n_{x_0},n_{x_{D-1}})<(j+1)L$ for all large $R$.
The full run has mass $a=DL$.

A subspace of positive dimension $k_i$ at an ordinary source hits
at least $k_i+1$ targets by the hyperplane equation. The graph of
the active sources and their nonzero images is a forest. Counting
edges therefore shows that an active branch hits at least its active
source dimension plus one targets. For a root touched by a run,
this extra target pays for any overlap at the root. Each maximal run
thus contributes a target excess over the active source dimension of
at least $j+1$. Distinct maximal runs touch disjoint roots.
An active branch outside the runs contributes excess at least one for
a source dimension less than $L$. Hence for $0<k<a$ the total excess is
strictly greater than $k/L=Dk/a$. This also holds for a full run since
then $k<a$ and the excess is at least $D$. The full source hits all
targets, and the inequality for a nonzero target-only subrepresentation
is automatic.

\paragraph{Counting the branches.}
We now use $z$ as a formal variable. Let $[z^t]B(z)$ count rooted colored branches with $t\ge1$
targets at a root with one occupied edge, with $B(0)=0$. Then
\[
 B=z(1+2B+B^2)^2=z(1+B)^4.
\]
Indeed at each free edge the two choices for a single child use distinct colors. A root with two
occupied edges has series $z(1+B)^2$. For $p=4,2$ Lagrange inversion gives
\[
 [z^t]\,z(1+B)^p=\frac{p}{4(t-1)+p}\binom{4(t-1)+p}{t-1}
   =\exp\{t s(1)+O(\log(t+1))\}\quad(t\ge1).
\]
The constants are uniform since $p$ takes only two values here.
There are $2D-1$ roots, and $\sum_z(n_z+1)=a+D=R-D$.
A distinguished source is recognizable as a trivalent source of
dimension one in the support. With the colored chain fixed, a deck
transformation is determined by the image of the first distinguished
source, giving multiplicity at most $D-1$. Lemma~\ref{lem:tree} yields
\begin{equation}\label{eq:treelower}
 \log I_{-D}(R,n_{-D}(R))
 \ge R s(1)-O\big(D\log(2+R/D)\big)=R s(1)-o(R).
\end{equation}
With the upper bound above and~\eqref{eq:binary}, this proves
the rate $s(1)$ for both the stable-support total and the terminal
elementary exponent when $D\ge1$. For $D=0$ the total has the same
rate by~\eqref{eq:central}.

\paragraph{Positive sublinear excess.}
If $1\le C=o(R)$, use the boundary result with $D+1$ in place of
$D$. At $v=R/(D+1)$, $u=v/C$, cross $(R,-D-1,0)$ with
$w_C=(0,1,C)$. The latter is present since
$1+C/v<1+3C/2+C^2/2$ for all large $R$. By~\eqref{eq:swap},
\[
 A_{(R,-D,C)}^\infty\ge3 A_{(R,-D-1,0)}^\infty .
\]
This gives the lower rate $s(1)$ for every $D\ge0$. For the upper
rate apply Proposition~\ref{prop:subupper} if $D>0$, and the bound
$A(R,C)\le3a_R(R+5C+2)$ of \S\ref{sec:rep} if $D=0$.

\paragraph{Positive limiting excess.}
Suppose $C/R\to x>0$ and $D\ge1$.
Fix $0<\delta<1/2$, set $r_0=\lfloor\delta R\rfloor$ and put
$v_0=r_0/D$. The vertical $(r_0,-D,0)$ is available at all heights
on $v=v_0$ by the exact boundary result and Lemma~\ref{lem:region}.
Since $D=o(R)$, both $(R-r_0)/D$ and $C/D$ tend to infinity.
Round each coordinate up or down to obtain $D$ pairs of positive
integers $(s_j,h_j)$ with
\[
 \sum_{j=1}^D s_j=R-r_0,\qquad \sum_{j=1}^D h_j=C,\qquad
 \left|s_j-\frac{R-r_0}D\right|\le1,\quad
 \left|h_j-\frac CD\right|\le1 .
\]
There are at most four distinct pairs. Uniformly in $j$,
$h_j/s_j\to x/(1-\delta)$ and $v_0/s_j\to\delta/(1-\delta)$.
Choose $0<\kappa<\delta/(1-\delta)$. By Lemma~\ref{lem:early}
the horizontal exponents $B_j=A_{\kappa s_j}(s_j,h_j)$ satisfy
\[
 \log B_j=s_j\big(F(x/(1-\delta))+o(1)\big)
\]
uniformly, since any sequence of chosen pairs has these limiting
ratios. All factors are present strictly before $v_0$.

Absorb them in increasing order of $h_j/s_j$ along the degree $-D$
path. It starts down the vertical, then has $du/dv=-D/c<0$ after
the first absorption and reaches each remaining height before
$u=0$. For coincident heights use the parallel-input version
of~\eqref{eq:swap}. For a type $(s,h)$ of multiplicity $k\le D$
and exponent $B$, the determinant has absolute value $Ds$ and the
horizontal normalizing gcd is $s$. Its binomial multiplier satisfies
$\binom{DB}{k}\ge(DB/k)^k\ge B^k$. The successive normalizing gcd
ratios telescope to at least $1/D$. Consequently
\[
 \liminf_{R\to\infty}\frac{\log A_{(R,-D,C)}^\infty}{R}
 \ge(1-\delta)F(x/(1-\delta)).
\]
Letting $\delta\downarrow0$ and applying Proposition~\ref{prop:subupper}
proves the claimed rate for the exponent. For $D=0$ use
Lemma~\ref{lem:horizontal}.

\begin{proof}[Conclusion of Theorem~\ref{thm:sublinear}]
For $C>0$ a subtracted term in~\eqref{eq:binary}, when present,
has logarithm $RF(x)/2+o(R)$ by the same estimates for the half-charge.
Indeed $C/R$ and $D/R$ are unchanged. Since $F(x)\ge s(1)>0$
and $\log(3g_a)=o(R)$, the rate transfers to $I_{-D}$.
The exact boundary and positive-excess results apply to interlaced
sequences by passage to subsequences. Reflection then gives
\eqref{eq:universal}. If nonemptiness or uniform convergence failed
in the stated range, we could extract a violating subsequence on which
$C/R$ converges in $[0,B]$. The finite limit and continuity of $s$
exclude both failures.
\end{proof}

\section{Quantitative bounds and duality}\label{sec:quantitative}

Modifications at a fixed point give bounds for $s(2)$ from both sides. We then identify the dual
function $\mathcal P$ with the boundary of convergence of a series of horizontal exponents. This
description will allow us to compute the expansion of $s$ near the edge.

\subsection{Punctual quotients on the plane}\label{sec:point}

We return to $S=\PP^2_{\CC}$ and the degree-one notation of \S\ref{sec:geometric}. For the
numerical bounds we work with $r\ge2$ and $k=n+1-r\ge0$. We recall the punctual quotient lower
bound of~\cite[\S2]{Comp}. The upper bound will use the same fibers in a stratification. As
before, $p_r(k)$ counts $r$-tuples of partitions of total size $k$.

\paragraph{The fiber.}
Let $Z_r(k)$ be the punctual Quot scheme of length-$k$ quotients of $\OO_{\mathbb A^2}^{\,r}$
supported at the origin. If $\mathcal Q$ is the universal quotient and $p$ denotes projection to
$Z_r(k)$, let $V=p_*\mathcal Q$ be its rank-$k$ bundle of sections. We use
\begin{equation}\label{eq:punctual}
 \QQ[T_1,\ldots,T_k]\twoheadrightarrow H^*(Z_r(k),\QQ),\quad T_j\mapsto c_j(V),
 \qquad \dim H^*(Z_r(k),\QQ)=p_r(k).
\end{equation}
For $k=0$ this is the point convention. For $k>0$ the inclusion of this central fiber in the
moduli space of torsion-free sheaves of invariants $(r,0,k)$ on $S$ with a chosen isomorphism to
$\OO_{\ell_\infty}^r$ along the line at infinity $\ell_\infty$ induces a homology
isomorphism~\cite[Theorems 2.1 and 5.2]{Abd}. The ambient space is the smooth quiver variety for
the one-loop quiver with vertex dimension $k$, framing dimension $r$ and stability requiring the
framing image to generate. For the extended dimension vector $(k,1)$ the weight
$\theta(a,b')=a-kb'$ is nonzero on every nonzero proper subdimension vector. Our convention
requires $\theta>0$ on the dimensions of each proper nonzero subrepresentation. The generating
condition gives trivial stabilizers. By McGerty--Nevins~\cite[Theorem 1.2 and Definition
3.1]{MN}, the Chern classes of the vertex bundle generate its cohomology. This bundle is
$R^1p_*\EE_{\rm fr}(-\ell_\infty)$ for the framed universal sheaf and line at
infinity~\cite[\S4.2, p.~28]{NY}. On the central fiber the sheaf is the kernel of the universal
quotient of $\OO^r$, so acyclicity of $\OO(-1)$ identifies the restricted bundle with $V$.
Finally the Poincar\'e polynomial in~\cite[Theorem 3.8]{NY} has one term for each ordered
$r$-tuple of Young diagrams of total size $k$. This proves~\eqref{eq:punctual}.

Write $P_{r,m}(q)=\sum_{i\ge0} b_{2i}(Z_r(m))q^i$ and $C_{r,m}(q)=q^{2rm}P_{r,m}(q^{-1})$. The
fiber has pure even cohomology, with the point convention at $m=0$. By \cite[Theorems 3.7--3.8,
Corollary 3.10]{NY} the degree contribution of a part of size $l$ in color $\alpha$ to the
half-degree is $rl-\alpha$. Thus
\begin{equation}\label{eq:product}
 \sum_{m\ge0}C_{r,m}(q)z^m=
 \prod_{\alpha=1}^r\prod_{l\ge1}(1-z^l q^{rl+\alpha})^{-1}.
\end{equation}

\begin{prop}\label{prop:point}
With $R_m=n+1-m$ and $d_m=k-m$ one has
\begin{equation}\label{eq:pt}
 E_r p_r(k)\le a_r(n),\qquad
 T_{r,n}(q)\preceq\sum_{m=0}^k C_{r,m}(q)
 T_{R_m,R_m-1}(q)\qbin{R_m}{d_m}.
\end{equation}
\end{prop}
\begin{proof}
\emph{Lower bound.}
For $k=0$ equality holds on the left. For the normalized universal sheaf~$\EE$ set
$V_i=R^1p_*\EE(-i)$, $1\le i\le3$. For each fiber~$E$, stability gives $H^0(E(-i))=0$ since
$1/r-i<0$ and $H^2(E(-i))=0$ by Serre duality since $i-3<1/r$. Thus the $V_i$ are bundles of
ranks $n-1,n,k$ respectively. Write $\ch(\EE)=\sum_{a=0}^2 u_a H^a$ in the K\"unneth
decomposition. Grothendieck--Riemann--Roch gives
\[
 -\ch(V_i)=\left(1-\frac{3i}2+\frac{i^2}2\right)u_0+
                 \left(\frac32-i\right)u_1+u_2 .
\]
Quadratic interpolation recovers all three $u_a$. Hence the Chern classes of the $V_i$ generate
cohomology by Beauville's result.

Fix $x\in S$ off the normalizing line. Over $M(r,r-1)$ take the family $\pi:Y\to M(r,r-1)$ of
quotients of the universal bundle $\FF$ of length $k$ supported at $x$. Topologically it is
locally trivial with fiber $Z_r(k)$, since each such quotient is killed by the $k$-th power of
the maximal ideal and $\FF$ can be trivialized locally on that finite neighborhood. On $Y\times
S$ write $\mathcal Q$ for the quotient and $W=p_*\mathcal Q$. Polynomials in the Chern classes
of $W$ lift a basis in~\eqref{eq:punctual}. Leray--Hirsch gives
$\dim H^*(Y,\QQ)=E_r p_r(k)$.

The kernel is stable, since a subsheaf of smaller positive rank also embeds into the hull of the
same slope as the kernel. Its classifying map $f:Y\to M(r,n)$ pulls back the normalized family
to this kernel, as the modification misses the line. The twists of $\mathcal Q$ by $\OO(-i)$ are
isomorphic to $\mathcal Q$ using a trivialization near $x$. Thus in the Grothendieck group
\[
 [f^*V_i]=[W]+[\pi^*V_i^{\,0}]\qquad(1\le i\le3),
\]
where $V_i^{\,0}$ are the corresponding bundles at $k=0$. Since $V_3^{\,0}=0$, the image of
$f^*$ contains the Chern classes of $W$ and of all $\pi^*V_i^{\,0}$. These generate $H^*(Y,\QQ)$
by interpolation on the base and Leray--Hirsch. Surjectivity proves the lower bound.

\emph{The strata.}
For $0\le m\le k$, let $X_m$ be the reduced stratum of $X=M(r,n)$ on which $E^{**}/E$ has length $m$ at $x$.
Put $B_m=M(r,n-m)$ and let $U_m\subset B_m$ be the open locus of sheaves locally free at $x$.
Then $X_m$ is the reduced relative punctual Quot space over $U_m$.

Here are details of this assertion for families. Here $\Shext^j$ denotes the cohomology sheaf
$\mathcal H^j\RHom$ on the product, before any pushforward. The sheaf $\mathcal
A=\Shext^1(\EE,\OO)$ commutes with arbitrary base change, as the cokernel of the dual
differential in a locally free resolution of length one. Such a resolution exists locally since
the kernel of a vector bundle presentation is flat with locally free fibers on a smooth surface.
The support of $\mathcal A$ is finite over the base by properness and fiberwise finiteness. On
each fiber it is $\Shext^2(E^{**}/E,\OO)$, of total length at most $k$ by the hull inequality.
With $\mathfrak m_x$ the pullback of the ideal of $x$ to the product, the sheaf $\mathcal
A_x=\mathcal A/\mathfrak m_x^{k+1}\mathcal A$ extracts precisely the part at $x$ on fibers. Its
length is upper semicontinuous and on the reduced constant-length stratum its finite pushforward
is locally free. In particular the strata give a closed filtration.

Using derived duals, dualize the homotopy fiber of
\[
 \EE^\vee\longrightarrow\mathcal A[-1]\longrightarrow\mathcal A_x[-1]
\]
on $X_m\times S$. The result fits in an exact sequence
$0\to\EE\to\EE'\to\Shext^2(\mathcal A_x,\OO)\to0$.
Indeed the finite flat family $\mathcal A_x$ has a relative locally free resolution of length
two, with dual fiber cohomology concentrated in degree two. Its last dual cohomology is flat and
commutes with base change. Fiberwise $\EE'$ fills precisely the defect at $x$, as follows by
dualizing the sequence into the full double dual and projecting to the summand supported at $x$.
It remains stable by inclusion into the stable hull and is normalized. Conversely a punctual
quotient of the family on $U_m$ recovers the original kernel, stable for the same reason. These
constructions are inverse on closed points and hence on the reduced spaces. In particular
$X_m\to U_m$ is topologically locally trivial with fiber $Z_r(m)$, since the universal bundle is
locally trivial over the fixed finite neighborhood cut out by $\mathfrak m_x^m$ for $m>0$.

\emph{The weights.}
Set $D=D_{r,n}$, $D_m=D-2rm=\dim B_m$ and
\[
 J_m(q)=\sum_{i\ge0} q^i\,\operatorname{rank}\big(H^{2i}(B_m)\longrightarrow H^{2i}(U_m)\big).
\]
Use rational mixed Hodge structures with weight filtration $W_\bullet$. We use strictness
\cite[Theorem 2.3.5]{DelII}, purity for smooth projective varieties and the weight bound for
proper varieties \cite[8.2.4 and 8.3.8--9]{Del}. In the long exact sequences of compact supports
for the closed filtration, take $\operatorname{Gr}^W_a$ in degree $a$. Purity of $X$ gives
\[
 b_a(X)\le\sum_m\dim\operatorname{Gr}^W_a H_c^a(X_m).
\]
The fiber basis from~\eqref{eq:punctual} lifts by polynomials in the Chern classes of the bundle
of quotient sections. Thus compactly supported Leray--Hirsch gives
\[
 H_c^a(X_m)\simeq
 \bigoplus_{i\ge0} H_c^{a-2i}(U_m)(-i)^{\oplus b_{2i}(Z_r(m))}
\]
as mixed Hodge structures. Indeed the map is proper pullback followed by products with algebraic
classes, and is an isomorphism on underlying vector spaces by local triviality and the fiber
basis. The twist $(-i)$ adds weight $2i$.

The top weight $\operatorname{Gr}^W_jH_c^j(U_m)$ is the image in $H^j(B_m)$, since the kernel
comes from degree $j-1$ of the proper complement. By duality its dimension is the restriction
rank in degree $2D_m-j$. Hence
\[
 T_{r,n}(q)\preceq \sum_{m=0}^k q^{D_m}J_m(q^{-1})P_{r,m}(q).
\]
Invert $q$ and multiply by $q^D$, using duality on $X$. The right side becomes $\sum_{m=0}^k C_{r,m}(q)J_m(q)$.

Finally apply~\eqref{eq:partial} over $U_m$ with $j=d_m$. Evaluation at $x$ is exact because the
quotient is locally free there. We get a subbundle of rank $d_m$ inside the pullback of the
rank-$R_m$ edge bundle at $x$. With $\WW$ the normalized edge family this defines a map
\[
 U_m\longrightarrow \Gr_{M(R_m,R_m-1)}(d_m,\WW|_x).
\]
All universal components restricted from $B_m$ are pulled back from this Grassmann bundle
by~\eqref{eq:partial}. Thus $J_m\preceq T_{R_m,R_m-1}\qbin{R_m}{d_m}$, proving the claim.
\end{proof}

\subsection{The tilted edge polynomial and numerical bounds}\label{sec:num}

Only in this calculation, $d$ denotes the nonnegative index of the degree-one space $M(d+1,d)$
and $r$ is a scaling parameter. We use $X,U,w$ for real functions in place of the geometric
notation above. For $y\in\RR$ set
\[
 X(y)=\frac{1}{4\cosh^2(y/2)},\qquad
 U(y)=-\log\!\big(X(y)(1-X(y))^3\big),\qquad w(y)=U(y)-y.
\]
Here $U$ is even, $U(0)=s(1)$ and $U$ increases for $y>0$ since
$U'(y)=\tanh(y/2)(1-4X(y))/(1-X(y))$. For $y\ge0$,
\[
 w(y)=8\log(1+e^{-y})-3\log(1+e^{-y}+e^{-2y}).
\]
In particular $w$ is positive and decreasing to zero.

\begin{prop}\label{prop:pressure}
Fix $t\ge0$. As $r\to\infty$ through positive integers and $d=d(r)\in\ZZ_{\ge0}$ satisfies
$d/r\to a\in[0,\infty)$,
\begin{equation}\label{eq:tilt}
 \frac1r\log T_{d+1,d}(e^{-t/r})\longrightarrow \mathcal J_t(a):=\int_0^a w(ts)\,ds .
\end{equation}
\end{prop}
\begin{proof}
For $v>0$ and $j\in\ZZ_{>0}$ put $[j]_v=(v^j-v^{-j})/(v-v^{-1})$, with $[j]_1=j$, and set
$F_d(v)=[2d+1]_v v^{-d(d-1)}T_{d+1,d}(v^2)$.
The framed Kronecker identities of Astruc--Chapoton--Martinez--Reineke \cite[\S5, Theorem 6.1
and Corollary 6.3]{ACMR} give
\begin{equation}\label{eq:rec}
 F_0=1,\qquad F_d(v)=
 \frac{[2d+1]_v}{[d]_v}\sum_{\substack{i,j\ge0\\i+j=d-1}}v^{i-j}F_i(v)F_j(v)\quad(d\ge1).
\end{equation}
Here $d=0$ corresponds to $\OO(1)$ and gives $F_0=1$. For $d\ge1$ the edge is the three-arrow
space with dimensions $(d-1,d)$, dual to $(d,d-1)$. Its dimension is $d(d-1)$. With $\mathbb
L=[\mathbb A^1]$ the class of the affine line, in the virtual Poincar\'e realization take
$\mathbb L^{1/2}$ to $-v$, so the even dimension gives the displayed centering and the framing
contributes $[2d+1]_v$.

By~\eqref{eq:kr}, $f_d=F_d(1)=\frac{3}{4d+3}\binom{4d+3}{d}\sim c_0 d^{-3/2}e^{d s(1)}$ for some
$c_0>0$. Lagrange inversion gives $f(z)=\sum_{d\ge0} f_d z^d=(1-zf(z))^{-3}$. The series
converges up to $z=27/256$, with $zf(z)$ the inverse branch of $x(1-x)^3$ on $0\le x\le1/4$.

Fix $A_0>0$, put $v=e^{t/(2r)}$, and insert
\[
 H_d=f_d\exp\left(r\int_0^{d/r}(U(ts)-U(0))\,ds\right)
\]
in the right side of~\eqref{eq:rec}. We claim the result divided by $H_d$ tends to one uniformly
for $1\le d\le A_0r$. For bounded $d$ this is immediate. Otherwise pass to $d\to\infty$, $d/r\to
a$. The integral in the exponent is superadditive as a function of the upper endpoint since the
integrand is increasing and nonnegative. Hence on the half $i\le j$,
\[
 \frac{H_iH_j}{H_d}\le\frac{f_i f_j}{f_d}\le C(i+1)^{-3/2}.
\]
For fixed $i$ this ratio of the $H$'s tends to $f_i\exp(-(i+1)U(ta))$. The powers of $v$ are
bounded, tending at the two ends to $e^{\mp ta/2}$. The prefactor tends to $2\cosh(ta/2)$,
including at $ta=0$. Dominated convergence on the two halves, with the middle term counted once,
gives
\[
 4\cosh^2(ta/2)\,z f(z)=1,\qquad z=e^{-U(ta)}.
\]
This proves uniformity by subsequences. If the absolute log of the ratio is at most
$\delta_r\to0$, positivity and $i+j+1=d$ imply $|\log(F_d/H_d)|\le d\delta_r$ by induction. Now
$\log[2d+1]_v=O(\log(r+2))$, and Poincar\'e duality gives $F_d(v)=F_d(v^{-1})$. In particular,
\[
 \frac1r\log T_{d+1,d}(e^{-t/r})
 =\frac1r\log F_d(v)-\frac1r\log[2d+1]_v-\frac{td(d-1)}{2r^2}.
\]
The first term tends to $\int_0^a U(ts)\,ds$, including for $a=0$. Subtracting $ta^2/2$ proves~\eqref{eq:tilt}.
\end{proof}

\paragraph{The two bounds.}
For $t>0$ put $g(t)=-\log(1-e^{-t})$ and $G(t)=\sum_{j\ge1}g(jt)$. For $a\ge0$ and $u>0$ define
\[
 \mathcal I_t(a)=\int_0^a g(ts)\,ds,\qquad
 \Phi(u)=\inf_{t>0}\{ut+G(t)\}.
\]
Use the improper integral at zero, where $g(ts)=-\log(ts)+O(ts)$, and set $\mathcal I_t(0)=0$. We have
\begin{equation}\label{eq:lowPhi}
 s(1+u)\ge s(1)+\Phi(u)\qquad(u>0).
\end{equation}
To see this, we show $\log p_r(k)/r\to\Phi(u)$ whenever $k/r\to u$. Define a nonnegative
integer-valued variable $Y_t$ by
\[
 \Pr(Y_t=j)=p_1(j)e^{-tj-G(t)}\quad(j\ge0),\qquad
 \mu(t)=\E Y_t=-G'(t)=\sum_{j\ge1}\frac{j}{e^{jt}-1}.
\]
The partition product $\sum_{j\ge0}p_1(j)e^{-tj}=e^{G(t)}$ gives normalization. The mean
decreases continuously from infinity to zero, since $-\mu'(t)=\operatorname{Var}(Y_t)>0$. For
all sufficiently large $r$, take $t_r$ with $\mu(t_r)=k/r$. Then $t_r\to t_*$, the unique
minimizer for $\Phi(u)$. The sum $S^{(r)}$ of $r$ independent copies of $Y_{t_r}$ satisfies
\[
 p_r(k)=\exp\{t_r k+rG(t_r)\}\Pr(S^{(r)}=k),\qquad
 \Pr(S^{(r)}=k)\sim(2\pi rG''(t_*))^{-1/2}.
\]
Indeed, near $t_*$ the third absolute moments are uniformly bounded by exponential decay. The
centered characteristic functions have expansion $1-G''(t)\theta^2/2+O(|\theta|^3)$ uniformly
there. Their moduli are bounded by $e^{-c\theta^2}$ near zero and by a constant less than one
away from zero in $[-\pi,\pi]$, since the masses at zero and one stay positive. Fourier
inversion with $\theta=v/\sqrt r$ gives the equivalent by Gaussian integration. Thus the
probability contributes $o(r)$ to the logarithm. Now use the first inequality of~\eqref{eq:pt}
and~\eqref{eq:edgeupper}.

For the other direction fix $\lambda>1$, $t>0$, $0<v_0<\lambda-1$, and put
\[
 a=\lambda-v_0,\qquad h=t+w(ta)+g(t(a-1))-g(ta)>0.
\]
Then
\begin{align}
 s(\lambda)\le{}&(\lambda-\tfrac12)t+\mathcal J_t(a)+\mathcal I_t(a-1)+\mathcal I_t(1)-\mathcal I_t(a)\notag\\
 &+(h-t)v_0+
 \sum_{j\ge1}\frac{e^{-hj}(1-e^{-tj})}{t j^2(1-e^{-hj})}.\label{eq:numupper}
\end{align}
Indeed, at $q=e^{-t/r}$ Jensen's inequality and duality give
$a_r(n)\le q^{-D_{r,n}/2}T_{r,n}(q)$. Use~\eqref{eq:pt} and take a maximum summand, at a cost of
$\log(k+1)$ in its logarithm. On a subsequence let $m/r\to v\in[0,\lambda-1]$. The edge term
gives $\mathcal J_t(\lambda-v)$ by~\eqref{eq:tilt}. The Gaussian binomial gives
$\mathcal I_t(\lambda-v-1)+\mathcal I_t(1)-\mathcal I_t(\lambda-v)$ by Riemann sums, with the
integrable singularity controlled by monotonicity. Bound $C_{r,m}(q)$ by
evaluating~\eqref{eq:product} at $z=e^{t-h}$ and multiplying by $z^{-m}$. After taking logs and
dividing by $r$ this contributes at most
\[
 (h-t)v+\sum_{l\ge1}\int_0^1 g(hl+ty)\,dy .
\]
Exponential decay in $l$ justifies passage to the limit and expansion gives the series
in~\eqref{eq:numupper}. With $h$ fixed the expression depending on $v$ is strictly concave,
since $w'<0$ for positive arguments and $g'$ increases. Its derivative vanishes at $v_0$,
proving the bound.

\begin{proof}[Numerical assertions of Theorem~\ref{thm:entropy}]
At $u=1$ the minimizer in~\eqref{eq:lowPhi} solves $\mu(t)=1$. With $q=e^{-t}$ the tails after
30 terms in $\mu(t)$ and $G(t)$ are bounded by
\[
 \frac{q^{31}(31-30q)}{(1-q)^2(1-q^{31})},\qquad
 \frac{q^{31}}{31(1-q)(1-q^{31})},
\]
respectively, using $\mu(t)=\sum_{j\ge1}j q^j/(1-q^j)$ and the regrouped series
$G(t)=\sum_{j\ge1}q^j/(j(1-q^j))$. Bounding the exponentials at the endpoints by their Taylor
polynomials of degrees 50 and 51 gives $1<\mu(1.074984)<1.000001$ and $\mu(1.074985)<1$. The
derivative of $t+G(t)$ at the left endpoint has magnitude less than $10^{-6}$. By convexity,
evaluating there costs less than $10^{-12}$. Thus $3.9269419<s(1)+\Phi(1)<3.9269420$.

In~\eqref{eq:numupper} take $\lambda=2$, $t=1.3654$, $v_0=0.108$. For $z=e^{-ta}$, integration gives
\begin{align*}
 t\mathcal J_t(a)&=\pi^2/3+8\Li_2(-z)-\Li_2(z^3)+3\Li_2(z),\\
 t\mathcal I_t(a)&=\pi^2/6-\Li_2(z),\qquad \Li_2(z)=\sum_{j\ge1}z^j/j^2 .
\end{align*}
The right side of~\eqref{eq:numupper} lies between $5.1747129126$ and $5.1747129127$. For
reproducibility, use 50 terms in its last series, with tail at most
$e^{-51h}/(t\,51^2(1-e^{-h})^2)$. Write
$e^{-h}=e^{-t}(1+z+z^2)^3(1-e^{-t(a-1)})/((1+z)^8(1-z))$. In particular, with $\xi=e^{-t(a-1)}$,
evaluate the linear term using
\[
 h-t=8\log(1+z)-3\log(1+z+z^2)-\log(1-\xi)+\log(1-z).
\]
Use Taylor polynomials of degrees 50 and 51 for $e^{-y}$ with
$y\in\{t,ta,t(a-1)\}$, and take $z^3$ by cubing $z$. For the
four logarithms $\log(1+w)$ the arguments of the power series are
$w=z,z+z^2,-\xi,-z$, all with $|w|<0.30$. For these series and
the dilogarithms use 50 terms with absolute tail at most
$|w|^{51}/(51^p(1-|w|))$ at series argument $w$, for $p=1,2$
respectively. For $s(1)=8\log 2-3\log 3$ use the first 50 terms of
$2\operatorname{arctanh} w$ at $1/3,1/2$ with tail at most
$2w^{101}/(101(1-w^2))$. For $\pi$ use 20 terms of each alternating
series in $16\arctan(1/5)-4\arctan(1/239)$, bounding the error in each by
the next term. These bounds give the stated outward roundings.
\end{proof}

\subsection{The convergence boundary and the dual formula}\label{sec:dual}

The explicit loss in~\eqref{eq:W} can be removed by using a convergence boundary. For $p\in\RR$ and $t>0$ put
\[
 \mathcal P(t)=\sup_{x\ge0}\{s(1+x)-tx\},\qquad
 Z(p,t)=\sum_{\rho,h\ge1} A(\rho,h)e^{-p\rho-th}.
\]
The dimension estimate~\eqref{eq:dim} gives $s(1+x)\le\pi\sqrt{1+2x}$, so $\mathcal P$ is
finite, convex and continuous on $(0,\infty)$.

\begin{cor}\label{cor:dual}
For $t>0$ and $x\ge0$ one has
\begin{equation}\label{eq:dual}
 \mathcal P(t)=\inf\{p\in\RR: Z(p,t)<\infty\},\qquad
 s(1+x)=\inf_{t>0}\{\mathcal P(t)+tx\}.
\end{equation}
The function $s$ is strictly increasing.
\end{cor}
\begin{proof}
By~\eqref{eq:var}, $\mathcal P(t)=\sup_{(z,y)\in\mathcal D}(y-tz)$. The edge expansion gives
$\mathcal P(t)>s(1)$. If $p<\mathcal P(t)$, choose a positive-weight item with
$W(\rho,h)>p\rho+th$. Lemma~\ref{lem:rep} shows that the summands along $(m_i \rho,m_i h)$ do
not tend to zero. If $p>\mathcal P(t)$, choose $0<t'<t$ with $\mathcal P(t')<p$. For nonzero
terms,
\[
 \log A(\rho,h)\le W(\rho,h)+O(\log(2+\rho+h))
 \le \rho\mathcal P(t')+t'h+O(\log(2+\rho+h)).
\]
This gives convergence. The lower estimate~\eqref{eq:lowPhi} is unbounded as $u\to\infty$. To
see this, for any fixed $B$ take $\epsilon>0$ with $G(\epsilon)>B$, then $ut+G(t)>B$ for
$u>B/\epsilon$ by separating $t\le\epsilon$ and $t>\epsilon$. Concavity and monotonicity now
imply strict increase. At every $x>0$ a supporting line has strictly positive slope, proving the
second identity. At $x=0$ use continuity and the sublinear bound to obtain $\mathcal P(t)\to
s(1)$ as $t\to\infty$.
\end{proof}

In particular the value at two is the infimum of $\mathcal P(t)+t$. The large-ratio estimate
of~\cite[Theorem 1.1]{Comp}, also obtained by combining~\eqref{eq:dim} with the independent
partition bound~\eqref{eq:canplane} below, now reads $s(\lambda)\sim\pi\sqrt{2\lambda}$ as
$\lambda\to\infty$. For $\lambda>1$ let $s'_+(\lambda)$ and $s'_-(\lambda)$ denote the right and
left derivatives of $s$, respectively. They satisfy
\[
 s'_\pm(1+x)=\log(1/x)+O(1)\quad(x\downarrow0),
 \qquad s'_\pm(\lambda)\sim\frac{\pi}{\sqrt{2\lambda}}\quad(\lambda\to\infty).
\]
Indeed concavity bounds both derivatives between the two secant slopes to either side. At $1+x$
take the other endpoints $1+x/2,1+2x$ and use the edge expansion. At $\lambda$ take
$(1\pm\epsilon)\lambda$ for fixed $0<\epsilon<1$ and use the large-ratio equivalent before
sending $\epsilon$ to zero.

\section{Analyticity near the boundary}\label{sec:edgeexp}

The dual formula reduces the expansion of $s(1+u)$ to the location of a singularity of the
horizontal wall function. We follow the critical point of the zero-cost problem under an
analytic perturbation. Returning to $u$ produces the term $u\log(1/u)$ in
Theorem~\ref{thm:analytic}.

\subsection{The incoming product and the horizontal multiplier}\label{sec:incoming}

We collect the horizontal factors in one product, including the wall at
cost zero. Write the monomial of a charge $(r,d,c)$ as $x^rz^dq^c$,
so that $x$ records rank, $z$ records degree and $q$ records cost
$c=-\chi$. Put
\[
 U=x/z,\quad W=z^2/x,\quad x=U^2W,\quad z=UW,\qquad
 k=r+d,\quad i=r+k.
\]
Thus the monomial is $U^iW^kq^c$ and $d=2k-i$. The two tangents
entering $(T,Y)=(3/2,1)$ have monomials $U,W$ and exponent three
each, as in \S\ref{sec:boundary}. Denote their operators by
$T_U,T_W$. With the composition convention of
\S\ref{sec:diagram}, the coordinate images under $T_U T_W$ are
obtained by the successive replacements
\[
 W_1=W(1+U)^3,\qquad U_2=U/(1+W_1)^3.
\]
In general a factor of exponent $A$ at $U^iW^kq^c$ multiplies
$U,W$ by powers of $1+U^iW^kq^c$ with exponents
$A(-k,i)/\gcd(|i|,|k|)$, respectively. The change of lattice basis
has determinant one.

\paragraph{The entering walls.}
Use~\eqref{eq:uv}, writing $u_0$ for the height coordinate, in the
larger region
\[
 u_0=(Y-1)^{-1}>0,\qquad v=(T-3/2)u_0\ge1,\quad T>3/2,
 \qquad cu_0=r+dv.
\]
Here $Y\le T-1/2<T^2/2$. If $d<0$, the half-plane condition and
discriminant give $r>0$ and $|d|/r<2Y/T<2$. The semistable multiple
in Lemma~\ref{lem:positive} has vanishing $H^0,H^2$, so $c\ge0$.
If $d\ge0$ then $r+dv>0$ by $d+rT>0$. Consequently $c=0$ requires
$d<0$ and $r=v|d|$, giving a downward vertical. Every positive cost
has $k>0$. No ray can enter from $u_0=0$ at finite $v\ge1$, since
it would need $d>0$ and $r=-dv$.

Let $G$ be the ordered product of the positive-cost factors entering
at $v=1$, immediately before their respective meetings with the
vertical. The order is decreasing $u_0=k/c$, with ties in the local
incoming order. In fact at a joint the determinant of two charges is
$u_0(c_a d_b-d_a c_b)$, so for nonvertical inputs the order just
before the joint is precisely the one in \S\ref{sec:diagram}.

\begin{lemma}\label{lem:incomingSupport}
Every elementary input of $G$ satisfies
\[
 1\le i\le c,\qquad 1\le k\le2i .
\]
In particular $|r|+|d|=O(c)$.
\end{lemma}
\begin{proof}
Twist by $\OO(1)$ as in Lemma~\ref{lem:positive}. In the new plane
the charge and the cut are
\begin{equation}\label{eq:incomingCut}
 \begin{gathered}
 (r,k,c-i),\qquad T'=T-1,\qquad Y'=Y-T+1/2,\\
 c=rY'+k(T'-1/2),\qquad
 Y'=0^+,\qquad T'=1/2+c/k .
 \end{gathered}
\end{equation}
The superscript means the value on approach from above. Conversely
every downward input there with $T'>1/2$ untwists to such an input
of $G$. The order along the bottom is increasing $T'$.

First consider the open triangle
\[
 1/2<T'<3/2,\qquad 0<Y'<T'-1/2 .
\]
The depth $T'^2/2-Y'$ on the open sloping side is
$(T'-1)^2/2<1/8$. Hence only the tangent along that side is present,
by the depth argument in \S\ref{sec:boundary}. There is no
interior tangency. No ray can enter across the bottom or at the left
corner, since negative primed degree at $Y'=0$, $T'>0$ contradicts
the discriminant and the half-plane condition. Thus entries come from
the right edge with negative rank, possibly from its top corner.
Mergers preserve negative rank. At entry a rank $-R$ satisfies
\[
 k/R\ge3/2+\sqrt{9/4-2Y'}\ge2,\qquad
 c-k/2=k/2-RY'\ge0 .
\]
Both inequalities persist by addition. In particular the bottom
crossing has $T'\ge1$. This also holds outside the triangle.
For $r<0$, taking the discriminant inequality at the bottom gives
$k\ge2T'|r|\ge2|r|$, whence $i=r+k\ge k/2$. For $r\ge0$ this last
inequality is immediate.

For the upper bound on $i$ consider the whole region
$T'>1/2$, $0<Y'<\min(1,T'-1/2)$. All degrees there are positive.
On the left this follows from the triangle argument, and on the
right it follows from \S\ref{sec:region}. At $T'=3/2$ a
negative degree would again force slope in $(-3,0)$ but have
negative cost $r(Y'-1)$, and a horizontal at $0<Y'<1$ is excluded
by the same section argument as in \S\ref{sec:region}.
Every entry therefore comes from the top $Y'=1$, $T'\ge3/2$,
including the fan at the corner. The cost there is $k(T'-3/2)\ge0$
for downward entries and zero for the horizontal. Addition preserves
nonnegative cost. These ancestry arguments may all be made at finite
order, with the initial tangencies bounded by the depth estimate in
\S\ref{sec:region}. Thus the primed cost $c-i$ is nonnegative.
\end{proof}

\paragraph{Identifying the middle factor.}
Give a monomial the additive grade $i+k+c=3r+2d+c$. Both tangents
have grade one, and Lemma~\ref{lem:incomingSupport} gives finite input
at every bounded grade. Each charge determines a unique supporting
line, so at any truncation the sweep below uses only finitely many
meetings. Factor the two-tangent product in outgoing order as
\[
 T_U T_W=P_0 H_0 N ,
\]
with signs of $d$ positive, zero and negative, respectively.
The negative factors are exactly the verticals of our region in
decreasing $v$, including $T_U$ last. Indeed a negative output with
monomial $U^p W^m$ has $p>2m$ and
$v=(p-m)/(p-2m)\ge1$. Conversely such a vertical traces back to the
corner, since nonparallel inputs in the region cannot create a
cost-zero charge. The decreasing order follows from the outgoing
determinant order.

Sweep from $v=1$ to the right, prepending each vertical at the top
and following it downward through its meetings. Start with $T_U$ at
$v=1$, counting it just once. Retain exits at $u_0=0$ on the right.
Consistency at the successive meetings gives
\[
 NG=P_1 H_1 N_1 .
\]
Indeed, at bounded grade, every negative degree eventually exits,
positive degrees tend to infinite height and horizontals stay at
constant height. All positive-cost horizontal terminal values occur
in this sweep, since their lines continue to $v=\infty$. Thus
\[
 T_U T_W G=P_0(H_0P_1H_0^{-1})(H_0H_1)N_1 .
\]
Conjugation by $H_0$ preserves positive degree. The three factors
grouped by sign are unique by comparison at the first differing
grade, since products of correction terms add grades and each sign
class is closed under addition. The middle operator fixes $x$ and
multiplies $z$ by
\begin{equation}\label{eq:incomingCenter}
 \mathcal H(x,q)=\prod_{r\ge1,\,h\ge0}(1+x^rq^h)^{A(r,h)},
 \qquad A(r,0)=A_r^0 .
\end{equation}
Here the primitive normal of a positive-rank horizontal acts with
exponent one on $z$, and Proposition~\ref{prop:cover} identifies the
positive-cost exponents.

\begin{lemma}\label{lem:incomingAnalytic}
The elementary exponents $A$ in $G$ satisfy $\log A=O(c)$ with an
absolute constant. Write the coordinate images under $G$ as
\[
 U\exp g_1(U,W,q),\qquad W\exp g_2(U,W,q).
\]
On every bounded polydisk in $U,W$ the shifts $g_i$ are holomorphic
for sufficiently small $|q|$. They vanish for $q=0$ or $W=0$.
\end{lemma}
\begin{proof}
For $d=0$ use persistence and the horizontal estimate of
\S\ref{sec:rep}. For $d>0$ continue to $v=5$ and absorb $d$
copies of $e_5$ as in~\eqref{eq:up}--\eqref{eq:up2}. The comparison
rank $r+5d$ and second Chern number are $O(c)$ by
Lemma~\ref{lem:incomingSupport}. Thus~\eqref{eq:dim} gives the claim.
For $d=-p<0$, $r\le12k$, put $l=\lfloor c/k\rfloor+1$. The forward
crossing with $w_l$ has
\[
 Y=1+(c+pl)/r<1+l<(3/2+l)^2/2-1/8.
\]
Hence $w_l$ is present. Using $p+1$ copies as in~\eqref{eq:down}
gives $A\le3a_r(r+c+(p+1)l+2)$, since $p+1\le r$ and the
binomial coefficient with top $3r$ dominates the gcd. Again all
sizes are $O(c)$.

For $r>12k$ twist and reflect the terminal charge to
$(R,-D,C)=(r,-k,c-i+3k)$. The terminal exponents are unchanged.
Indeed twisting and Proposition~\ref{prop:reflection} preserve the
intersection totals. Both operations preserve the projected gcd
and commute with taking integral halves, so the same holds for the
exponents by induction in~\eqref{eq:binary}. Now $R/D>12$,
$C\ge0$ and $R+C=O(c)$. Persistence and Lemma~\ref{lem:coarse}
give the required bound.

There are polynomially many inputs at each cost. On a slightly larger
polydisk the sum of the sup norms of their logarithmic shifts is
bounded by $\sum_{c\ge1}\operatorname{poly}(c)(B|q|)^c$ for some
$B$, using the branch of the logarithm equal to zero at $q=0$.
The same estimate holds for first derivatives on an intermediate
polydisk by Cauchy's estimate. For small $|q|$ the sum of coordinate
displacements keeps all partial compositions in that intermediate
polydisk. The product of their individual Lipschitz bounds is bounded
by the exponential of a convergent sum of derivative bounds for the
displacements. Thus inserting any omitted tail changes the product
by at most a constant times the sum of tail norms. This argument
also applies to the accumulated logarithmic shifts by adding two
coordinates recording their sums. The ordered finite products
therefore converge locally uniformly, and $k\ge1$ gives the stated
vanishing.
\end{proof}

\paragraph{Inputs through cost two.}
The following table gives all cost-one inputs and all cost-two
inputs with $d>0$. The rows record elementary exponents before
expanding the powers of each binomial.
\begin{equation}\label{eq:smallcosts}
 \begin{array}{c|c|c|c|r}
 c&k&(r,d,c)&U^iW^k&A\\ \hline
 1&2&(-1,3,1)&UW^2&3\\
 1&1&(0,1,1)&UW&9\\
 2&3&(-1,4,2)&U^2W^3&9\\
 2&2&(0,2,2)&U^2W^2&36\\
 2&1&(0,1,2)&UW&9
 \end{array}
\end{equation}
In particular $UW^2q$ precedes $UWq$ in the incoming word.

To check the support, use~\eqref{eq:incomingCut}. Equality $k=2c$
in the triangle requires entry at its top right corner with
$k=2|r|$. The two tangent charges there in primed rank and degree
are $(1,-1),(-1,2)$, with monomials denoted by $X,Y$ in this
calculation. Only the latter has equality. Hence the primitive
tangent contributes three at $(c,k)=(1,2)$ and its double gives
no new elementary factor at $(2,4)$. For $(2,3)$ the triangle
requires $r=-1$ by $k\ge2|r|$. Two negative ranks cannot merge to
give it. The entry equation $2=-Y'+3$ places it at the corner,
where its monomial is $XY^2$.

For $(1,1)$ and $(2,2)$ the crossing lies at $T'=3/2$.
No positive rank can come from the triangle and negative rank
is excluded near the bottom by the discriminant. The vertical
directions $XY,(XY)^2$ from the corner cannot gain any further
contribution for $0<Y'<1$, since a nonparallel merger of rank
zero would require a positive rank. Finally at $(2,1)$ with $d>0$
we have $r\le0$, and $1+rT'>0$ forces $r=0$. The two tangents at
$(T',Y')=(5/2,3)$ produce the primitive sum. Below this point a new
nonparallel merger would require $\sum |r_a|\ge2$, contradicting
\[
 1=\sum_a(k_a+r_a T')\ge
 \sqrt{T'^2-2Y'}\sum_a|r_a|>1 .
\]

For the corner exponents use the Hamiltonian Lie algebra with
$[X,Y]=3XY$. Put $L=D(X)$, $M=D(Y)$, where
$D(Z)=\sum_{m\ge1}(-1)^{m-1}Z^m/m^2$. Removing the two exterior
tangents gives the interior product $e^{-M}e^Le^Me^{-L}$ in the
exponential group. Write
\[
 J=e^{-\operatorname{ad}M}L-L
 =\sum_{m\ge1}\frac{(-1)^{m-1}X^m}{m^2}
       \big((1+Y)^{3m}-1\big).
\]
Modulo $X^3$ the logarithm of $e^{L+J}e^{-L}$ is
$J+\tfrac12[L,J]$. Its coefficients at $XY,XY^2,X^2Y^2$ are
$3,3,-15/4+9=21/4$, respectively. No bracket of distinct interior
directions contributes at these bidegrees, since each interior
monomial involves both variables. Thus the two primitive exponents
are nine, also giving nine for the primitive sum at $(5/2,3)$.
The coefficient at $X^2Y^2$ includes the double cover of $XY$.
By~\eqref{eq:log} it equals $A/6-3/4$, so $A=36$.

\subsection{Analytic parametrization of the horizontal factor}\label{sec:param}

Write $\widehat{\mathcal P}(q)=\mathcal P(-\log q)$ for $0<q<1$.
We will find this function near zero by locating the first singularity
of $\mathcal H(x,q)$ in $x$. Our parameter $t$ is chosen so that at
zero cost the rank variable is $x=t(1-t)^3$. We construct the
parametrization across the critical point of this polynomial.

\paragraph{Splitting Laurent series.}
Fix $R=6/5$. Use the Banach algebra of Laurent series in $w$ with norm
$\|\sum_j a_j w^j\|_R=\sum_j|a_j|R^j$. Let $P_+$ retain the strictly
positive powers, $P_-=1-P_+$ the nonpositive powers, and $[w^0]$ the
constant term. Positive powers correspond to positive degree in the
scattering product. In fact, for a scalar $\alpha$ to be determined, set
\begin{equation}\label{eq:edgecoords}
 y=\frac{t}{(1-t)^3},\qquad x=\frac y\alpha,\qquad
 z=\frac{xw}{\alpha},\qquad U=\frac{\alpha}{w},\qquad
 W=\frac{yw^2}{\alpha^3}.
\end{equation}
Then $x^rz^dq^c=x^k(w/\alpha)^d q^c$ with $k=r+d$.

For $h_1,h_2$ in the range of $P_+$ put
\[
 W_1=\frac{y(1+w)^3}{w}e^{-h_2},\qquad
 1+W_1=B_+B_-,\qquad
 U_2=\frac{\alpha}{w}B_-^{-3}e^{-h_1}.
\]
Here $B_\pm=\exp(P_\pm\log(1+W_1))$, so $B_+(0)=1$ and the
exterior factor $B_-$ is invertible up to and including infinity.
The logarithm will be specified locally below. Recall that the images
of $U,W$ under $G$ are $Ue^{g_1},We^{g_2}$. Our equations are
\begin{equation}\label{eq:modeeq}
 h_i=P_+ g_i(U_2,W_1,q)\quad(i=1,2),\qquad
 \alpha B_+(-1)^3 e^{-h_1(-1)}=1 .
\end{equation}
The projections remove the positive powers from the output. The scalar
condition will cancel a zero in the change of input coordinates.

\begin{lemma}\label{lem:modeeq}
There is a holomorphic solution of~\eqref{eq:modeeq} near
$[0,1/4]\times\{0\}$ in the $(t,q)$-plane, with
\begin{equation}\label{eq:basefactors}
 h_i=0,\quad B_+=1+t(3-t)w+tw^2,\quad
 B_-=\frac{1+t/w}{(1-t)^3},\quad \alpha=(1-t)^{-6}
 \qquad(q=0).
\end{equation}
At $t=0$ we have $h_i=0$ and $\alpha=1$.
\end{lemma}
\begin{proof}
The product in~\eqref{eq:basefactors} is $1+y(1+w)^3/w$.
For $0<t\le1/4$ the two roots of $B_+$ are conjugate with modulus
$1/\sqrt{t}\ge2$, and $B_-$ has its only zero at $-t$.
At $t=0$ both factors are one. Thus on a slightly thicker annulus
about $|w|=R$ we may use the sum of the interior and exterior logarithms,
normalizing the interior one to vanish at zero. Perturbing in the
Banach algebra defines the logarithm locally. Its possible additive
ambiguity in $2\pi\mathrm{i}\ZZ$ leaves both factors unchanged.
Since $B_+(-1)=(1-t)^2$ and $g_i(\cdot,\cdot,0)=0$, the displayed
values solve the equations.

The substitutions into $g_i$ are analytic in this algebra. Indeed
the norms of $U_2,W_1$ stay bounded in a neighborhood of the displayed
solution. Apply Lemma~\ref{lem:incomingAnalytic} on a polydisk with
radii larger than these bounds. Cauchy estimates give absolute
convergence in norm of the Taylor series after substitution for
small $q$.
Evaluation of positive modes at $-1$ is bounded since $R>1$.

Move the right sides of the first two equations to the left.
At $q=0$ their derivative in $(h_1,h_2)$ is the identity and their
derivative in $\alpha$ vanishes. In the last equation the derivative
in $\alpha$ is $(1-t)^6$. The analytic implicit function theorem
therefore applies. Local uniqueness along the displayed solution and
compactness give a common neighborhood of the segment. At $t=0$ every
input to $G$ contains a positive power of $W$, so $W_1=0$ gives the
last assertion.
\end{proof}

\begin{prop}\label{prop:edgecenter}
With $x=x(t,q)$ as in~\eqref{eq:edgecoords}, we have the identity of
germs at $(0,0)$
\begin{equation}\label{eq:edgecenter}
 \mathcal H(x(t,q),q)=
 \alpha^3 B_-(\infty)^{-3}
 \exp\!\left([w^0]\big(g_1(U_2,W_1,q)+g_2(U_2,W_1,q)\big)\right).
\end{equation}
The right side continues holomorphically in the parameters to a
neighborhood of $[0,1/4]\times\{0\}$.
\end{prop}
\begin{proof}
First take $t,q$ close to zero. Change the input values of $U,W$ to
\[
 \widetilde U=\frac{\alpha}{w}B_+^3e^{-h_1},\qquad
 \widetilde W=\frac{W_1}{(1+\widetilde U)^3}.
\]
The ratios to the original inputs are
\[
 \frac{\widetilde U}{U}=B_+^3e^{-h_1},\qquad
 \frac{\widetilde W}{W}=
 \alpha^3\left(\frac{1+w}{w+\alpha B_+^3e^{-h_1}}\right)^3 e^{-h_2}.
\]
Both have constant term one and only positive powers beyond it.
Indeed the denominator inside the parentheses vanishes at $-1$
by~\eqref{eq:modeeq}. At $t=0$ it is $w+1$, so this is the unique
zero in the disk, simple, by Rouch\'e's theorem for small parameters.
The cancellation gives an invertible holomorphic quotient there.

The two tangent transformations send these inputs to $U_2,W_1$,
since $W_1=\widetilde W(1+\widetilde U)^3$ and
$U_2=\widetilde U/(1+W_1)^3$. Applying $G$ next, the final ratios
to $U,W$ are
\begin{equation}\label{eq:exteriorratios}
 B_-^{-3}e^{g_1-h_1},\qquad
 \alpha^3(1+w^{-1})^3 e^{g_2-h_2},
\end{equation}
with $g_i$ evaluated at $(U_2,W_1,q)$. They have only nonpositive
powers by~\eqref{eq:modeeq}. Since $z=UW$, the product of their
constant terms is the right side of~\eqref{eq:edgecenter}.

We verify that this extraction agrees with the formal scattering
order. Use $\xi=z/x$ as the independent Laurent variable and work in
$\CC((\xi^{-1}))[[x,q]]$. A monomial becomes $x^k\xi^d q^c$.
The grading $i+k+c=3k-d+c>0$ of \S\ref{sec:incoming} bounds the
positive powers of $\xi$ at each bidegree $(k,c)$. Both indices
are nonnegative, and the sole input of bidegree $(0,0)$ is $T_U$,
which fixes $\xi$ and multiplies $x$ by $(1+\xi^{-1})^3$.
Thus the ordered products are defined in this completion, taking
Laurent expansions at infinity at each bidegree.

The analytic change of input also defines a substitution in this ring.
Indeed $x_t(0,q)=1$ and $w=\alpha(t,q)\xi$, so one can first expand in
$t,q$ and then replace $t$ by $t(x,q)$ and $w$ by $\alpha\xi$.
The coefficients before this replacement are Laurent polynomials.
To see this, each coefficient of $q^c$ in $g_i$ is a polynomial in
its first two arguments by the finite input at each positive cost.
At $q=0$ the explicit
factors~\eqref{eq:basefactors} have Laurent polynomial coefficients in
$t$. Inductively the factor $q$ in $g_i$ determines the next
coefficients of $h_i$ from lower orders, after which splitting the
logarithm and the scalar equation determine $B_\pm,\alpha$.
All inversions and logarithms here expand about units at $t=q=0$.
In the second input ratio the denominator inside the parentheses
is divisible coefficientwise by $w+1$, and the quotient starts with
one. This proves the assertion and also shows that the signs of the
modes are preserved on changing variables.

Write $M=T_U T_W G$ and let $C_+$ denote the input substitution
in the original variables. With the pullback convention,
$C_+ M$ has the ratios~\eqref{eq:exteriorratios}. Multiply on the
right by $T_U^{-1}$. This leaves the first ratio unchanged and
multiplies the second by $(1+(C_+M)(U))^{-3}$, a series with constant
term one and strictly negative remaining powers of $\xi$. Thus the
constant terms are preserved. Both $C_+$ and $C_+ M T_U^{-1}$ now
reduce to the identity modulo $(x,q)$.

For such substitutions a factorization into positive and nonpositive
parts is unique. Here the signs refer to the nonidentity terms of
the coordinate ratios. These support conditions are preserved by
composition and inversion within each part, by expansion in $(x,q)$.
At the first differing total degree in $x,q$, changes in the two
parts enter additively and have disjoint Laurent support. This proves
uniqueness by induction. Apply it to
$M T_U^{-1}=C_+^{-1}(C_+ M T_U^{-1})$ and to the ordered scattering
factorization from \S\ref{sec:incoming}, with its final negative
factor likewise multiplied by $T_U^{-1}$. In the latter the constant
term of the nonpositive multiplier on $z$ is exactly $\mathcal H(x,q)$,
since the horizontal part fixes $x$ and the strictly negative terms
cannot affect that coefficient. This proves the germ identity.
Only its right side is needed for continuation, so invertibility of
the input change away from the germ is unnecessary.
\end{proof}

\paragraph{The critical value.}
At $q=0$ the parametrization reads
\[
 x(t,0)=t(1-t)^3,\qquad
 \mathcal H(x(t,0),0)=(1-t)^{-9}.
\]
The derivative $x_t(t,0)=(1-t)^2(1-4t)$ vanishes at $t_0=1/4$,
where $x_{tt}(t_0,0)=-9/4$. Let $t_*(q)$ be the analytic solution
of $x_t(t_*(q),q)=0$ with $t_*(0)=t_0$, and set $x_*(q)=x(t_*(q),q)$.
For small positive $q$ the solution is real by conjugation symmetry,
and $x_t>0$ on $[0,t_*(q))$ by compactness away from $t_0$ and
simplicity of the critical point near $t_0$. The right side
of~\eqref{eq:edgecenter} has nonzero $t$-derivative at $(t_0,0)$,
hence also at $(t_*(q),q)$. Locally $x_*(q)-x(t,q)$ is the square
of an analytic parameter with nonzero derivative in $t$, since the
zero is double with positive leading coefficient. In this parameter
the multiplier has a nonzero linear term. Thus its continuation from
$x=0$ has a genuine square-root singularity at $x_*(q)$.

For fixed small positive $q$, the power series in $x$ has nonnegative
coefficients. For $0<x<1$ the product defining $\mathcal H$ converges
to a finite value exactly when
$\sum_{r\ge1,\,h\ge0} A(r,h)x^r q^h$ is finite, by
$z/2\le\log(1+z)\le z$ for $0\le z\le1$ and monotone convergence.
By Corollary~\ref{cor:dual} the positive-cost part has radius
$\exp(-\mathcal P(-\log q))<e^{-s(1)}=27/256$. The zero-cost
part has radius $27/256$ by the parametrization at $q=0$ and
Pringsheim's theorem. Recall its short proof for a series with
nonnegative coefficients and finite positive radius $r_0$. If the
sum extended holomorphically across $r_0$, its Taylor coefficients
there would be the limits of the termwise differentiated series
divided by the corresponding factorials, by monotone convergence.
Evaluating that Taylor series a little to the right and interchanging
the nonnegative sums would give convergence beyond $r_0$.
For positive $q$ the same theorem excludes a
radius smaller than $x_*(q)$, since~\eqref{eq:edgecenter} continues
the germ along the entire positive segment before that point. The
singularity excludes a larger radius. Consequently
\begin{equation}\label{eq:criticalpressure}
 \widehat{\mathcal P}(q)=-\log x_*(q),\qquad
 \widehat{\mathcal P}(0)=s(1),
\end{equation}
where the first equality for small positive $q$ gives a holomorphic
extension to a neighborhood of zero.

\subsection{The first two variations of the critical value}\label{sec:coeff}

We compute ordinary Taylor coefficients in $q$, first at fixed $t$
near $t_0=1/4$, then along the critical locus. Write
\[
\begin{gathered}
 h_1=q\phi+q^2\phi_2+O(q^3),\qquad
 h_2=q\psi+q^2\psi_2+O(q^3),\\
 \log\alpha=-6\log(1-t)+a_1(t)q+a_2(t)q^2+O(q^3).
\end{gathered}
\]
At $q=0$ the arguments $U_2,W_1$ of the incoming maps are
\[
 U_0=\frac{(1-t)^3w^2}{(w+t)^3},\qquad
 W_0=\frac{t(1+w)^3}{w(1-t)^3}.
\]
For this computation put
\[
 A=U_0W_0,\qquad B=U_0W_0^2,\qquad
 C=\frac{W_0}{1+W_0},\qquad
 \Lambda(L)=(P_+L)(-1).
\]
For an input of cost two we only need its value at these base
arguments. The monomial $U_0^{r+k}W_0^k$ is holomorphic at all finite
points of $|w|\ge 6/5$ and is $O(w^{k-r})=O(w^d)$ at infinity.
Hence the inputs of cost two with $d\le 0$ have zero positive
projection. We use~\eqref{eq:smallcosts} for the remaining inputs.

\paragraph{First variation.}
For a binomial with monomial $U^iW^jq^c$ and exponent $e$, its
logarithm enters the two coordinate increments with multipliers
$e(-j,i)/\gcd(|i|,|j|)$. Thus~\eqref{eq:modeeq} gives
\[
 \phi=P_+(-9A-6B),\qquad \psi=P_+(9A+3B).
\]
The strictly positive powers at infinity are
\[
 P_+A=tw,\qquad
 P_+B=\frac{t^2w}{(1-t)^3}
 \big(w^2+(6-3t)w+15-18t+6t^2\big).
\]
To evaluate the scalar equation, let $p$ be a polynomial with
$p(0)=0$. Then
\begin{equation}\label{eq:edgeproject}
 P_-(Cp)=R_p\left(\frac1t-\frac1{w+t}\right),\qquad
 R_p=-\frac{t(1-t)}{1+2t}p(-t),\qquad
 \Lambda(Cp)=\frac{p(-t)}{1+2t}.
\end{equation}
Indeed, by~\eqref{eq:basefactors} the only possible pole of
$p/(1+W_0)$ inside the circle is at $-t$, with residue $R_p$.
Subtracting the principal part from $Cp=p-p/(1+W_0)$ leaves
a holomorphic function whose constant term is $R_p/t$ since
$(Cp)(0)=0$. Evaluation at $-1$ uses $C(-1)=0$.
As $[q]\log(1+W_1)=-C\psi$, the scalar equation gives
\[
 a_1(t)=\phi(-1)+3\Lambda(C\psi)
 =\frac{3t(3t^4-12t^3+17t^2-8t-3)}{(t-1)^3(2t+1)}.
\]
In particular $a_1(t_0)=39/8$ and $a_1'(t_0)=1855/54$.

\paragraph{Second variation.}
In the rest of the fixed-parameter calculation take $t=t_0$.
The first variations of the two arguments are
\[
 D_1=[q]\log(U_2/U_0)=a_1(t_0)+3P_-(C\psi)-\phi,\qquad
 [q]\log(W_1/W_0)=-\psi .
\]
Using~\eqref{eq:edgeproject}, we obtain
\[
\begin{aligned}
 \phi&=-\tfrac89w^3-\tfrac{14}3w^2-\tfrac{143}{12}w,\qquad
 \psi=\tfrac49w^3+\tfrac73w^2+\tfrac{85}{12}w,\qquad
 R_\psi=\tfrac{235}{1152},\\
 D_1&=\frac{256w^4+1408w^3+3768w^2+2967w+351}{288w+72}.
\end{aligned}
\]
In the incoming order $UW^2q$ acts before $UWq$. Its action
multiplies $U,W$ by $(1+UW^2q)^{-6},(1+UW^2q)^3$, respectively.
Thus the argument $UW$ in the second binomial picks up the factor
$(1+UW^2q)^{-3}$. The coefficients of $q^2$ in the two binomial
logarithms are therefore
\[
 B^{[2]}=B(D_1-2\psi-B/2),\qquad
 A^{[2]}=A(D_1-\psi-3B-A/2).
\]
The three direct contributions of cost two in~\eqref{eq:smallcosts}
have monomials $AB,A^2,A$ after removing $q^2$. Including their
primitive normal vectors gives
\[
\begin{aligned}
 \phi_2&=P_+(-6B^{[2]}-9A^{[2]}-27AB-36A^2-9A),\\
 \psi_2&=P_+(3B^{[2]}+9A^{[2]}+18AB+36A^2+9A).
\end{aligned}
\]
All finite poles of the expressions being projected lie inside
the circle. Dividing the numerators by the denominators and
dropping the constant terms of the quotients yields
\[
\begin{aligned}
31104\phi_2={}&2048w^6+21504w^5+132096w^4+169120w^3\\
 &-676572w^2-2650641w,\\
31104\psi_2={}&-1024w^6-10752w^5-60864w^4-45680w^3\\
 &+492348w^2+1797915w .
\end{aligned}
\]
In particular $\phi_2(-1)=1917589/31104$ and
$\psi_2(-1/4)=-1672883/124416$.

The second coefficient in $\log(1+W_1)$ is $-C\psi_2+J_2/2$ with
$J_2=C(1-C)\psi^2$. The rational function $J_2$ has principal part
\[
 M(w)=-\frac{55225}{1327104(w+t)^2}
      +\frac{359785}{995328(w+t)}
\]
at its only interior pole $-t$, as follows by evaluating
$(w+t)^2J_2$ and its derivative there. Since $J_2(0)=J_2(-1)=0$,
we get $\Lambda(J_2)=M(0)-M(-1)=249335/186624$.
Now~\eqref{eq:modeeq} and~\eqref{eq:edgeproject} give
\[
 a_2(t_0)=\phi_2(-1)+\frac{3\psi_2(-t_0)}{1+2t_0}
 -\tfrac32\Lambda(J_2)=\frac{4075255}{124416}.
\]

\paragraph{Motion of the critical point and duality.}
Put $\mathcal L(t,q)=-\log x(t,q)$. Then
\[
 \mathcal L(t,q)=-\log t-3\log(1-t)+a_1(t)q+a_2(t)q^2+O(q^3).
\]
Since $\mathcal L_{tt}(t_0,0)=64/3$, differentiating
$\mathcal L_t(t_*(q),q)=0$ gives
\[
 t_*(q)=\frac14-\frac{a_1'(t_0)}{\mathcal L_{tt}(t_0,0)}q+O(q^2)
       =\frac14-\frac{1855}{1152}q+O(q^2).
\]
Consequently~\eqref{eq:criticalpressure} yields
\[
 [q^2]\widehat{\mathcal P}(q)
 =a_2(t_0)-\frac{a_1'(t_0)^2}{2\mathcal L_{tt}(t_0,0)}
 =\frac{4075255-3441025}{124416}=\frac{1305}{256}.
\]
This proves the expansions
\begin{equation}\label{eq:edgepressure}
\begin{aligned}
 \widehat{\mathcal P}(q)&=s(1)+\frac{39}{8}q+\frac{1305}{256}q^2+O(q^3),\\
 x_*(q)&=\frac{27}{256}
 \left(1-\frac{39}{8}q+\frac{1737}{256}q^2+O(q^3)\right).
\end{aligned}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:analytic}]
Write $a=39/8$ and $\gamma=1305/256$. With $q=e^{-\beta}$,
\[
 -\mathcal P'(\beta)=q\widehat{\mathcal P}'(q),\qquad
 \mathcal P''(\beta)=q\widehat{\mathcal P}'(q)
             +q^2\widehat{\mathcal P}''(q)>0
\]
for all sufficiently small positive $q$, by~\eqref{eq:edgepressure}.
The map $u=q\widehat{\mathcal P}'(q)$ has an analytic inverse
\[
 q(u)=u/a-2\gamma u^2/a^3+O(u^3)
\]
at zero. For small $u>0$ the point $\beta=-\log q(u)$ minimizes
$\mathcal P(\beta)+\beta u$ by convexity. Thus~\eqref{eq:dual}
gives
\[
 s(1+u)=\widehat{\mathcal P}(q(u))-u\log q(u).
\]
Since $q(u)/u$ is analytic and positive near zero, subtracting
$u\log(1/u)$ leaves a real analytic function across zero. Its
Taylor polynomial through degree two is
\[
 s(1)+(1+\log a)u+\frac{\gamma}{a^2}u^2,
 \qquad \frac{\gamma}{a^2}=\frac{145}{676}.
\]
The remainder is $u^3$ times a real analytic function. Differentiation
gives $s'(1+u)=\beta$ and
\[
 s''(1+u)=-1/\mathcal P''(\beta)
 =-1/u+145/338+O(u)<0
\]
on a sufficiently short interval, as claimed.
\end{proof}

\section{Strict concavity and zeros of rank polynomials}\label{sec:concavity}

An affine interval of $s$ gives a corner of the convex function $\Psi$. We detect such corners
through the local density of complex zeros of the rank polynomials $Q_n$ from
Section~\ref{sec:main}. This argument is independent of the analytic parametrization in
Section~\ref{sec:edgeexp}.

\subsection{Local density of zeros}\label{sec:zeros}

Define $\sigma(y)=(1-y)s(1/(1-y))$ for $0\le y<1$, and $\sigma(1)=0$.
The dimension bound in~\eqref{eq:dim} gives continuity at one.
The perspective transformation preserves concavity. Taking the largest
term of $Q_n(e^p)$ gives
\begin{equation}\label{eq:rankdual}
 \Psi(p)=\max_{0\le y\le1}\{\sigma(y)+py\}.
\end{equation}
Indeed, along a subsequence with $r/n\to1-y>0$ this follows from
the joint limit~\eqref{eq:entropy}. If $r=o(n)$, the same dimension bound gives
$\log a_r(n)=o(n)$. The leading monomial realizes $y=1$.
Conversely every $y<1$ can be attained by rounding. The error in
taking the largest term is at most $\log(n+2)/n$.
The convergence on the real axis is locally uniform because the real
derivatives of $n^{-1}\log Q_n(e^p)$ are between $0$ and $(n+1)/n$.

The smallest and largest maximizers in \eqref{eq:rankdual} are $\Psi'_-(p)$
and $\Psi'_+(p)$, respectively, by the secant inequalities and compactness.
A nontrivial interval of maximizers is exactly an affine interval
of $\sigma$ exposed by slope $-p$. Under $\lambda=1/(1-y)$, an affine
function $s(\lambda)=A\lambda+B$ becomes $\sigma(y)=A+B(1-y)$,
and conversely. The two endpoints $y=0,1$ cannot maximize for finite
$p$ by the edge expansion and the unboundedness of $s$, respectively.
Thus a maximal affine interval $[\lambda_1,\lambda_2]$ of slope $A$
and intercept $B$ gives a jump at $p=B$ of size
$1/\lambda_1-1/\lambda_2$.

\paragraph{Rescaling the logarithmic potentials.}
For complex $z$ put $U_n(z)=n^{-1}\log|Q_n(e^z)|$. These functions are
subharmonic and satisfy $U_n(z)\le U_n(\operatorname{Re} z)$ by positivity.
Fix $p$ and any sequence $t_j\downarrow0$. For each $j$ select
$n_j\to\infty$ approximating the inner upper or lower limit in
\eqref{eq:density} within $1/j$ and so large that
\[
 \sup_{|x-p|\le1,\ x\in\RR}|U_{n_j}(x)-\Psi(x)|\le t_j/j .
\]
For $\delta=\Psi'_+(p)-\Psi'_-(p)$ the rescaled functions
\[
 v_j(z)=\frac{U_{n_j}(p+t_jz)-\Psi(p)}{t_j}
 \quad\hbox{converge on the real axis to}\quad
 V(x)=\Psi'_-(p)x+\delta\max(x,0)
\]
locally uniformly, by the one-sided derivatives. They are locally
bounded above on $\CC$ and $v_j(0)\to0$. Subharmonic compactness
and Hartogs' lemma \cite[Theorems 2.4.8--2.4.9]{DS} give, along
a subsequence, an $L^1_{\rm loc}$ limit $v$ with
$v(z)\le V(\operatorname{Re} z)$ and $v(x)=V(x)$ for real $x$. Indeed the upper
bound passes almost everywhere and then everywhere by submean values,
and $\limsup_jv_j(x)\le v(x)$ gives the reverse bound on the real axis.

On each open half-plane $\operatorname{Re} z>0$ and $\operatorname{Re} z<0$ the majorant is
harmonic. Equality at an interior real point gives equality throughout
by the maximum principle. Hence every subsequential limit equals
$V(\operatorname{Re} z)$ almost everywhere.

Let $\Delta$ here denote the planar Laplacian and $\delta_w$ the
unit point mass at $w$. By local factorization and
$\Delta\log|z|=2\pi\delta_0$, the distributional Laplacian of
the log modulus counts zeros with weight $2\pi$. Thus
\[
 \frac{\Delta v_j}{2\pi}
 =\frac{1}{n_jt_j}\sum_{Q_{n_j}(e^\zeta)=0}
       \delta_{(\zeta-p)/t_j}
 \ \longrightarrow\ \frac{\delta}{2\pi}\,
          \text{arclength on the imaginary axis}.
\]
The convergence holds on compactly supported continuous tests by
positivity and local boundedness of the masses, the latter obtained
by testing a smooth majorant. The unit disk has boundary of limiting
measure zero and diameter two. This gives \eqref{eq:density} for
both choices of subsequence. The order of limits matters. No rate
of real-axis convergence was assumed.

\paragraph{A sufficient local condition for analyticity.}
Suppose the last hypothesis of Theorem~\ref{thm:zeros} holds. Fix $p$
and take a subsequence with $N_n(p,t_p)/n\to0$. The preceding compactness
argument without rescaling gives a subharmonic limit $v$ on
$|z-p|<t_p$ with
\[
 v(z)\le \Psi(\operatorname{Re} z),\qquad v(x)=\Psi(x)\quad(x\in\RR,\ |x-p|<t_p).
\]
Its Laplacian vanishes since the total zero mass on this disk tends to
zero. Thus $v$ is harmonic, and $\Psi$ is real analytic near $p$.
Both the subsequence and the radius may depend on $p$. This proves
analyticity on the entire real axis.

\paragraph{Strict positivity of the second derivative.}
The limiting slopes of $\Psi$ at $-\infty$ and $+\infty$ are $0$ and $1$ by~\eqref{eq:rankdual}
and boundedness of $\sigma$.
Real analyticity therefore precludes agreement with an affine function on any open
interval. Since $U_n(\bar z)=U_n(z)$, the harmonic extension $v$ is
even in the imaginary coordinate. Near $p$ it therefore equals the
real part of the holomorphic Taylor extension of $\Psi$.

If $\Psi''(p)=0$, convexity and analyticity imply that the first nonlinear
Taylor term is $a(z-p)^m$ for some even $m\ge4$ and $a>0$.
Put $z=p+\rho e^{2\pi i/m}$. Then
\[
 v(z)-\Psi(\operatorname{Re} z)
 =a\rho^m\big(1-\cos^m(2\pi/m)\big)+O(\rho^{m+1})>0
\]
for small $\rho>0$, a contradiction. Hence $\Psi''>0$ everywhere.
For every $\lambda>1$ there is a unique $p$ with
$\Psi'(p)=1-1/\lambda$. Analytic inversion and \eqref{eq:rankdual} give
\[
 s(\lambda)=\lambda \Psi(p)-(\lambda-1)p,\qquad
 s''(\lambda)=-\frac{1}{\lambda^3\Psi''(p)}<0 .
\]
This completes Theorem~\ref{thm:zeros}.

\paragraph{What remains to be bounded.}
A disk centered on the real axis with radius less than $\pi/2$ in the logarithmic coordinate
maps into the right half-plane. Consequently the stronger condition
\begin{equation}\label{eq:halfcriterion}
 \liminf_{n\to\infty}\frac1n
     \#\{\zeta:Q_n(\zeta)=0,\ \operatorname{Re}\zeta>0\}=0
\end{equation}
implies the disk hypothesis, with multiplicities understood.
Coefficient positivity alone does not suffice. For instance
$1+z+\cdots+z^n$ has limiting pressure $\max(0,p)$ and density
$1/\pi$ at $p=0$ by direct enumeration of its roots of unity.

\paragraph{A curvature bound under the half-plane condition.}
Under~\eqref{eq:halfcriterion} one has
\[
 s''(\lambda)\le -\frac{1}{2\lambda(\lambda-1)}\quad(\lambda>1).
\]
To prove this, along a subsequence realizing~\eqref{eq:halfcriterion}
take a weak limit $\nu$ of the measures placing mass $1/n$ at each
reflected root $w=-\zeta$ on the Riemann sphere. This is a probability
measure on the closed right half-plane together with infinity. Factoring
$Q_n$ shows that up to an additive constant
\[
 \Psi(p)=\int\log\frac{|e^p+w|}{1+|w|}\,d\nu(w),
\]
where the integrand vanishes at infinity. Indeed, after discarding the
exceptional roots the kernels are jointly continuous on the remaining
compact set for $p$ in a compact interval. Each discarded kernel has
uniformly bounded local $L^1(dp)$ norm by integration of the logarithmic
singularity for bounded $w$, and uniform boundedness for large $w$.
Their aggregate after division by $n$ tends to zero in local $L^1$.
The difference between the two sides has zero distributional derivative
and hence is constant by continuity.

For $b_w=e^p/(e^p+w)$, with $b_\infty=0$, put $v_w=\operatorname{Re} b_w$.
We have $|b_w|^2\le v_w$, so $(\operatorname{Im} b_w)^2\le v_w(1-v_w)$.
Differentiating under the integral, justified by $|b_w|\le1$, gives
\[
 \Psi''(p)=\int\operatorname{Re}(b_w(1-b_w))\,d\nu(w)
 \le 2\int v_w(1-v_w)\,d\nu(w)
 \le 2\Psi'(p)(1-\Psi'(p)).
\]
Substitution at $\Psi'(p)=1-1/\lambda$ gives the claim.

The two tests have different scopes. To exclude a nontrivial affine
interval it suffices to show that the density in~\eqref{eq:density}
vanishes, even if every fixed disk contains a positive limiting
proportion of roots. The analyticity argument uses vanishing mass in
one fixed disk about each point. Neither test requires all the roots
of a finite polynomial to be real.

\subsection{The last wall crossing and the convergence radius}\label{sec:radius}
The leading term $3z^{n+1}$ in $Q_n$ records a rank-zero
contribution to the last wall crossing. In the incoming
product $G$ of \S\ref{sec:incoming}, let $b_{r,n}$ be the exponent at $(r,1-r,n-1)$.
By~\eqref{eq:incomingCut}, twisting by $\OO(1)$ gives the incoming degree-one charge
$(r,1,n-2-r)$ just above $Y'=0$ at $T'=n-1/2$. For $n\ge2$ the
half-plane condition excludes negative ranks there, and the bound $i=r+1\le n-1$ of
Lemma~\ref{lem:incomingSupport} gives $r\le n-2$. Set
\[
 B_n(U)=\sum_{r=0}^{n-2}b_{r,n}U^{r+1},\qquad
 B(U,q)=\sum_{n\ge2}B_n(U)q^{n-1}.
\]
The only horizontal at this crossing is the structure sheaf with
exponent three. No negative degree occurs there or below, by the
discriminant and the half-plane condition. Modulo terms of degree
at least two, conjugation across this horizontal multiplies the
degree-one term by $(1+U)^3$, as in \S\ref{sec:histories}.
Here $U$ marks the increment of the rank and the simultaneous decrease
of the cost by one at fixed $n$. The outgoing positive-rank
exponents are $3a_r(n)$. At rank zero the two neighboring tangents
give exponent nine and the discriminant argument following~\eqref{eq:smallcosts}
excludes any subsequent increase. It follows that
\begin{equation}\label{eq:rankfactor}
 (1+U)^3B_n(U)=3U\Big(3+\sum_{r=1}^{n+1}a_r(n)U^r\Big)
              =3U^{n+2}Q_n(1/U).
\end{equation}
In particular $Q_n(z)/(1+z)^3$ is a polynomial with nonnegative
integer coefficients for every $n\ge2$, by nonnegativity of $b_{r,n}$
and monic division. This factorization does not settle the density
in \eqref{eq:density}.

In the logarithmic shifts $g_1,g_2$ of Lemma~\ref{lem:incomingAnalytic}, the $W$-linear terms
satisfy $[W]g_1=-B$ and $[W]g_2=U\partial_U B$. Indeed all inputs
have $W$-degree at least one, so composition adds these terms.
For $q=e^{-\beta}\in(0,1)$ their common radius of
convergence in $U$ is
\[
 R_U(q)=\exp(\beta-\widehat{\mathcal P}(q)).
\]
To see this, put $U=e^p$. By the displayed polynomial identity and
\eqref{eq:rankdual}, the limiting logarithm divided by $n$ of $B_n(U)q^{n-1}$ is
\[
 p-\beta+\Psi(-p)
 =\max\left\{-\beta,\ \sup_{\lambda\ge1}
             \frac{p+s(\lambda)-\beta\lambda}{\lambda}\right\}.
\]
This rate is positive for $p>\beta-\widehat{\mathcal P}(q)$ and strictly negative for
$p<\beta-\widehat{\mathcal P}(q)$, since $s(\lambda)/\lambda\to0$. As $q\uparrow1$,
unboundedness of $s$ gives $R_U(q)\to0$. The derivative $U\partial_U B$ has the same radius as $B$.
Hence no fixed polydisk about $(U,W)=(0,0)$ can support convergence
of the original incoming series for all $0<q<1$.
This leaves open analytic continuation in other coordinates.

\paragraph{Regularity in the interior.}
We have not proved the vanishing in~\eqref{eq:density} for every
real $p$, nor the sufficient disk condition of Theorem~\ref{thm:zeros}.
Thus strict concavity and real analyticity throughout $(1,\infty)$
remain open. The shrinking radius above concerns the chosen coordinates
and does not imply a singularity of the entropy in the interior.

\section{Entropy on blowups near the pullback polarization}\label{sec:blowups}

We give a sufficient bound on the distance from the pullback for the blowup formula to apply as
the rank grows. Each summand distributes the excess $N$ among the plane and the exceptional
curves. The largest summand determines the exponential rate in Theorem~\ref{thm:blowup}.

\subsection{The chamber near the pullback}\label{sec:blformula}

We use the notation of~\eqref{eq:blsetup}. For large rank the classes
$J_r$ in Theorem~\ref{thm:blowup} are ample. In fact
$\sum_j\epsilon_j<1$ suffices, by the intersection criterion for
ampleness and the bound on each multiplicity of a plane curve by its
degree. Also $K_Y\cdot J_r=-3+\sum_j\epsilon_j<0$. Expansion of the
discriminant gives
\begin{equation}\label{eq:bldisc}
 \Delta_Y=1+\frac Nr-\frac{3|d|}{2r}+\frac{d^2}{2r^2}
       +\frac12\sum_{j=1}^k\frac{a_j}r\left(1-\frac{a_j}r\right).
\end{equation}
Tensoring by a line bundle of class $D$ replaces $(\xi,n)$ by
\[
 \left(\xi+rD,\ n+(r-1)\xi\cdot D+\binom r2D^2\right).
\]
This preserves slope stability and $\Delta_Y$. We will only transfer
Gieseker counts by twisting when slope semistability coincides with
slope stability. The last sum in~\eqref{eq:bldisc} uses the actual
representatives, so $N$ must be recomputed on changing them.

\begin{lemma}\label{lem:blwall}
Assume $r\ge2$, $\gcd(r,d)=1$, $\epsilon_j>0$, $\sum_j\epsilon_j<1$ and $\Delta_Y\ge0$.
For $1\le s<r$ put $\delta_s=\operatorname{dist}(sd,r\ZZ)$.
If
\begin{equation}\label{eq:bleps}
 \|\boldsymbol\epsilon\|_2^2<
 \left(1+2r^2\Delta_Y\max_{1\le s<r}\frac{s(r-s)}{\delta_s^2}\right)^{-1},
\end{equation}
then $H_0$-slope semistability and $J_r$-slope stability agree in
class $(r,\xi,n)$. There is no strictly slope-semistable sheaf for
$J_r$ in that class.
\end{lemma}
\begin{proof}
Consider $J(t)=H_0-t\sum_j\epsilon_j E_j$ for $0\le t\le1$.
Suppose that at some $t>0$ a slope-semistable sheaf has a saturated
subsheaf $U$ of rank $s$ and the same slope. Both $U$ and the quotient
$V$ are slope semistable. Put
\[
 T=rc_1(U)-s\xi=uH_0+\sum_j b_jE_j.
\]
Then $|u|\ge\delta_s>0$ and $u=-t\sum_j\epsilon_j b_j$.
Using $\Delta_Y=(s\Delta_U+(r-s)\Delta_V)/r
-T^2/(2r^2s(r-s))$ and Bogomolov's inequality gives
\[
 \delta_s^2(\|\boldsymbol\epsilon\|_2^{-2}-1)
 \le -T^2\le 2r^2s(r-s)\Delta_Y ,
\]
contrary to~\eqref{eq:bleps}.

At $t=0$ all slope inequalities for smaller positive ranks are
strict whenever they hold, with gap at least $1/r^2$.
For a fixed sheaf the slopes of subsheaves at $t=1$ are bounded
above, so the strict inequalities persist for small positive $t$.
A violation also persists. On any compact interval of positive
parameters only finitely many affine slope differences can vanish
there. Indeed choose rational ample parameters just beyond both
ends. Upper bounds for the slopes of subsheaves there give lower
bounds there as well for any difference having a zero inside.
Bounded ranks and discreteness give finiteness. Thus a change
would require equality at a positive semistable parameter, which
was excluded.
\end{proof}

For bounded $\Delta_Y$ the hypothesis $\|\boldsymbol\epsilon\|_2
=o(r^{-2})$ suffices since $\delta_s\ge1$. When $|d|=1$ the maximum
in~\eqref{eq:bleps} is $r-1$, so even $o(r^{-3/2})$ suffices.
Negative discriminant gives emptiness at every ample polarization.

\paragraph{The coefficient identity.}
For any $a\in\ZZ$, set $B_{r,a}(\ell)=[z^a q^\ell]B(z,q)^r$.
For the sequences of Theorem~\ref{thm:blowup} with bounded
$\Delta_Y$ we claim that eventually
\begin{equation}\label{eq:blconv}
 I_{J_r}(r,\xi,n)=
 \sum_{\substack{m,\ell_1,\ldots,\ell_k\ge0\\m+\sum_j\ell_j=N}}
 I_d(r,n_d(r)+m)\prod_{j=1}^k B_{r,a_j}(\ell_j).
\end{equation}
The empty sum is zero. The same identity holds for arbitrary
integer $a_j$ whenever the chamber comparison applies and the
plane counts vanish below $n_d(r)$.

Here are the normalization and the change of grading.
Use the first formula of \cite[Corollary 7.7]{Moz} for the full
torsion-free slope stack, iterating at the distinct points with
the nef pullbacks of the plane polarization. In the notation of
\cite[(36)]{Moz} the series is graded by $-\ch_2$ and its coefficient
includes the power $y^{\chi(E,E)}$ of the weight variable.
For a single point with coefficient $a$ on the exceptional curve,
the theta sum is over $(b_1,\ldots,b_r)\in\ZZ^r$ with
$\sum_i b_i=a$, and the increase in $-\ch_2$ is
$\frac12\sum_i b_i^2$ plus the size of an $r$-tuple of partitions.
We may specialize after removing the scalar automorphism group.
Indeed both end stacks have only stable objects by coprimality
and Lemma~\ref{lem:blwall}. For a negative discriminant the nef
stack is empty too, since a slope-semistable sheaf there would
remain stable at some nearby ample class by the same gap argument.

The scalar gerbes are neutral. Determinants of cohomology for the
universal class against a point and against the difference of
$\OO$ and $\OO(-H_0)$ have scalar weights $r$ and $r+d$, respectively.
They give a line of weight one. The plane argument uses $H$ in
place of $H_0$. The same construction gives universal sheaves.
Both moduli spaces are smooth projective by the slope condition
and Serre duality. Thus multiplying by $y^2-1$ removes the gerbe.
At $y=-1$ the weight polynomial gives the total Betti number.
To avoid signs from the extra Euler power, first undo that power
coefficientwise. Equivalently use the unweighted grading by
$r\Delta$ of \cite[Remark 2.4, (18)--(20), Proposition 7.3]{Moz}.
In fact for an increment $l$ of $-\ch_2$ the Euler form changes
by $-2rl+a^2$. The theta exponent in the weight variable is
$\sum_{i=1}^r(r+1-2i)b_i$ up to reversal of the indices.
It has parity $(r-1)a$, equal to that of $-2rl+a^2$.
Hence all the resulting powers are even.

The increase in $c_2$ is consequently
\[
 \frac{\sum_i b_i^2-a^2}{2}+\text{total partition size}
 =\sum_i\binom{b_i}{2}-\binom a2+\text{total partition size}.
\]
This gives precisely the factors of~\eqref{eq:blconv}. The plane
cutoff follows from Theorem~\ref{thm:sublinear}. For $0\le a<r$,
$B_{r,a}(0)=\binom ra$ and $B_{r,a}(\ell)>0$ for all $\ell\ge0$.
In particular for $N=0$ the answer is
$I_d(r,n_d(r))\prod_j\binom r{a_j}$. For $N<0$ the sum vanishes,
and for $N\ge0$ its term with $m=0$ proves nonemptiness for large
rank. This proves the threshold assertion.

The coprimality condition concerns the degree on the plane.
For instance, on the one-point blowup let $r>1$ be odd,
$a=(r-1)/2$, $\xi=aE_1$ and $n=-\binom a2$. Even though
$\gcd(r,a)=1$, a sheaf $F$ of this class cannot be slope semistable
for $H_0-\epsilon E_1$, $0<\epsilon<1$. The slope of $F(-E_1)$
lies strictly between $-3+\epsilon$ and zero, forcing $H^0$ and
$H^2$ to vanish, whereas $\chi(F(-E_1))=a>0$. At the nef class
$H_0$ the direct sum $\OO(E_1)^a\oplus\OO^{r-a}$ is slope semistable.

\subsection{Entropy of the exceptional divisors}\label{sec:kernels}

We first determine the cost of prescribing both exponents in a single
factor of~\eqref{eq:blconv}. Write $h(t)=-t\log t-(1-t)\log(1-t)$,
with $h(0)=h(1)=0$, and put
\[
 K_\alpha(y)=\inf_{\beta>0}\{L_\alpha(\beta)+\beta y\},
 \qquad 0\le\alpha\le1,\quad y\ge0 .
\]

\begin{lemma}\label{lem:blkernel}
The function $K_\alpha(y)$ is jointly continuous on the indicated
closed domain, with $K_\alpha(0)=h(\alpha)$. For $0\le a\le r$ and
$\ell\ge0$ one has
\[
 \frac1r\log B_{r,a}(\ell)=K_{a/r}(\ell/r)+o(1)
\]
uniformly for $\ell/r$ in bounded intervals.
\end{lemma}
\begin{proof}
Give a pair $(b,\pi)$, consisting of an integer and a partition, the probability
\[
 \frac{\exp(\lambda b-\beta e)}{B(e^\lambda,e^{-\beta})},
 \qquad e=\binom b2+|\pi| .
\]
Here $\beta>0$ and $\lambda\in\RR$. All moments of $(b,e)$ are
real analytic in the parameters by local exponential integrability.
The derivative of $\E b$ in $\lambda$ is $\operatorname{Var}(b)>0$.
At $\lambda=-\beta/2$ and $\beta/2$ the integer has a discrete
Gaussian law centered at $0$ and $1$, respectively. Thus the unique
minimizer $\lambda_\alpha(\beta)$ defining $L_\alpha$ solves
$\E b=\alpha$ and lies in $[-\beta/2,\beta/2]$. The implicit function
theorem gives joint real analyticity, including local extensions at
$\alpha=0,1$. At this minimizer
\begin{equation}\label{eq:blvariance}
 -L_\alpha'(\beta)=\E e,\qquad
 L_\alpha''(\beta)=\operatorname{Var}(e)
 -\frac{\operatorname{Cov}(b,e)^2}{\operatorname{Var}(b)}>0 .
\end{equation}
Indeed $|\pi|$ is independent of $b$ and has positive variance.
As $\beta\downarrow0$ the mean energy tends to infinity, already
by the contribution $1/(e^\beta-1)$ from parts of size one.

Keeping just $b=0,1$ and the empty partition gives
$L_\alpha(\beta)\ge h(\alpha)$. For $0<\alpha<1$, evaluating at
$\lambda=\log(\alpha/(1-\alpha))$ gives the matching upper limit
as $\beta\to\infty$. The involution $b\mapsto1-b$ gives
$L_{1-\alpha}=L_\alpha$. At the endpoints the Jacobi triple product
at the optimizer gives
\begin{equation}\label{eq:blhalf}
 L_0(\beta)=L_1(\beta)
 =2\sum_{m\ge0}\log(1+e^{-\beta(m+1/2)}) .
\end{equation}
Consequently $L_\alpha(\beta)\downarrow h(\alpha)$ for all $\alpha$,
and convexity implies $-L_\alpha'(\beta)\to0$. For $y>0$ there is
a unique minimizer in $K_\alpha(y)$, specified by $\E e=y$.
It varies analytically with $(\alpha,y)$ by~\eqref{eq:blvariance}.
At $y=0$ continuity follows by bounding $K_\alpha(y)$ below by
$h(\alpha)$ and above by $L_\alpha(\beta)+\beta y$ at each fixed
$\beta$, then letting $\beta\to\infty$.

Along a sequence with $a/r\to\alpha$ and $\ell/r\to y>0$, use the
parameters for the exact means $(a/r,\ell/r)$. For $r$ independent
copies of $(b,e)$ the probability that their sum equals $(a,\ell)$ is
\[
 B_{r,a}(\ell)\exp\{-rK_{a/r}(\ell/r)\}.
\]
The parameters stay in a compact subset of $\RR\times(0,\infty)$.
The support contains $(0,0),(1,0),(0,1)$, so on $[-\pi,\pi]^2$
outside any neighborhood of zero the centered characteristic function
has modulus uniformly less than one. Near zero its logarithm is
$-\theta^{\mathsf T}\Gamma\theta/2+O(|\theta|^3)$, uniformly, where
the covariance matrix $\Gamma$ is uniformly positive definite.
In Fourier inversion the substitution $\theta=v/\sqrt r$ thus gives
a Gaussian majorant near zero and the probability is
$(1+o(1))/(2\pi r\sqrt{\det\Gamma})$.
If $\ell/r\to0$, the coefficient is at most
$\exp\{rK_{a/r}(\ell/r)\}$ by positivity and at least $\binom ra$
by choosing $a$ ones, $r-a$ zeros and a prescribed partition of
size $\ell$ in the first factor. Stirling's formula and continuity
give the same conclusion. Compactness now yields uniformity.
\end{proof}

\paragraph{Allocation of the excess.}
Recall $F(u)=s(1+u)$. The limit of $r^{-1}\log I_{J_r}(r,\xi,n)$ in
Theorem~\ref{thm:blowup} is
\begin{equation}\label{eq:blallocation}
 \max_{\substack{u,y_1,\ldots,y_k\ge0\\ u+\sum_j y_j=x}}
 \left\{ F(u)+\sum_{j=1}^k K_{\alpha_j}(y_j)\right\}.
\end{equation}
Indeed, the number of summands in~\eqref{eq:blconv} is at most
$(N+1)^k$. For the upper bound take a largest term and a subsequence
on which all the ratios $m/r,\ell_j/r$ converge. Apply
Theorem~\ref{thm:sublinear} and Lemma~\ref{lem:blkernel}. For the
lower bound, when $x>0$ take $\ell_j=\lfloor Ny_j/x\rfloor$
and $m=N-\sum_j\ell_j$ at a maximizing allocation. When $x=0$ take
$m=N$. These choices give the required limiting ratios in each case.
Writing the allocations as $x$ times a point of the unit simplex shows
joint continuity in $x$ and $\boldsymbol\alpha$. In particular the
convergence with the current ratios $N/r$ and $(a_j/r)_j$ on the
right is uniform on bounded ranges of $N/r$ under the uniform
hypotheses of Theorem~\ref{thm:sublinear} and~\eqref{eq:blconv},
by the same subsequence argument.

For fixed fluxes, the maximum in~\eqref{eq:blallocation} is concave
in $x$ by taking convex combinations of allocations, and strictly
increasing since $F$ is. Subtract $\beta x$ and take the supremum
over $x\ge0$. The variables now separate, giving
\[
 \mathcal P_Y(\beta)=\mathcal P(\beta)+\sum_{j=1}^k L_{\alpha_j}(\beta).
\]
Here $\sup_{y\ge0}(K_\alpha(y)-\beta y)=L_\alpha(\beta)$ by taking
$y=-L_\alpha'(\beta)$. At $x>0$ every supporting line of the maximum
has positive slope, so taking the infimum of $\mathcal P_Y(\beta)+\beta x$
recovers the maximum. At $x=0$ let $\beta\to\infty$ and use
\S\ref{sec:dual}. This proves~\eqref{eq:blentropy} and
\[
 \Sigma_{\boldsymbol\alpha}(0)=s(1)+\sum_j h(\alpha_j).
\]

\subsection{Regularity of the blowup entropy}\label{sec:blreg}

For $x>0$ the minimum in~\eqref{eq:blentropy} is attained at a unique
$\beta_x$. Indeed the objective tends to infinity at both ends, by
unboundedness of $F$ at $\beta\downarrow0$ and the term $\beta x$ at
$\beta\to\infty$. It is strictly convex by~\eqref{eq:blvariance}
and $k\ge1$. For $x$ in a compact subinterval of $(0,\infty)$ the
minimizers lie in a compact subinterval of $(0,\infty)$ on which
$\sum_j L_{\alpha_j}''\ge c>0$. The convex subgradient condition
$-x\in\partial\mathcal P_Y(\beta_x)$ and monotonicity of the
subgradients of $\mathcal P_Y(\beta)-c\beta^2/2$ there give
\[
 c|\beta_x-\beta_{x'}|\le |x-x'|.
\]
For $x<x'$ the secant slope of $\Sigma_{\boldsymbol\alpha}$ is
between $\beta_{x'}$ and $\beta_x$ by evaluating at both minimizers.
Hence $\Sigma_{\boldsymbol\alpha}'(x)=\beta_x>0$ and
$\Sigma_{\boldsymbol\alpha}\in C^{1,1}_{\rm loc}(0,\infty)$.

For each $\beta>0$ the set of maximizers of $F(u)-\beta u$
is the interval $-\partial\mathcal P(\beta)$, by~\eqref{eq:dual}.
It is compact by sublinear growth and avoids zero by the edge
expansion. The corresponding interval for the blowup is
\[
 -\partial\mathcal P_Y(\beta)
 =-\partial\mathcal P(\beta)-\sum_j L_{\alpha_j}'(\beta).
\]
Thus every maximal nontrivial affine interval of slope $\beta$ is
translated to the right by $\sum_j(-L_{\alpha_j}'(\beta))$, with
its length unchanged. All affine intervals arise this way up to
restriction, as all interior slopes are positive. This proves the
equivalence of strict concavity. If $F$ is real analytic with $F''<0$
on the whole interior, $F'(u)=\beta$ has a real analytic inverse
$u(\beta)$ on $(0,\infty)$, by the endpoint slopes in
\S\ref{sec:dual}. Then $\mathcal P'=-u$ and
$\mathcal P_Y''>0$, so inverting $x=-\mathcal P_Y'(\beta)$ gives
real analyticity and strictly negative second derivative for the
blowup entropy on the whole interior as well.

\paragraph{Varying the flux.}
At fixed $x$, $\Sigma_{\boldsymbol\alpha}(x)$ is strictly concave
as a function of $\boldsymbol\alpha$ on the closed cube. In fact
\[
 \partial_\alpha L_\alpha=-\lambda_\alpha,\qquad
 \partial_\alpha^2 L_\alpha=-1/\operatorname{Var}(b)<0.
\]
For $x>0$ evaluate the objective at the minimizer for a strict
convex combination of two distinct flux vectors and apply this
inequality before minimizing at the two vectors separately.
At zero use strict concavity of $h$. Symmetry under each reflection
$\alpha_j\mapsto1-\alpha_j$ therefore implies strict increase in
each coordinate on $[0,1/2]$. There is also a uniform bound
\begin{equation}\label{eq:blfluxbound}
 0\le\Sigma_{\boldsymbol\alpha}(x)-\Sigma_{\mathbf0}(x)
 \le\sum_j h(\alpha_j).
\end{equation}
Indeed $\operatorname{Var}(b)\ge\alpha(1-\alpha)$ since $b^2\ge b$
on $\ZZ$. Thus $L_\alpha-h(\alpha)$ is convex in $\alpha$ with
equal endpoint values $L_0$, proving the upper bound.

The monotonicity reverses at fixed limiting discriminant $\Delta$.
In this comparison use
\[
 x=\Delta-1-\tfrac12\sum_j\alpha_j(1-\alpha_j)\ge0 .
\]
The flux-dependent summand of the objective is now
$L_\alpha(\beta)-\beta\alpha(1-\alpha)/2$.
Write $\lambda_\alpha=\beta(v-1/2)$, so the law of $b$ is proportional
to $\exp(-\beta(b-v)^2/2)$. For $0<\alpha<1/2$ one has $0<v<1/2$
by symmetry and strict increase of the mean. Set
\[
 \theta_\beta(v)=\sum_{n\in\ZZ}e^{-\beta(n-v)^2/2},
 \qquad p=e^{-2\pi^2/\beta}.
\]
By Poisson summation and the Jacobi triple product the dependence on
$v$ is through
\[
 \prod_{m\ge1}\left(1+2p^{2m-1}\cos(2\pi v)+p^{4m-2}\right).
\]
Each logarithmic derivative is negative on $(0,1/2)$ and the series
of derivatives converges locally uniformly. Consequently
\[
 \partial_\alpha\!\left(L_\alpha(\beta)-\tfrac\beta2\alpha(1-\alpha)\right)
 =\beta(\alpha-v)=\partial_v\log\theta_\beta(v)<0 .
\]
For two distinct feasible values of one coordinate in $[0,1/2]$
the smaller has $x>0$. Evaluating both objectives at its finite
minimizer proves strict decrease, even if the larger value gives $x=0$.

\paragraph{Large ratios.}
As $\beta\downarrow0$, the bound $|\lambda_\alpha|\le\beta/2$
and the midpoint Riemann sum in~\eqref{eq:blhalf} give, uniformly
in $\alpha$,
\[
 \beta L_\alpha(\beta)\longrightarrow
 2\int_0^\infty\log(1+e^{-t})\,dt=\frac{\pi^2}{6}.
\]
The large-ratio equivalent of \S\ref{sec:dual} gives
$\beta\mathcal P(\beta)\to\pi^2/2$. Indeed for arbitrarily small
$\epsilon>0$ one may bound $F(u)$ above and below by
$(\pi\sqrt2\pm\epsilon)\sqrt u$ up to additive constants, then
maximize after subtracting $\beta u$. Thus
$\mathcal P_Y(\beta)\sim C/\beta$ uniformly in the fluxes, with
$C=\pi^2(3+k)/6$. Testing $\beta=\sqrt{C/x}$ gives an upper bound
of order $\sqrt x$ and forces $\beta_x\to0$ uniformly since
$\mathcal P_Y\ge0$. Applying the equivalent also at $\beta_x$ yields
\[
 \Sigma_{\boldsymbol\alpha}(x)\sim
 \pi\sqrt{2(3+k)x/3}\qquad(x\to\infty)
\]
uniformly on the closed flux cube. This is a limit of the entropy
functions after the large-rank limit.

\paragraph{Analytic expansion at the edge.}
Put $q=e^{-\beta}$. For $0<\alpha<1$ write
\[
 z_\alpha=\frac{\alpha}{1-\alpha},\qquad
 b_\alpha=z_\alpha+z_\alpha^{-1},\qquad
 c_\alpha=b_\alpha-\frac{z_\alpha^2+z_\alpha^{-2}}2
 -\frac{(z_\alpha-z_\alpha^{-1})^2}{2\alpha(1-\alpha)} .
\]
The Jacobi product
$B(z,q)=(1+z)\prod_{m\ge1}(1+zq^m)(1+z^{-1}q^m)$
is analytic near $(z_\alpha,0)$. At $q=0$ the function
$\log B(e^\lambda,q)-\alpha\lambda$ has a critical point at
$\lambda=\log z_\alpha$ of second derivative $\alpha(1-\alpha)$.
Its critical point therefore depends analytically on $q$. For
$z=e^\lambda$ the first two positive-degree coefficients of the
objective are $z+z^{-1}$ and
$z+z^{-1}-(z^2+z^{-2})/2$. The linear displacement of the critical
point is $-(z_\alpha-z_\alpha^{-1})q/(\alpha(1-\alpha))$, giving
\[
 L_\alpha(\beta)=h(\alpha)+b_\alpha q+c_\alpha q^2+O(q^3).
\]
For either endpoint~\eqref{eq:blhalf} instead gives an analytic
function of $\sqrt q$ starting with $2\sqrt q-q+O(q^{3/2})$.

Let $J_*=\{j:0<\alpha_j<1\}$, $j_0=k-|J_*|$, and put
\[
 S_0=s(1)+\sum_j h(\alpha_j),\qquad
 A=\frac{39}{8}+\sum_{j\in J_*}b_{\alpha_j},\qquad
 G=\frac{1305}{256}+\sum_{j\in J_*}c_{\alpha_j}.
\]
It follows that
\begin{equation}\label{eq:blgeneral}
 \Sigma_{\boldsymbol\alpha}(x)=S_0+
 \begin{cases}
 x\log(1/x)+(1+\log A)x+\dfrac{G}{A^2}x^2+O(x^3),&j_0=0,\\[4pt]
 2x\log(1/x)+2(1+\log j_0)x+\dfrac{A-j_0}{j_0^2}x^2+O(x^3),
 &j_0\ge1 .
 \end{cases}
\end{equation}
Indeed take $\nu=1$ in the first case and $\nu=2$ in the second.
In the coordinate $w=e^{-\beta/\nu}$, equation~\eqref{eq:edgepressure}
and the expansions above give the analytic germ
\[
 \mathcal P_Y=S_0+D_1 w+D_2 w^2+O(w^3),\qquad
 (D_1,D_2)=
 \begin{cases}
 (A,G),&j_0=0,\\
 (2j_0,A-j_0),&j_0\ge1 .
 \end{cases}
\]
The equation $\nu x=w\partial_w\mathcal P_Y$ has an analytic solution
$w=\nu x/D_1-2D_2(\nu x)^2/D_1^3+O(x^3)$. For small positive $x$
this solution gives the minimizer by convexity in $\beta$.
Substitution into $\mathcal P_Y-\nu x\log w$ proves~\eqref{eq:blgeneral}.
Since $w/x$ is analytic and positive at zero, both remainders are
$x^3$ times functions real analytic across zero. In particular the
second derivative is $-\nu/x+O(1)$, proving strict concavity near
the edge. The expansion is for fixed fluxes, with uniformity on
compact subsets of each open face of the cube.

For fixed first Chern class the exceptional coefficients reduced
modulo $r$ have limiting ratios in $\{0,1\}$. Thus all such limits
give the same function
\[
 \Sigma_{\mathbf0}(x)=s(1)+2x\log(1/x)+2(1+\log k)x
 +\frac{39/8-k}{k^2}x^2+O(x^3).
\]
In particular the quadratic coefficient for one blowup is $31/8$.
Even the remainder here can be bounded uniformly for $k\ge1$.
Indeed set $v=kw$ and $\tau=1/k$. The pressure becomes
\[
 \widehat{\mathcal P}(\tau^2v^2)
 +\frac{2}{\tau}\sum_{m\ge0}\log(1+(\tau v)^{2m+1}),
\]
where $\widehat{\mathcal P}$ is the germ of~\eqref{eq:edgepressure}.
This expression extends analytically across $\tau=0$ near $v=0$
and has $v$-derivative $2$ there for every $\tau\in[0,1]$.
The same inversion with $2x=v\partial_v\mathcal P_Y$ therefore
works on a common neighborhood of zero by compactness. The term
$2x\log k$ comes from $-2x\log w=-2x\log v+2x\log k$.
This completes the proof of Theorem~\ref{thm:blowup}.

\section{Wall-crossing and exponential growth}\label{sec:polarization}

On a del Pezzo surface we compare the counts as the polarization moves towards the anticanonical
class. Positivity gives a weak inequality at each wall. To prove the strict exponential
separation in Theorem~\ref{thm:jump}, we also compare different ranks at the anticanonical
polarization.

\subsection{Monotonicity towards the anticanonical class}\label{sec:walls}

\begin{lemma}\label{lem:wallorder}
Let $Y$ be a smooth del Pezzo surface, $P=-K_Y$ and $J$ a rational
ample class, scaled to an integral class. Suppose $r>0$ and
$\gcd(r,J\cdot\xi)=\gcd(r,P\cdot\xi)=1$. Then
\[
 I_P(r,\xi,n)\ \ge\ I_J(r,\xi,n).
\]
\end{lemma}
\begin{proof}
We compare the slope factorizations on the two sides of each wall.
The order of the factors changes in a direction determined by the
skew Euler form. We keep the full Chern character as the exponent
of each monomial.

\paragraph{Finite truncation.}
Write $\gamma=(r,\xi,\xi^2/2-n)$ for the target Chern character. For
a positive-rank numerical class $u$ put
\[
 r_u=\rk u,\quad \nu_u=c_1(u)/r_u,\quad
 \Delta_u=\nu_u^2/2-\ch_2(u)/r_u,\quad
 d_u=P\cdot c_1(u),\quad \lambda_u=d_u/r_u .
\]
We may assume $\Delta_\gamma\ge0$ by Bogomolov's inequality. At an
ample class $W$ let $\Gamma_W$ consist of $0$ and all such $u$ with
$W\cdot\nu_u=W\cdot\nu_\gamma$ and $\Delta_u\ge0$. For a sum
$v=\sum_i u_i$ of nonzero terms in this set,
\[
 \Delta_v=\sum_i\frac{r_{u_i}}{r_v}
     \left(\Delta_{u_i}-\frac{(\nu_{u_i}-\nu_v)^2}{2}\right).
\]
The Hodge index theorem makes $\Gamma_W$ a monoid. Retain only
$u\in\Gamma_W$ with $\gamma-u\in\Gamma_W$. The discarded terms form
an ideal. The retained classes range over a finite set as $W$ varies
in a compact subset of the ample cone. Indeed in the identity for
$v=\gamma$ the ranks are bounded and the negative intersection form
on $W^\perp$ is uniformly positive definite. This bounds the first
Chern classes and then the second Chern characters.

Thus only finitely many slope walls for $\gamma$ meet a compact
neighborhood of the segment from $J$ to $P$. At a change of stability
a saturated subsheaf and its quotient are semistable of equal slope,
so both occur in the truncation. The same finiteness applies separately
to each retained class. Neither endpoint lies on a target wall by
coprimality, and there slope and Gieseker semistability both reduce
to slope stability. Perturb $J$ in its chamber to $J_0$ perpendicular
to no nonzero integral divisor class. Up to scaling, follow
$J_0+\tau P$ for $\tau\ge0$. At a wall $W=J_0+\tau P$ take
$W_\pm=W\pm\epsilon P$ for sufficiently small $\epsilon>0$,
both generic in the same sense as $J_0$. Only countably many
$\epsilon$ are excluded. On the retained classes equality of
$\lambda$ is now equivalent to equality of $W_\pm$-slopes.

\paragraph{The two orders.}
Use the stack weight polynomial of \S\ref{sec:ic}, denoted here
by $\mathsf P(-;y)$. Set $t=-y$, $s=t-t^{-1}$, $Q_u=\chi(u,u)$ and
\[
 b(u,v)=\chi(u,v)-\chi(v,u)=r_ud_v-r_vd_u,\qquad
 z^u\circ z^v=t^{b(u,v)}z^{u+v}.
\]
Let $\mathfrak M^\mu_L(u)$ be the stack of slope-semistable torsion-free
sheaves for $L$. In the truncation put
\[
 U^\pm_\lambda=1+\sum_{u\ne0,\ \lambda_u=\lambda}
       t^{Q_u}\mathsf P(\mathfrak M^\mu_{W_\pm}(u);y)z^u .
\]
The two Harder--Narasimhan factorizations of the $W$-semistable stack
give, with the orders read from left to right,
\begin{equation}\label{eq:wallorders}
 \prod_{\lambda\ \mathrm{increasing}}^{\circ} U^-_\lambda
     =\prod_{\lambda\ \mathrm{decreasing}}^{\circ} U^+_\lambda .
\end{equation}
Use \cite[(34)--(36), Proposition 7.1]{Moz} with weight variable $y$
and multiply the coefficient of each total class $u$ by $(-1)^{Q_u}$.
Since $Q_{u+v}-Q_u-Q_v\equiv b(u,v)\pmod 2$, this changes the twist
to $t=-y$ without changing the weight variable. Indeed the subobject $u$ precedes
the quotient $v$. Their extension stack contributes $t^{-2\chi(v,u)}$
since $\ext^2$ between these semistable factors vanishes by Serre duality.
Multiplying by $t^{Q_{u+v}-Q_u-Q_v}$ gives $t^{b(u,v)}$. Decreasing
$W_-$-slope at fixed $W$-slope means increasing $\lambda$.
These identities apply coefficientwise. One can replace $W$ by a
nearby rational class preserving all the finitely many wall equalities
and strict signs, and take the two nearby polarizations in the same
respective chambers.

\paragraph{The classical factors.}
For either sign write $\mathcal H_\lambda=s\log U^\pm_\lambda$,
using the ordinary logarithm on this commutative factor. In a
decomposition at fixed $W_\pm$-slope the factors have the same
$\nu_u$ by genericity. Hence they also have the prescribed
$W$-slope and the truncation loses no terms. By
\cite[Remark 2.1, (4.3), (4.7)--(4.9), Theorem 4.1]{MM},
\[
 \mathcal H_\lambda
   =\sum_{u\ne0,\ \lambda_u=\lambda}\sum_{m\ge1}
       \frac{s\,\Omega_u(y^m)}{m(y^{-m}-y^m)}z^{mu},
 \qquad
 \Omega_u(y)=\sum_j B_{u,j}(-y)^{j+Q_u-1}.
\]
Here $B_{u,j}$ is the $j$th intersection Betti number of the closure
of the Gieseker stable locus for the chosen side, zero for empty
stable locus. We use \cite[Example 3.34, Lemma 5.1, Theorem 5.6]{Mei}
as in \S\ref{sec:ic}. The canonical degree is negative, and
genericity makes characters with the same reduced Hilbert polynomial
proportional. The Adams operation in this formula sends $y$ to $y^m$.
In particular $s/(y^{-m}-y^m)$ tends to $(-1)^{m-1}/m$ as $t\to1$.

To specialize~\eqref{eq:wallorders}, use the Baker--Campbell--Hausdorff
product on the scaled logarithms. Its bracket on monomials is
\[
 \frac{t^{b(u,v)}-t^{-b(u,v)}}s z^{u+v}
       \ \longrightarrow\ b(u,v)z^{u+v}.
\]
The product is finite by rank and the scaled logarithms are regular.
In their limit each unit of $B_{u,j}$ with $j+Q_u-1$ even contributes
$D(z^u)=-\Li_2(-z^u)$, and each with $j+Q_u-1$ odd contributes
\[
 \Li_2(z^u)=\sum_{i\ge0}2^{-i}D(z^{2^i u}).
\]
For $g_u=\gcd(r_u,|d_u|)$ the Hamiltonian $eD(z^u)/g_u$ acts by
$z^v\mapsto z^v(1+z^u)^{e b(u,v)/g_u}$ under the exponentiated
adjoint action. Thus every factor is a product of elementary binomials
with nonnegative integral exponents. In the odd case the exponent
at each $2^i u$ is $g_u$ per unit since $g_{2^i u}=2^i g_u$.

\paragraph{Positivity.}
All directions $(r_u,d_u)$ lie in the open right half-plane.
Sort the left side of~\eqref{eq:wallorders} into decreasing order
in the limiting group. For an adjacent increasing pair the determinant
is positive. The two-line completion of
\cite[Proposition C.13]{GHKK} retains both factors and inserts
only positive integral powers of elementary binomials between them,
with primitive normal $b(u,-)/g_u$ as above. Indeed a counterclockwise
circle crosses the incoming half-lines in increasing order with the
inverse actions and the outgoing ones in increasing order with the
direct actions, giving precisely this reordering by composition.
One may first use two free generators mapped to the two projected
vectors. Their determinant is nonzero, so the adjoint action on this
free monoid is faithful before truncation. Then substitute the full
charges and truncate. Parallel factors commute. Each pair of
occurrences crosses at most once and new terms have rank greater
than either parent, giving termination by induction on rank.

The ordered factorization is unique by comparing the lowest rank
of disagreement in the logarithm. Within each direction the same
argument gives uniqueness of the elementary exponents. Hence none
of these exponents decreases across the wall. At $\gamma$ we have
$g_\gamma=1$ and no proper divisor, so its exponent on each side
is the total Betti number of the smooth projective target moduli
space there. Iteration over the walls proves the lemma.
\end{proof}

\subsection{Exponential growth in the anticanonical chamber}\label{sec:canonical}

Let $Y,P,\xi$ be as in Theorem~\ref{thm:jump}. We have
$P^2=9-k$, $P\cdot\xi=1$ and $\xi^2=-3$.
Use the nonnegative excess $h=n-r+2$ and write
$D_R=A_P(R,R-2)$ for the count at the anticanonical threshold.
The two comparisons below run in different directions. Changing
the polarization gives a lower bound at rank $r$. A universal
extension transfers that bound to the threshold at rank $r+h$.

\paragraph{The threshold.}
Every $P$-semistable sheaf $E$ of this class is slope stable. For
$r\ge2$, the inequalities $1/r>0>1/r-P^2$ give
$\Hom(E,\OO)=\ext^2(E,\OO)=0$. Thus
\[
 0\ge\chi(E,\OO)=r+\tfrac12(\xi^2-P\cdot\xi)-n=-h .
\]
The hull remains slope stable and taking the hull increases
$\chi(E,\OO)$ by the length of the defect. Therefore $h=0$ forces
local freeness and acyclicity of the dual.

For each fixed charge choose $J=MH_0-\sum_j E_j$ with $M\equiv3\pmod r$
large enough for~\eqref{eq:bleps} after division by $M$. Then
$J\cdot\xi=M-2$ is coprime to $r$. Apply Lemma~\ref{lem:wallorder}
and~\eqref{eq:blconv}, with the actual coefficient $-2$ on $E_1$.
The plane threshold here holds at every rank by \S\ref{sec:geometric}.
The result is
\begin{equation}\label{eq:canlower}
 A_P(r,r-2+h)\ \ge\
 \sum_{m+\sum_j\ell_j=h+2}
 a_r(r-1+m)\, B_{r,-2}(\ell_1)
                  \prod_{j=2}^k B_{r,0}(\ell_j),
\end{equation}
where all indices are nonnegative. Two entries $-1$ and the rest
zero in the first theta sum have cost two. The partitions can supply
any additional cost, proving nonemptiness. The choice of $M$ may
depend on both $n$ and $r$. For any $J_r$ in the theorem with
$h/r$ bounded, Lemma~\ref{lem:blwall} gives the same initial count
for large rank. Twisting by $\OO(E_1)$ replaces $a_1=-2$ by $r-2$
and $N=h+2$ by $h$. Thus the initial rate for $h/r\to x$ is
$\Sigma_{\mathbf0}(x)$ by~\eqref{eq:blhalf}.

\begin{prop}\label{prop:canrank}
Let $r\ge2$, $h\ge0$ and $R=r+h>2$. Then
\begin{equation}\label{eq:canrank}
 D_r\binom{r+h-1}{h}\ \le\ A_P(r,r-2+h)\
     \le\ D_R\binom{2R-4}{h}.
\end{equation}
\end{prop}
\begin{proof}
We specify a common normalization. For a point $p\in Y$ use the
determinant of cohomology after derived tensor product with the class
\[
 [\OO(P)]-[\OO]-P^2[\OO_p].
\]
Its scalar weight on $E$ is $P\cdot\xi=1$ by Riemann--Roch and
on $\OO$ it is zero. Trivializing this determinant gives universal
families compatible with extensions by trivial bundles. The moduli
spaces are smooth projective, and $\ext^2$ vanishes between any two
sheaves of the given slope by Serre duality. Beauville's proposition
\cite[pp.~1--2]{Beau} gives generation by universal classes, all of
even degree since $Y$ is rational.

For the first inequality use the construction of
Proposition~\ref{prop:lower} with $h$ distinct points away from $p$.
The normalizing class restricts to zero on each point, and the
kernels remain stable. By acyclicity of the edge dual the pushforward
of the derived dual of the kernel has class $-\sum_{i=1}^h[L_i^{-1}]$
for the quotient lines $L_i$. As in that proposition this recovers
the symmetric polynomials in their Chern classes and all base classes.
The projective bundle formula gives the lower bound.

For the other inequality the universal extension
\[
 0\longrightarrow\ext^1(E,\OO)^\vee\otimes\OO
   \longrightarrow F\longrightarrow E\longrightarrow0
\]
has kernel of rank $h$. The middle term is slope stable by the argument of
Proposition~\ref{prop:rank}. Indeed a destabilizing subsheaf of
smaller rank must have degree at least one. Its image in $E$ has
full rank and finite colength. Its intersection with the kernel has
degree zero and lies in a constant proper subspace by the determinant
argument. Pushing out by a nonzero functional killing that subspace
splits the extension over the image, which is impossible since
$\ext^1(-,\OO)$ vanishes on finite length sheaves. Thus $F$ is an
edge bundle of rank $R$.

The sections of such $F$ embed in the fibers of a vector bundle
on the edge moduli space. Put $L=\OO(\xi)$. We have
$\chi(L,\OO)=-1$ and $\Hom(L,\OO)=\ext^2(L,\OO)=0$. Indeed
$\xi-P$ has negative degree or is a nontrivial class of degree zero.
The nonsplit extension $0\to\OO\to G\to L\to0$ is slope stable by
the preceding argument. Since $R>2$, the slopes give
\[
 \Hom(G,F)=\Hom(L,F)=\ext^2(L,F)=0 .
\]
In particular $\ext^1(L,F)$ forms a vector bundle of rank
$-\chi(L,F)=2R-4$ by base change. The connecting map embeds
$H^0(F)$ in it, even where the dimension of $H^0(F)$ jumps.

In families the universal extension is defined by the identity
endomorphism of the relative $\ext^1$ bundle, since the other
relative Ext groups vanish. The edge family is normalized. Its
rank-$h$ bundle of distinguished sections maps fiberwise injectively
into the pullback of the bundle
just constructed. This yields a map to its Grassmann bundle of
$h$-planes. The universal class of $E$ is the pullback of the edge
class minus the tautological subbundle tensored with $\OO$.
Beauville's generators therefore pull back from the Grassmann
bundle. Surjectivity in cohomology gives the desired upper bound.
\end{proof}

\paragraph{The exponential difference.}
In $B(z,q)^r$ retain only $(1+z)^r(1+q/z)^r$ from the Jacobi product.
Its coefficient at $z^{-2}q^{h+2}$ gives
\[
 A_P(r,r-2+h)\ge a_r(r-1)\binom rh\binom r{h+2}
\]
by~\eqref{eq:canlower}. For $0<u<1$ take $r=\lfloor R/(1+u)\rfloor$
and $h=R-r$. The upper bound in~\eqref{eq:canrank} and Stirling's
formula give, writing $H_2$ for the binary entropy with natural logarithms,
\[
 \liminf_{R\to\infty}\frac{\log D_R}R
 \ge \frac{s(1)+2H_2(u)}{1+u}
        -2H_2\left(\frac{u}{2(1+u)}\right).
\]
At $u=1/25$ this exceeds $s(1)+0.046$.
For instance the difference from $s(1)$ is between $0.04639$ and
$0.04640$ by expanding each logarithm after reduction by powers of
two to $1\le z\le2$. Use the first ten terms of
$2\sum_{j\ge0}v^{2j+1}/(2j+1)$ with $v=(z-1)/(z+1)$ and tail at
most $2v^{21}/(21(1-v^2))$. This proves~\eqref{eq:blgap}.

By the lower bound in~\eqref{eq:canrank} the same lower rate applies
at any nonnegative excess. To bound the other polarization put
$t=e^{-9}<1/8000$. Apply $\binom mj\le(1+t)^m t^{-j}$
in~\eqref{eq:edgeupper}, enlarging the upper index to $3(n+1)$.
This gives
\[
 s(1+y)\le(1+y)(s(1)+3\log(1+t))+9y\qquad(y\ge0).
\]
In particular $\mathcal P(18)\le s(1)+3\log(1+t)$.
For $0\le x\le10^{-3}$, evaluating~\eqref{eq:blentropy} at $18$
and using~\eqref{eq:blhalf} gives
\[
 \Sigma_{\mathbf0}(x)\le s(1)+0.018+3\log(1+t)
                  +\frac{16t}{1-t^2}<s(1)+0.021 .
\]
Subtraction proves~\eqref{eq:bljump}.

\paragraph{Large ratios.}
Write $p_l(j)$ for the coefficient of $q^j$ in
$\prod_{m\ge1}(1-q^m)^{-l}$. We recall the plane estimate
\begin{equation}\label{eq:canplane}
 a_r(r-1+j)\ge p_{3r}(j)\qquad(r\ge2,\ j\ge0)
\end{equation}
from the weighted flag calculation of~\cite{Comp}. We give the needed
argument to make the uniformity in rank explicit.

Use the diagonal torus on the plane. By the toric description in
\cite[Theorems 2.2, 2.5, Propositions 3.3--3.4]{Kool}, an equivariant
bundle is given by three weighted flags in $\CC^r$. Use descending
filtrations, with the signs of the filtration indices in that reference
reversed. Take weights $0,1,\ldots,r-1$ on the first flag and their
negatives on the second, and a line of weight one with the remaining
weights zero on the third. Stability requires every proper nonzero
subspace to have induced weight sum at most zero, since the degree
is one. The first flags must be opposite, as otherwise a pair of
complementary steps intersects in a line of weight sum at least one.
For opposite flags write $V=V_{<i}\oplus V_{\ge i}$ in their common
ordered basis, cutting before the vector of weight $i$ on the first
flag. The first two contributions for a subspace $U$ add up to
\[
 -\sum_{i=1}^{r-1}\big(\dim U-\dim(U\cap V_{<i})
                                 -\dim(U\cap V_{\ge i})\big).
\]
This vanishes precisely on coordinate subspaces. Thus the third
line must have every coordinate nonzero, giving one stable orbit.
In the toric Chern formula the half-sums of squares of the first
two weight lists cancel their mutual scalar product. The line pairs
with the two minimum weights, giving $\ch_2=1/2-(r-1)$.

Fix these ray filtrations up to their dimensions and weights,
normalizing the torus character. This selects an open and closed
part of the fixed locus by \cite[Theorem 2.5]{Kool}, since the
ray dimensions are read from the characteristic function far out
in one chart coordinate. Finite modifications preserve them.
The reflexive hull is stable, hence is the unique bundle just found.
Its scalar automorphisms act trivially on quotients. The fixed
sheaves here are precisely the kernels of equivariant finite
quotients of length $j$ of this hull. The kernel map from the fixed
Quot scheme is bijective on closed points, which suffices for the
Euler characteristic. As in \cite[Propositions 2.9--2.10]{Kool},
support is at the three vertices. On each chart independently scale
the summands of the equivariantly split bundle. Taking this further
fixed set preserves Euler characteristic and gives one monomial
ideal per summand, hence $p_{3r}(j)$ in all. The other fixed components
have nonnegative Euler characteristic. Indeed the filtrable
Bia{\l}ynicki-Birula decomposition for a generic one-parameter subgroup
\cite[Theorem 4.3]{BB}, \cite[Theorem 3]{BB2} adds their Betti numbers
with even shifts by purity, and the ambient cohomology is even.
This proves~\eqref{eq:canplane}.

Keep just one choice of the two entries $-1$ in~\eqref{eq:canlower}
and all $kr$ partition factors. Convolution with~\eqref{eq:canplane}
gives
\[
 A_P(r,r-2+h)\ge p_{(3+k)r}(h)
 \ge p_{3+k}(\lfloor h/r\rfloor)^r .
\]
For the second inequality divide the colors into $r$ groups and
add the remaining parts of size one in one designated color.
For fixed $l$ the classical partition asymptotic gives
$\log p_l(m)\sim\pi\sqrt{2lm/3}$. Indeed one may split the size
as evenly as possible among the $l$ colors for the lower bound
and maximize over the polynomially many splits for the upper bound,
using Cauchy--Schwarz and the Hardy--Ramanujan formula.

Finally there are at most $3+k$ universal generators in every
positive complex degree on the smooth moduli space of dimension
$D=1-r^2+2rn-(r-1)\xi^2=r^2-r+2rh-2$.
The argument of~\eqref{eq:dim} with $3+k$ colors gives
$\log A_P(r,n)\le\log 2+\pi\sqrt{(3+k)D/3}$.
Since $h/r=n/r+O(1)$, these bounds prove~\eqref{eq:blgrowth}
and finish the proof of Theorem~\ref{thm:jump}.

\section*{Acknowledgements}
\noindent\textbf{Statement on the use of AI.}
The author used OpenAI Codex (GPT-6) to review the literature, develop and
check proofs, verify calculations, and draft and revise the manuscript.
The author takes full responsibility for the content of this paper.

\medskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
\textbf{Yexu Xing}\\[3pt]
Fudan University, Shanghai, China\\
Shanghai Institute for Mathematics and Interdisciplinary Sciences (SIMIS), Shanghai, China\\[2pt]
\href{mailto:25114020022@m.fudan.edu.cn}{\nolinkurl{25114020022@m.fudan.edu.cn}}
\end{minipage}\par
\end{document}